\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage[a4paper,textwidth=151mm,textheight=244mm,centering,
            headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxmath}
\usepackage{microtype}
\usepackage{xcolor,fancyhdr,xpatch}
\usepackage{tcolorbox}
\tcbuselibrary{skins}
\definecolor{ink}{HTML}{143D70}
\definecolor{accent}{HTML}{00736D}
\definecolor{link}{HTML}{086397}
\definecolor{majorwash}{HTML}{F0F5FC}
\definecolor{minorwash}{HTML}{F0F8F7}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3.5ex \@plus -1ex \@minus -.2ex}{2.3ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-3.25ex \@plus -1ex \@minus -.2ex}{1.5ex \@plus .2ex}%
  {\normalfont\large\bfseries\color{accent}}}
\renewcommand{\@seccntformat}[1]{\textcolor{accent}{\csname the#1\endcsname}\hspace{.8em}}
\makeatother
\newtagform{paper}[\color{ink}]{\color{ink}(}{)}
\usetagform{paper}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=accent,urlcolor=link,
 pdfdisplaydoctitle=true,bookmarksnumbered=true,bookmarksopen=false]{hyperref}
\usepackage{bookmark}
\NewCommandCopy{\articleauthor}{\author}
\RenewDocumentCommand{\author}{om}{%
  \articleauthor{#2}\def\paperAuthor{#2}%
  \IfNoValueTF{#1}{\def\paperShortAuthor{#2}}{\def\paperShortAuthor{#1}}}
\newcommand{\address}[1]{\def\paperAddress{#1}}
\newcommand{\email}[1]{\def\paperEmail{#1}}
\author[Z. Dong]{Zikang Dong}
\address{(Zikang Dong) School of Mathematical Sciences, Soochow University, Suzhou, China}
\email{zikangdong@gmail.com}
\hypersetup{
 pdfauthor={\paperAuthor},
 pdftitle={Joint Gaussian approximation for logarithms of shifted Dirichlet L-functions on the critical line},
 pdfsubject={Moving covariances, Wasserstein bounds and optimal approximation by Gaussian laws},
 pdfkeywords={Selberg central limit theorem, Dirichlet L-functions, Wasserstein distance, microscopic shifts, zero counts}}
\pretocmd{\headrule}{\color{accent}}{}{}
\fancypagestyle{plain}{%
  \fancyhf{}
  
  \fancyfoot[L]{\footnotesize\color{ink}\paperAddress\\[1pt]
    \textit{Email}\enspace\href{mailto:\paperEmail}{\paperEmail}}
  \fancyfoot[R]{\small\color{ink}\thepage}}
\allowdisplaybreaks[1]
\newtheoremstyle{paper}{0pt}{0pt}{\itshape}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\tcbset{statement/.style={
  enhanced,sharp corners,frame hidden,boxrule=0pt,boxsep=0pt,
  width=\dimexpr\linewidth+6mm\relax,enlarge left by=-3mm,enlarge right by=-3mm,
  left=3mm,right=3mm,top=2mm,bottom=2mm,
  before skip=7pt,after skip=7pt,
  colback=minorwash,borderline west={1.6pt}{0pt}{accent}}}
\tcolorboxenvironment{theorem}{statement,colback=majorwash,top=2.4mm,bottom=2.4mm,
  no borderline,borderline west={1.8pt}{0pt}{ink}}
\tcolorboxenvironment{corollary}{statement}
\tcolorboxenvironment{proposition}{statement}
\tcolorboxenvironment{lemma}{statement}
\xpatchcmd{\proof}{\itshape}{\color{accent}\itshape\bfseries}{}{}
\AtBeginDocument{}

\newcommand{\E}{\mathbb E}
\newcommand{\Et}{\mathbb E_t}
\newcommand{\Eu}{\mathbb E_u}
\newcommand{\Prb}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathcal N}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\bchi}{\boldsymbol{\chi}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\abs}[1]{\left\lvert #1\right\rvert}
\newcommand{\cB}{\mathcal B}
\newcommand{\cP}{\mathcal P}
\newcommand{\op}{\mathrm{op}}
\newcommand{\TV}{\mathrm{TV}}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\sinc}{sinc}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\paperTitle}{Joint Gaussian approximation for logarithms of\\[2pt]
 shifted Dirichlet \(L\)-functions on the critical line}
\begin{document}
\thispagestyle{plain}
\vspace*{-19pt}
\begingroup\centering
 {\Large\bfseries\color{ink}\paperTitle\par}
 \medskip{\large\scshape\paperAuthor\par}
 \smallskip{\small 29 December 2026\par}
\endgroup

\begin{abstract}
We approximate the joint law of shifted logarithms of fixed primitive
Dirichlet \(L\)-functions on the critical line at a uniform height \(t\in[T,2T]\).
The Gaussian covariance is explicit and may be singular. After normalization
the \(r\)-Wasserstein error is \(O((\log\log T)^{-1/2})\) for fixed
\(1\le r<\infty\), uniformly in unit-interval shifts and all phases.
The proof couples prime sums one block at a time. We characterize
admissible fixed covariances, resolve both scales at coalescing
heights and give matching bounds for short-interval zero counts.
For \(F(t)=\log|\zeta(1/2+\ii t)|\) and \(h=c/\log T\) with small fixed \(c>0\),
this rate is optimal for the normalized pair even among all Gaussian laws.
Uniformly for small \(c>0\), each tail of \(F(t+h)-F(t)\) is
\(\gg c/(\exp(L+Cc)-1)\) for \(L\ge0\) with absolute \(C>0\), and has order \(\min\{1,c/L\}\)
for \(0<L\le1\). Each tail of \(F'(t)/\log T\) has order \(1/(1+x)\)
at level \(x\ge0\). We also prove a sharp one-sided distribution
inequality for Cauchy transforms of finite positive measures.
The largest quadratic coefficient is \(1/2\). At this value the
least coefficient of the exceptional length is also \(1/2\), even
for absolutely continuous measures supported on two intervals.
Singular probability measures parametrize all equality cases in
a related inequality for the boundary phase.
\end{abstract}


% A dedicated contents page with room for subsection numbers such as 4.20.
\clearpage
\begingroup
  \setcounter{tocdepth}{2}
  \hypersetup{linktoc=all}
  \makeatletter
  \renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{2.8em}}
  \makeatother
  \linespread{1.06}\small
  \pdfbookmark[1]{\contentsname}{paper.contents}
  \tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}
When two heights coalesce, the leading fluctuations of \(\log|\zeta|\)
can agree even as the variance of their difference tends to infinity.
A limit on the diagonal loses that smaller fluctuation. To retain both
scales we use a Gaussian whose covariance depends on the shifts and the
height \(T\).

Write \(H=\log T\) and \(\ell=\log H\), and let \(t\) be uniform on
\([T,2T]\). All logarithms are natural. Fix an integer \(d\ge1\) and a
list \(\bchi=(\chi_1,\ldots,\chi_d)\) of primitive Dirichlet characters.
Characters may be repeated. We include the character of conductor one,
for which the \(L\)-function is \(\zeta\). For deterministic \(h_j\in[0,1]\)
and \(\theta_j\in\R\), both allowed to depend on \(T\), put
\[
 Y_j=\Re\!\left(e^{-\ii\theta_j}
       \log L\big(\tfrac12+\ii(t+h_j),\chi_j\big)\right),
 \qquad R_T=\frac{Y}{\sqrt{\ell/2}},\qquad Y=(Y_1,\ldots,Y_d).
\]
At each ordinate we continue the logarithm horizontally from the
right, with limit zero as the real part tends to \(+\infty\). On the
null set of ordinates of zeros we assign arbitrary finite values. Thus
\(\theta_j=0\) gives the logarithm of the modulus and \(\theta_j=\pi/2\)
gives the argument with this choice of branch.

For laws with finite \(r\)-th moments, let
\[
 W_r(\mu,\nu)=\inf_{(U,V)}\big(\E|U-V|^r\big)^{1/r},
\]
where the infimum runs over couplings of \(\mu,\nu\) and \(|\cdot|\) is
Euclidean length. We use random vectors interchangeably with their laws.
Write \(\N(\mu,K)\) for a Gaussian law with mean \(\mu\) and
positive semidefinite covariance matrix \(K\), allowing singular laws.

\begin{theorem}\label{thm:main}
Define the real symmetric matrix \(K_T\) by
\begin{equation}\label{eq:kernel}
 (K_T)_{ij}=\frac{\ind_{\{\chi_i=\chi_j\}}}{\ell}
          \int_1^H\cos\big((h_i-h_j)u+\theta_i-\theta_j\big)\frac{\dd u}{u}.
\end{equation}
For every fixed \(1\le r<\infty\),
\begin{equation}\label{eq:main}
 W_r\big(R_T,\N(0,K_T)\big)\ll_{r,d,\bchi}\ell^{-1/2}
\end{equation}
uniformly in the shifts and phases. Equivalently,
\(W_r(Y,\N(0,\ell K_T/2))\ll_{r,d,\bchi}1\).
\end{theorem}

The integral in \eqref{eq:kernel} makes \(K_T\) positive semidefinite. For \(a\in\R^d\),
\[
 a^{\mathsf T}K_Ta
 =\frac1\ell\sum_\chi\int_1^H
 \left|\sum_{j:\,\chi_j=\chi}a_j e^{-\ii(h_j u+\theta_j)}\right|^2
 \frac{\dd u}{u}\ge0,
\]
where the outer sum runs over distinct characters in the list.
Each diagonal entry is one. The constant in \eqref{eq:main} is
independent of the smallest eigenvalue of \(K_T\). Taking both phases
\(0,\pi/2\) at each point gives a statement for complex logarithms
viewed as real vectors. For pairwise distinct characters \(K_T=I_d\),
even if the shifts coincide. All numbered theorems, propositions,
lemmas and corollaries are unconditional. Section~\ref{sec:lmq}
also gives a second-moment comparison under the Riemann hypothesis.

\subsection{Consequences}\label{sec:statements}

For log moduli, set \(\delta_{ij}=|h_i-h_j|\) and define
\[
 b_{ij,T}=\begin{cases}
  \ell^{-1}\min\{\ell,\log(1/\delta_{ij})\},&\chi_i=\chi_j,\\
  0,&\chi_i\ne\chi_j.
 \end{cases}
\]
We use \(\log(1/0)=+\infty\). These scalars record the relative
separations of the shifts. In general the matrix they form at finite
\(T\) need not be positive semidefinite.

\begin{corollary}\label{cor:fixed}
Assume \(\theta_j=0\) for every \(j\) and \(b_{ij,T}\to k_{ij}\)
for every \(i,j\). Put \(K=(k_{ij})\).
Then \(K\) is positive semidefinite. For any fixed \(1\le r<\infty\),
the estimate \(W_r(R_T,\N(0,K))=O(\ell^{-1/2})\) holds if and only if
every pair with \(\chi_i=\chi_j\) satisfies
\begin{equation}\label{eq:criterion}
 \begin{cases}
 \log(1/\delta_{ij})=k_{ij}\ell+O(\sqrt{\ell}),& k_{ij}<1,\\
 \delta_{ij}H=O(1),& k_{ij}=1.
 \end{cases}
\end{equation}
\end{corollary}

In particular, convergence of the correlation to one permits a
larger range of separations than approximation by a completely
correlated Gaussian at the rate in \eqref{eq:main}. The next statement
resolves the difference on its own scale.

\begin{corollary}\label{cor:pair}
Take \(d=2\), \(\chi_1=\chi_2=\chi\), \(\theta_1=\theta_2\), and
\((h_1,h_2)=(0,h)\) with \(0<h\le1\). Set \(m=\log(hH)\). For
\(m\ge1\) and fixed \(1\le r<\infty\),
\begin{equation}\label{eq:pair}
 W_r\left(\left(\frac{Y_1+Y_2}{\sqrt{2\ell-m}},
                 \frac{Y_1-Y_2}{\sqrt m}\right),\N(0,I_2)\right)
 \ll_{\chi,r}m^{-1/2}.
\end{equation}
Thus the two normalized coordinates converge jointly to independent
standard normals whenever \(h\log T\to\infty\).
\end{corollary}

Theorem~\ref{thm:main} also applies at microscopic separations
\(h=O(1/H)\), where \eqref{eq:pair} gives no central limit theorem for
the difference. For the argument, the discreteness of zero counts
determines the order of the error when \(m\to\infty\).

\begin{corollary}\label{cor:zeros}
Let \(\chi\) be primitive of conductor \(q\), and let \(N_\chi(t,t+h]\) count all
nontrivial zeros of \(L(s,\chi)\) with ordinates in \((t,t+h]\), with
multiplicity. If \(0<h\le1\) and \(m=\log(h\log T)\to\infty\), then
\begin{equation}\label{eq:zeros}
 W_r\left(\frac{\pi N_\chi(t,t+h]-\tfrac h2\log(qT/(2\pi))}
                  {\sqrt m},\N(0,1)\right)
 \asymp_{\chi,r}m^{-1/2}
\end{equation}
for each fixed \(1\le r<\infty\). For \(\theta_1=\theta_2=\pi/2\),
the left side of \eqref{eq:pair} is also \(\asymp_{\chi,r}m^{-1/2}\).
\end{corollary}

Taking \(h=1\) in the argument case proves that the uniform rate in
\eqref{eq:main} is sharp. Theorem~\ref{thm:modulus} gives a stronger
conclusion for the log moduli of \(\zeta\) at heights \(t\) and
\(t+c/H\), for every sufficiently small fixed \(c>0\).
Even if the Gaussian mean and covariance can both vary with \(T\),
the smallest possible \(W_r\) error for the normalized pair has order
\(\ell^{-1/2}\). This example does not settle the optimal one-point rate.

\subsection{Relation to earlier work}

Selberg's central limit theorem describes the fluctuations of the
logarithm of the zeta function on the critical line
\cite{selberg}. Bourgade \cite[Theorem~1.1]{bourgade} established
a joint limit for complex logarithms at several moving heights.
Hsu and Wong \cite[Theorems~1.1 and~1.3]{hwshift} studied
log-correlations for shifted Dirichlet \(L\)-functions and for Dedekind
zeta functions of quadratic fields, respectively.
The qualitative limit in Corollary~\ref{cor:pair}
can also be recovered by combining the prime-sum limit theorem in
\cite[Proposition~3.1]{bourgade} with the truncation estimate in
\cite[Proposition~3.3]{inoueli}.
To see this, take \(X=T^{1/m^2}\) with \(m\to\infty\). For a fixed real
projection of the normalized sum and difference, write the truncated
prime sum as \(P(t)=\Re\sum_{p\le X}a_pp^{-\ii t}\).
Here \(|a_p|\ll (mp)^{-1/2}\). Write \(t=T+T\omega\) and absorb
\(p^{-\ii T}\) into each coefficient. The largest coefficient tends
to zero and \(\log X/\log T\to0\). The omitted squared coefficient
mass up to \(T\) is \(O(m^{-1}\sum_{X<p\le T}1/p)=O((1+\log m)/m)\).

For independent uniform circle phases the variance of the real
projection is exactly \(\frac12\sum_{p\le X}|a_p|^2\). For the height
average we have
\[
 \operatorname{Var}_t P(t)=\tfrac12\sum_{p\le X}|a_p|^2
                  +O\big(X^2/(mT)\big).
\]
Indeed, \(\sum_{p\le X}|a_p|\ll\sqrt{X/m}\), and every nonzero
frequency in the first two moments has absolute value at least
\(1/X\). Integrating each such term costs \(O(X/T)\) times its
coefficient in absolute value. This gives the displayed error,
including the square of the mean. It tends to zero, so the covariance calculation
in Section~\ref{sec:gauss} gives the required limiting variance.
Proposition~3.3 of \cite{inoueli} with \(k=1\) gives a normalized mean-square
truncation error \(O((1+\log m)/m)\). Removing the higher prime
powers costs \(O(1/m)\) in mean square, as in the proof of
Lemma~\ref{lem:trunc}. The Cram\'er--Wold theorem gives the qualitative
limit. To obtain \eqref{eq:pair} we compare the prime sums at a
longer cutoff.

For two log moduli of \(\zeta\) at separation asymptotic to
\(H^{-\alpha}\), with \(0<\alpha<1\) fixed, Roberts
\cite[Theorem~1]{roberts} states a Dudley bound of order
\((\log\ell)^2/\sqrt\ell\). Hsu and Wong \cite[\S1.1]{hwrate}
discuss the uniformity of the moment estimates in that proof as
the moment order increases. For shifts in \([0,1]\) with this separation,
Corollary~\ref{cor:fixed} gives \(W_r\ll\ell^{-1/2}\) for the same
fixed target. Roberts also reports a Dudley bound for Dirichlet
\(L\)-functions in his dissertation \cite[abstract]{robertsthesis}.

Hsu and Wong \cite[Theorems~1.1 and~1.2]{hwrate} treat a generalized
Dudley distance for shifted Dirichlet \(L\)-functions and obtain faster
bounds in low dimension without shifts. Their Remark~2(ii) raises the
question of higher dimensions. For distinct primitive characters,
\eqref{eq:main} gives a bound \(O_{d,\bchi}(A/\sqrt\ell)\) on the
expectation error for every \(A\)-Lipschitz test in any fixed dimension.
The generalized Dudley distance restricts both the Lipschitz constant
and the size of the test. Our estimate is independent of the latter
bound, since \(W_1\) allows all \(1\)-Lipschitz tests. A Kolmogorov
bound at the same rate would require separate control of indicator
functions. The shifts in \cite{hwrate} may extend beyond the unit
interval. Tudor \cite[Theorem~6]{tudor} states a Wasserstein rate for
a fixed limiting covariance. Section~\ref{sec:example} examines its
separation hypothesis for log moduli.

For the zero-counting problem, see Fujii \cite{fujii} and the
formulation of the mesoscopic central limit theorem in
\cite[Theorem~1.1]{rodgers}. Maples and Rodgers \cite{mr} obtained
central limit theorems for a larger class of zero statistics.
Fan \cite[Theorem~1.2]{fan} studied the joint limit of a common
fluctuation and an argument field in a negative Sobolev space. Point
evaluation is discontinuous in that topology. The finite-dimensional
comparison here retains the dependence of the covariance on the
observation points.

\subsection{Outline of the proof}

We approximate the logarithms by sums over primes up to \(T^{1/D}\)
for a sufficiently large constant \(D\). This costs \(O(1)\) in
unnormalized \(L^r\). Reducing the cutoff to \(T^{o(1)}\) would allow
more moments to be compared at once, but the discarded range could
then contribute an unbounded error. We keep the fixed power and
allocate different polynomial degrees to different prime ranges.

The main argument, in Section~\ref{sec:prime}, compares the phases
generated by one random height with independent circle variables.
For earlier two-point comparisons of barrier events for partial sums
over primes, see Arguin, Bourgade and Radziwi\l\l{}
\cite[Proposition~8]{abr}. We use positive trigonometric kernels
to convert bounds on mixed moments into total variation estimates
for smoothed blocks. For distributional approximation by Chebyshev
moments, see also Musco et al.~\cite{musco}. Our coupling replaces one
block at a time, retaining all the subsequent
blocks. This lets us pay for each replacement on the scale of the
block being changed.

Section~\ref{sec:gauss} treats the independent phases and proves
Theorem~\ref{thm:main}. Saksman and Webb \cite[Theorem~1.7]{sw}
gave a strong Gaussian approximation for a random Euler product.
Our vector argument uses Gaussian replacement separately on dyadic
prime ranges and accommodates a common phase across different characters.
Section~\ref{sec:applications} proves the corollaries. Near critical-line zeros
a large second difference forces a large increment, ruling out a faster
rate for any Gaussian law. Isolated zeros give a sharper exponent
(Theorem~\ref{thm:isolated}) and separate tail bounds
(Theorem~\ref{thm:signed}). A weak-type estimate gives matching bounds
at small thresholds and for the logarithmic derivative
(Theorems~\ref{thm:smalltails} and~\ref{thm:derivtails}).
Section~\ref{sec:krein} gives a second proof of these two theorems
using Krein's spectral shift formula and a second moment of zero
counts. This proof requires no information on isolated zeros.
We give two proofs of the second moment estimate, one based on
the Gaussian approximation and one on Fujii's theorem.
Section~\ref{sec:sharp-phase} determines the best one-sided lower
bound in Lemma~\ref{lem:phase} when the exceptional set is empty.
Section~\ref{sec:two-intervals} determines the least possible
exceptional loss at the optimal quadratic coefficient.
Section~\ref{sec:two-deficit} expresses the deficit as a sum of
nonnegative terms. It characterizes the endpoint scales for which
the two-interval examples force the optimal exceptional length
coefficient at \(C=1/2\).
Section~\ref{sec:phase-split} gives a second proof of the sharp
lower bound by splitting the phase of a Herglotz function.
Section~\ref{sec:optimal-spacing} determines the asymptotically
optimal length of the first interval when the second interval is
fixed. Sections~\ref{sec:phase-local-proof} and~\ref{sec:phase-dual}
derive the phase mass bound by local Stieltjes inversion and by a
subharmonic argument, respectively. The latter argument uses an
equivalent positive-part inequality for the phase and the density.
Section~\ref{sec:unique-length} proves uniqueness of the optimal
length and gives its second-order asymptotics.
Section~\ref{sec:phase-equality} characterizes all measures
attaining equality in the positive-part inequality.
Appendix~\ref{sec:analytic} derives the required local moment
bound for zeros and proves the truncation estimate using the
zero-density theorems of Selberg and Fujii \cite{selberg,fujii}.

\section{Comparing prime sums with independent phases}\label{sec:prime}

Throughout, \(p\) denotes a prime and the \(U_p\) are independent random
variables uniform on the unit circle. Real parts of complex vectors
are taken coordinatewise. Given a real or vector-valued random variable
\(X\), write \(\|X\|_r=(\E|X|^r)^{1/r}\). Subscripts on expectations
indicate the random variables being averaged when there is a choice.

\begin{proposition}\label{prop:prime}
Fix \(d\) and \(1\le r<\infty\). There exists \(D_0=D_0(r,d)\)
such that for each fixed \(D\ge D_0\), with \(y=T^{1/D}\),
\begin{equation}\label{eq:prime}
 W_r\left(\Re\sum_{p\le y}a_p p^{-\ii t},\
           \Re\sum_{p\le y}a_pU_p\right)\ll_{d,r,D}1
\end{equation}
uniformly over all deterministic \(a_p\in\C^d\) with
\(|a_{p,l}|\le p^{-1/2}\) for \(1\le l\le d\).
\end{proposition}

The same \(U_p\) occurs in all coordinates. The proposition requires no
orthogonality of the coefficients. We prove it in the next six steps.

\subsection{Prime blocks and admissible degrees}
Let \(R=\lceil r\rceil\). Since \(W_r\le W_R\), we shall prove the
comparison at order \(R\) throughout this section. Put
\[
 s=R+1,\qquad b_0=4s,\qquad b_j=b_0 2^j,\qquad D_0=1024d b_0.
\]
For \(D\ge D_0\) let
\[
 J=\lceil\log_2\ell\rceil,\qquad y_j=T^{1/(D4^j)}\quad(0\le j\le J).
\]
Let \(\cP_j=\{p:y_{j+1}<p\le y_j\}\) for \(j<J\), and
\(\cP_J=\{p:p\le y_J\}\). Define
\[
 B_j=\Re\sum_{p\in\cP_j}a_p p^{-\ii t},\qquad
 B_j^*=\Re\sum_{p\in\cP_j}a_pU_p,\qquad
 v_j=\begin{cases}1,&j<J,\\ \sqrt\ell,&j=J.\end{cases}
\]
Since \(\ell\le2^J<2\ell\), the smallest cutoff satisfies
\(\log y_J\ge H/(4D\ell^2)\to\infty\).
Mertens' theorem gives \(\sum_{p\in\cP_j}1/p=\log4+o(1)\)
uniformly for \(j<J\), while the sum in the last block is at most
\(\ell+O(1)\). Thus \(\sum_{p\in\cP_j}|a_{p,l}|^2\le C v_j^2\).

For a centered real random variable bounded in absolute value by \(b\),
convexity bounds its exponential moment at \(\lambda\) by
\(\cosh(\lambda b)\le\exp(\lambda^2 b^2/2)\). Independence over the
primes therefore gives
\begin{equation}\label{eq:subg}
 \E\exp(\lambda B^*_{j,l})
 \le\exp\left(\frac{\lambda^2}2\sum_{p\in\cP_j}|a_{p,l}|^2\right),
 \qquad \|B^*_{j,l}\|_k\le C_0 v_j\sqrt k \quad(k\ge1).
\end{equation}
For the second estimate, optimize the exponential bound for both
signs and integrate the resulting tail against \(k u^{k-1}\dd u\).
The constant \(C_0\) is absolute for all sufficiently large \(T\).
Coordinates within a block may be dependent.

\subsection{Mixed moments}

Use \(B\) and \(B^*\) for the full block vectors. If \(Q\) is a
polynomial in \(x_{j,l}\), \(0\le j\le J\), \(1\le l\le d\), write
\(\|Q\|_{\rm c}\) for the sum of the absolute values of its coefficients
in the monomial basis. For each fixed \(C_1>0\), the conditions
\[
 \deg_{x_{j,l}}Q\le b_j,\qquad
 \|Q\|_{\rm c}\le\exp(C_1\ell\log\ell)
\]
imply, uniformly for sufficiently large \(T\),
\begin{equation}\label{eq:transfer}
 \abs{\Et Q(B)-\E Q(B^*)}\le T^{-4/5}.
\end{equation}

Indeed, expand a monomial \(\prod_{j,l}B_{j,l}^{n_{j,l}}\) using
\(\Re z=(z+\bar z)/2\). Each term oscillates as \((u/v)^{\ii t}\)
for positive integers \(u,v\le T^\rho\), where
\[
 \rho=\sum_{j,l}\frac{n_{j,l}}{D4^j}
       \le\frac{2db_0}{D}\le\frac1{512},
 \qquad n=\sum_{j,l}n_{j,l}\le d\sum_j b_j\le4db_0\ell.
\]
By unique factorization, \(u=v\) exactly when the positive and negative
exponents of each prime balance. These are precisely the terms that
survive integration over the independent phases. For \(u\ne v\),
\[
 |\log(u/v)|\ge\frac{|u-v|}{\max(u,v)}\ge T^{-\rho},
 \qquad \abs{\Et (u/v)^{\ii t}}\le2T^{-1+\rho}.
\]
The sum of the absolute coefficients of a single coordinate is at most
\(\sum_{p\le y_j}p^{-1/2}\le2\sqrt{y_j}\). Multiplication gives a bound
\(2^n T^{\rho/2}\) for the expanded monomial, with all multiplicities
included. Its expectation error is at most \(2^{n+1}T^{-1+3\rho/2}\).
Summing with the coefficients of \(Q\) proves \eqref{eq:transfer},
since \(\ell\log\ell=o(\log T)\).

\subsection{A polynomial bound outside a box}
Choose a fixed \(M\ge1\) so large that \(\eta=2C_0\sqrt d/M<1/4\),
and set \(A_j=Mv_j\sqrt{b_j}\). For the variables
\(x_{\ge i}=(x_i,\ldots,x_J)\) define
\[
 \cB_i=\{x_{\ge i}: |x_{j,l}|\le A_j \ \text{for }j\ge i,\ 1\le l\le d\},
 \qquad
 D_i(x)=\prod_{j=i}^J\prod_{l=1}^d
 \left(1+(2x_{j,l}/A_j)^{b_j}\right)-1.
\]
All the degrees are even, so \(D_i\ge\ind_{\cB_i^c}\).
Also \(\|D_i\|_{\rm c}\le3^{d\sum_j b_j}\), since \(A_j\ge1\).
For a nonempty subset \(I\subseteq\{1,\ldots,d\}\) of cardinality \(k\),
H\"older's inequality and \eqref{eq:subg} give
\[
 \E\prod_{l\in I}(2 B^*_{j,l}/A_j)^{b_j}
 \le\prod_{l\in I}\left(2\|B^*_{j,l}\|_{kb_j}/A_j\right)^{b_j}
 \le\eta^{kb_j}.
\]
Expanding within each block and using independence between blocks yields
\[
 \E D_i(B^*)\le\prod_{j=i}^J(1+\eta^{b_j})^d-1
 \le\exp\left(\frac{d\eta^{b_i}}{1-\eta^{b_i}}\right)-1
 \ll_d e^{-c b_i},
\]
where \(c=-\log\eta\). We used
\(\sum_{a\ge0}\eta^{b_i2^a}\le\eta^{b_i}/(1-\eta^{b_i})\).
Applying \eqref{eq:transfer} to the whole polynomial \(D_i\)
gives, for \(V=B\) or \(B^*\),
\begin{equation}\label{eq:tail}
 \Prb(V_{\ge i}\notin\cB_i)\le\E D_i(V)\ll\varepsilon_i,
 \qquad \varepsilon_i=e^{-c b_i}+T^{-4/5}.
\end{equation}
The moment of order \(kb_j\) above was used only for the independent
phases. In \eqref{eq:transfer} each variable still has degree at most
\(b_j\). Applying the same comparison to \(x_{j,l}^{2R}\) gives
\(\|V_{j,l}\|_{2R}\ll_R v_j\) for both vectors, since \(2R\le b_0\).

\subsection{Smoothing the clipped blocks}

Write \([x]_A=\max(-A,\min(x,A))\). For each \(j\) let
\(N_j=1+b_j/s\), an integer, and choose angles \(\omega_{j,l}\)
independently of each other and of the input, with density
\[
 J_j(u)=\frac1{c_j}\abs{\sum_{a=0}^{N_j-1}e^{\ii a u}}^{2s},
 \qquad
 c_j=\int_{-\pi}^{\pi}\abs{\sum_{a=0}^{N_j-1}e^{\ii a u}}^{2s}\dd u,
 \qquad -\pi\le u\le\pi.
\]
This Jackson kernel is an even trigonometric polynomial of degree
\(s(N_j-1)=b_j\). The geometric sum has modulus at most
\(\min(N_j,\pi/|u|)\), and at least \(2N_j/\pi\) for \(|u|\le1/N_j\).
Consequently \(c_j\asymp_s N_j^{2s-1}\). Splitting the moment integral
at \(1/N_j\) and using \(2s>R+1\), we obtain
\[
 \E|\omega_{j,l}|^R
 \ll_s N_j^{1-2s}\left(N_j^{2s}\int_0^{1/N_j}u^R\dd u
                     +\int_{1/N_j}^{\pi} u^{R-2s}\dd u\right)
 \ll_R N_j^{-R}.
\]

For \(V=B\) or \(B^*\), define
\[
 \widehat V_{j,l}=A_j\cos\!\left(
    \arccos\left(\frac{[V_{j,l}]_{A_j}}{A_j}\right)+\omega_{j,l}
                            \right).
\]
The \(L^R\) cost of clipping is at most
\(\|V_{j,l}\|_{2R}\Prb(|V_{j,l}|>A_j)^{1/(2R)}\).
The angular displacement changes the clipped coordinate by at most
\(A_j|\omega_{j,l}|\). Hence \eqref{eq:tail} implies
\begin{equation}\label{eq:smooth}
 \|V_{j,l}-\widehat V_{j,l}\|_R
 \ll v_j\varepsilon_j^{1/(2R)}+\frac{A_j}{b_j},
 \qquad
 \norm{\sum_{j=0}^J(V_j-\widehat V_j)}_R\ll 1.
\end{equation}
For the second estimate, use Minkowski's inequality. Before the last
block the series with terms \(e^{-cb_j/(2R)}\) and \(b_j^{-1/2}\)
are summable. On the last block \(v_J=\sqrt\ell\) and
\(b_0\ell\le b_J<2b_0\ell\). The terms involving \(T^{-4/5}\)
contribute \(O((J+\sqrt\ell)T^{-2/(5R)})\).

\subsection{Total variation after smoothing}

Let \(\mu_i,\nu_i\) be the laws of \(\widehat B_{\ge i}\) and
\(\widehat{B^*}_{\ge i}\), respectively. We claim that
\begin{equation}\label{eq:tv}
 \delta_i:=\|\mu_i-\nu_i\|_{\TV}
   :=\sup_{E\ \mathrm{Borel}}|\mu_i(E)-\nu_i(E)|\ll\varepsilon_i .
\end{equation}
Let \(\phi\) be a real Borel function on \(\cB_i\) with \(|\phi|\le1\).
Write \(K_i\phi(x)=\E_\omega\phi(\widehat x)\) for the average over
the angles with input \(x\). For \(x\in\cB_i\) put
\(x_{j,l}=A_j\cos\alpha_{j,l}\), and let
\(\Phi(\beta)=\phi((A_j\cos\beta_{j,l})_{i\le j\le J,\,1\le l\le d})\).
Translating the angles on the torus gives the pointwise identity
\[
 K_i\phi(x)=\int_{[-\pi,\pi]^{d(J-i+1)}}\!
      \Phi(\beta)\prod_{j=i}^{J}\prod_{l=1}^d
      J_j(\beta_{j,l}-\alpha_{j,l})\,\mathrm d\beta.
\]
Expanding the finite Fourier series of the kernels and integrating
each term is valid for every bounded Borel \(\Phi\). Evenness in
each angle leaves only products of cosines with frequencies at
most \(b_j\) in \(\alpha_{j,l}\). Using
\(T_k(\cos\alpha)=\cos(k\alpha)\) gives a polynomial \(Q_i(x)\)
equal to \(K_i\phi(x)\) throughout the box, of degree at most \(b_j\)
in each \(x_{j,l}\). In particular \(\sup_{\cB_i}|Q_i|\le1\).

Put \(n_i=d\sum_{j=i}^J b_j\). Orthogonality bounds each coefficient
in the basis of products of \(T_{k_{j,l}}(x_{j,l}/A_j)\) by
\(2^{d(J-i+1)}\). The number of terms is at most
\(\prod_{j=i}^J(1+b_j)^d\le2^{n_i}\). The Chebyshev recurrence gives
\(\|T_k\|_{\rm c}\le3^k\), and \(A_j\ge1\), so
\(\|Q_i\|_{\rm c}\le12^{n_i}\). This is admissible in \eqref{eq:transfer}.

For a real polynomial \(P\) of degree at most \(b\) with
\(\sup_{[-1,1]}|P|\le1\), one has
\(|P(z)|\le |T_b(z)|\le(2|z|)^b\) for real \(|z|>1\).
Indeed, a violation of the first bound would allow us to multiply
\(P\) by a scalar of modulus less than one to match \(T_b\) at \(z\).
The difference would also have a root between each two consecutive
extrema of \(T_b\), giving too many roots. The second bound follows
from the explicit formula for \(T_b\) outside the interval.
Apply this inequality one coordinate at a time, taking a supremum
over the remaining intervals at each step. For \(x\notin\cB_i\)
the resulting product is precisely the term in the expansion of
\(D_i(x)\) indexed by all the coordinates outside their intervals.
Consequently
\[
 |K_i\phi(x)-Q_i(x)|
 \le (1+|Q_i(x)|)\ind_{\cB_i^c}(x)\le 2D_i(x).
\]
By \eqref{eq:tail} the error in expectation is \(O(\varepsilon_i)\)
in each model. Applying \eqref{eq:transfer} to \(Q_i\) and taking
\(\phi=\ind_E\) proves \eqref{eq:tv}.

\subsection{Coupling one block while preserving the tail}

Let \(\nu_i^0\) denote the law of the \(i\)-th smoothed independent
block. Take \(\mu_{J+1}=\nu_{J+1}\) to be the unit mass on the empty
tail, so \(\delta_{J+1}=0\). Independence gives
\(\nu_i=\nu_i^0\otimes\nu_{i+1}\), whence
\[
 \|\mu_i-\nu_i^0\otimes\mu_{i+1}\|_{\TV}
 \le\delta_i+\delta_{i+1}.
\]
Write \(P=\mu_i\), \(Q=\nu_i^0\otimes\mu_{i+1}\), and let \(\pi_i\)
drop the current block. These laws can be coupled to agree on all
blocks after \(i\) almost surely. Indeed, let \(\lambda\) have density
\(\min\{\mathrm dP/\mathrm d(P+Q),\mathrm dQ/\mathrm d(P+Q)\}\)
with respect to \(P+Q\). Couple this common part identically.
The residual measures have the same tail marginal, since
\[
 (\pi_i)_\#(P-\lambda)=\mu_{i+1}-(\pi_i)_\#\lambda
                     =(\pi_i)_\#(Q-\lambda).
\]
Here \(\#\) denotes pushforward. If the residual mass is positive,
disintegrate each residual measure over this common marginal. Given
the same tail, sample the two current blocks independently from their
respective conditional laws. Such disintegrations exist on Euclidean
boxes. The chance of a disagreement is at most the residual mass
\(\|P-Q\|_{\TV}\le\delta_i+\delta_{i+1}\).

Consider the successive laws
\[
 P_i=\left(\bigotimes_{j<i}\nu_j^0\right)\otimes\mu_i
       \qquad(0\le i\le J+1).
\]
Thus \(P_0=\mu_0\) and \(P_{J+1}=\nu_0\). In coupling \(P_i,P_{i+1}\)
use the same independent initial blocks on both sides. The difference
of the block sums then has length at most \(2\sqrt d\,A_i\) on the
event of disagreement and vanishes elsewhere. Writing \(S\) for the sum
map, the triangle inequality gives
\[
 W_R(S_\#P_0,S_\#P_{J+1})
 \le 2\sqrt d\sum_{i=0}^J A_i(\delta_i+\delta_{i+1})^{1/R}
 \ll\sum_{i=0}^J A_i\varepsilon_i^{1/R}\ll1.
\]
Indeed, \(A_i\ll\sqrt{b_i}\) for \(i<J\), \(A_J\ll\ell\), and the
exponentially decreasing terms are summable. The remaining terms
are \(O(\ell T^{-4/(5R)})\). Combining this bound with \eqref{eq:smooth}
in each model and using \(W_r\le W_R\) proves
Proposition~\ref{prop:prime}.\hfill\(\square\)

The dependence of the cutoff on the moment order is essential for
general coefficients. For example, take \(d=1\), \(t_0=3T/2\) and
\(a_p=p^{\ii t_0}/\sqrt p\). When \(|t-t_0|\le1/\log y\), every
cosine in the real sum is at least \(\cos 1\). The prime number
theorem and the exponential moment argument of \eqref{eq:subg}
applied to the full independent sum give, respectively,
\[
 \norm{\Re\sum_{p\le y}a_p p^{-\ii t}}_r
 \gg_r \frac{T^{1/(2D)-1/r}}{(\log y)^{1+1/r}},
 \qquad
 \norm{\Re\sum_{p\le y}a_p U_p}_r\ll_r\sqrt\ell .
\]
The difference of the norms is a lower bound for \(W_r\). Thus for
\(D<r/2\) the conclusion of \eqref{eq:prime} fails in this example.

\section{Gaussian approximation and proof of the main theorem}\label{sec:gauss}

\subsection{Independent phases}

\begin{proposition}\label{prop:gauss}
Let \(a_p\) satisfy the coefficient bounds in Proposition~\ref{prop:prime}.
For every \(y\ge2\) and fixed \(1\le r<\infty\),
\begin{equation}\label{eq:gauss}
 W_r\left(\Re\sum_{p\le y}a_p U_p,\N(0,\Sigma)\right)\ll_{d,r}1,
 \qquad \Sigma_{ij}=\tfrac12\Re\sum_{p\le y}a_{p,i}\overline{a_{p,j}}.
\end{equation}
\end{proposition}

\begin{proof}
Write \(V_p=\Re(a_pU_p)\). Take mutually independent centered Gaussian
vectors \(G_p\), independent also of the \(U_p\), with
\(\Cov G_p=\Cov V_p\). The covariance formula follows by integration
on the circle. Write \(S_k,Z_k\) for the respective sums over
\(\mathcal I_k=\{p\le y:2^k\le p<2^{k+1}\}\). Since
\(|V_p|\le\sqrt{d/p}\) and \(\operatorname{tr}(\Cov G_p)\le d/p\),
\[
 \sum_{p\in\mathcal I_k}(\E|V_p|^3+\E|G_p|^3)
 \ll_d\sum_{n\ge2^k}n^{-3/2}\ll_d 2^{-k/2}.
\]

We use the Kantorovich--Rubinstein formula, which expresses \(W_1\)
as the supremum of differences of expectations over all \(1\)-Lipschitz tests.
Convolve a \(1\)-Lipschitz test function \(f\) with the density of
\(\N(0,\tau^2 I_d)\) to obtain \(f_\tau\). Then
\[
 \|f-f_\tau\|_\infty\ll_d\tau,\qquad
 \|D^3f_\tau\|_\infty\ll_d\tau^{-2}.
\]
For the second estimate differentiate the density three times,
subtract \(f(x)\) inside the integral and use
\(|f(x-u)-f(x)|\le |u|\) before rescaling. Replace \(V_p\) by \(G_p\)
one at a time. Conditional on all remaining summands, the constant,
linear and quadratic terms in the Taylor expansions have equal
expectations. The third-order remainder is controlled by the two
bounds above. With \(\tau=2^{-k/6}\) this gives
\[
 W_1(S_k,Z_k)\ll_d\tau+\tau^{-2}2^{-k/2}\ll_d 2^{-k/6}.
\]

Each range satisfies \(\sum_{p\in\mathcal I_k}1/p\ll1\). The argument
of \eqref{eq:subg} and the Gaussian moment bound therefore give
\(\|S_k\|_{2r}+\|Z_k\|_{2r}\ll_{d,r}1\). For \(r=1\) we already
have the required bound. For \(r>1\), put \(F=|S_k-Z_k|\) on an
optimal \(W_1\) coupling. Interpolation yields
\[
 W_r(S_k,Z_k)\le\|F\|_r
 \le\|F\|_1^{1/(2r-1)}\|F\|_{2r}^{1-1/(2r-1)}
 \ll_{d,r}2^{-k/(6(2r-1))}.
\]
Take these couplings independently for distinct \(k\) and apply
Minkowski's inequality. The convergent geometric series proves
\eqref{eq:gauss}.
\end{proof}

Interpolating on separate dyadic ranges keeps the higher moments
bounded. Interpolating once for the entire sum would introduce a
factor depending on \(\log\log(3y)\).

\subsection{Analytic truncation and covariance comparison}

\begin{lemma}\label{lem:trunc}
Fix a primitive Dirichlet character \(\chi\) and \(1\le r<\infty\).
For each sufficiently large fixed \(D\), let \(y=T^{1/D}\). Then
\begin{equation}\label{eq:trunc}
 \frac1T\int_T^{2T+1}\abs{\log L(\tfrac12+\ii u,\chi)
      -\sum_{p\le y}\frac{\chi(p)}{p^{1/2+\ii u}}}^{r}\dd u
 \ll_{r,\chi,D}1 .
\end{equation}
\end{lemma}

Appendix~\ref{sec:analytic} gives a direct proof. One may also use
Inoue and Li \cite[Proposition~3.3]{inoueli}. For a fixed primitive
character, the Dirichlet series, analytic continuation of finite order
after removal of any pole, functional equation and Euler product give
\(L(s,\chi)\in\mathcal S^\dagger\) in their notation. In particular,
their condition (S5) follows from \(\sum_p(\log p)^2/p^2<\infty\).
Mertens' theorem gives \cite[(2.1)]{inoueli} with \(n_F=1\).
The density bound \eqref{eq:density} implies their condition (A3)
upon taking \(\kappa\le1\) and including the \(O_\chi(1)\) zeros
at ordinate zero. The proposition applies to each function separately.
Its polynomial for the horizontal logarithm is
\[
 P_L(s,y)=\sum_{p^j\le y}\frac{\chi(p)^j}{j p^{js}}.
\]
Take \(\sigma=1/2\), \(k=\lceil r/2\rceil\) and \(D\ge4k\), using the
same \(y\) on \([T,2T]\) and \([2T,4T]\). The prime tail in the
moment bound is controlled by
\(\sum_{y<p\le(2T)^{1/k}}1/p=O_{D,k}(1)\). The second normalized
integral enters with a factor of two. Since \(y^k\le T^{1/4}\),
\eqref{eq:mean} bounds the \(2k\)-th moment of the prime squares.
Higher powers converge absolutely. H\"older's inequality gives
\eqref{eq:trunc}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose \(D\) large enough for Lemma~\ref{lem:trunc} for all the
characters in the list and for Proposition~\ref{prop:prime}. Set
\[
 a_{p,j}=e^{-\ii\theta_j}\chi_j(p)p^{-1/2-\ii h_j}.
\]
Use the same \(t\) in every coordinate. Each translated interval is
contained in \([T,2T+1]\), so \eqref{eq:trunc} gives \(L^r\) error
\(O(1)\) in replacing the vector \(Y\) by the prime sum in
\eqref{eq:prime}. Propositions~\ref{prop:prime} and~\ref{prop:gauss}
give \(W_r(Y,\N(0,\Sigma))\ll1\).

View \(\psi=\chi_i\overline{\chi_j}\) as a character modulo the
least common multiple of the two conductors. By uniqueness of the
inducing primitive character, \(\psi\) is principal precisely when
\(\chi_i=\chi_j\). The prime number theorem in progressions for a
fixed modulus gives
\[
 \sum_{p\le x}\psi(p)=\ind_{\{\chi_i=\chi_j\}}\Li(x)
          +O_{\bchi}(x/\log^2 x).
\]
Partial summation against \(x^{-1-\ii(h_i-h_j)}\) incurs a bounded
error uniformly in the shifts, since the derivative has modulus at
most \(2x^{-2}\). In the main integral set \(u=\log x\). Replacing
the lower endpoint \(\log2\) by \(1\) and the upper endpoint \(H/D\)
by \(H\) costs \(O_D(1)\). Taking the real part after multiplying by
the phase in \eqref{eq:gauss} gives
\begin{equation}\label{eq:cov}
 \Sigma_{ij}=\tfrac\ell2(K_T)_{ij}+O_{\bchi,D}(1).
\end{equation}

For positive semidefinite matrices \(A,B\), put
\(\epsilon=\|A-B\|_{\op}\). Then \(C=A+\epsilon I_d\) dominates
both matrices and \(0\le C-B\le2\epsilon I_d\) in the positive
semidefinite order. Add independent Gaussian noise with covariance
\(C-A\) or \(C-B\) to couple each law to \(\N(0,C)\). This proves
\begin{equation}\label{eq:psd}
 W_r(\N(0,A),\N(0,B))\ll_{d,r}\sqrt\epsilon .
\end{equation}
For \(A=\Sigma\), \(B=\ell K_T/2\), equation~\eqref{eq:cov} gives
\(\epsilon=O(1)\) in fixed dimension. Applying \eqref{eq:psd} and
rescaling by \(\sqrt{2/\ell}\) proves \eqref{eq:main}.
\end{proof}

The covariance in \eqref{eq:cov} is that of the independent prime
model. For the logarithms themselves, the \(W_2\) estimate gives
\(\Cov(Y_i,Y_j)=\ell(K_T)_{ij}/2+O_{d,\bchi}(\sqrt\ell)\).
Indeed, couple \(Y\) to \(Z\sim\N(0,\ell K_T/2)\) with
\(\|Y-Z\|_2=O(1)\). Then \(\|Y\|_2+\|Z\|_2=O(\sqrt\ell)\) and
\(|\E Y|=O(1)\). The assertion follows by expanding
\(Y_iY_j-Z_iZ_j\) and applying Cauchy--Schwarz.

\section{Consequences of the covariance formula}\label{sec:applications}

\subsection{Approximation by a fixed Gaussian}

Take all phases equal to zero. For \(0<\delta\le1\), split the
integral in \eqref{eq:kernel} at \(\min(H,1/\delta)\). Below this
point use \(1-\cos v=O(v^2)\). Above it integration by parts gives a
bounded integral. The case \(\delta=0\) is immediate. Thus, uniformly,
\[
 (K_T)_{ij}=b_{ij,T}+O(\ell^{-1}).
\]
The matrix \((b_{ij,T})\) itself can fail to be positive semidefinite.
For example, take three copies of the same character at shifts
\(0,3/(4H),3/(2H)\). The adjacent pairs have overlap one, while the
first and third coordinates have overlap strictly less than one.
Three variables of variance one cannot have these correlations.

\begin{proof}[Proof of Corollary~\ref{cor:fixed}]
The entrywise limit \(K\) of \(K_T\) is positive semidefinite.
Let \(Z_T\sim\N(0,K_T)\), \(Z\sim\N(0,K)\), and put
\[
 D_T=\max_{i,j}\abs{\sqrt{1-b_{ij,T}}-\sqrt{1-k_{ij}}}.
\]
Apply the \(1\)-Lipschitz function \(x\mapsto |x_i-x_j|/\sqrt2\)
to each Gaussian. Since \(W_r\ge W_1\) and
\(|\sqrt a-\sqrt b|\le\sqrt{|a-b|}\) for \(a,b\ge0\), we have
\[
 W_r(Z_T,Z)\ge\sqrt{2/\pi}\,D_T-O(\ell^{-1/2}).
\]

For the upper bound we identify all coordinates that agree in the
limiting Gaussian. The triangle inequality
\(\delta_{ij}\le2\max(\delta_{ia},\delta_{aj})\) gives
\[
 k_{ij}\ge\min(k_{ia},k_{aj}).
\]
Indeed, taking the truncated logarithm and dividing by \(\ell\)
costs at most \((\log2)/\ell\) when all three characters agree.
Otherwise the right side is zero. For each \(0<u\le1\), the relation
\(k_{ij}\ge u\) is therefore an equivalence relation. Its indicator
matrix is positive semidefinite and integrating these matrices in \(u\)
gives \(K\). Take one representative from each class at \(u=1\).
The corresponding principal submatrix \(K^\circ\) is positive definite,
since the restricted indicator matrix equals the identity on an
interval of positive length just below \(1\).

Replace each coordinate of \(Z_T\) by its representative coordinate.
For two indices in the same class the variance of the difference is
\(2(1-(K_T)_{ij})\), so this step costs \(O_{d,r}(D_T+\ell^{-1/2})\)
in \(L^r\). For the representative submatrices \(A=K_T^\circ\),
\(B=K^\circ\), each entry of \(A-B\) is \(O(D_T+\ell^{-1})\), by
factoring the difference of squares. Put \(X=A^{1/2}-B^{1/2}\). Then
\[
 A^{1/2}X+XB^{1/2}=A-B,\qquad
 \|X\|_{\mathrm F}\le\frac{\|A-B\|_{\mathrm F}}{\sqrt{\lambda_{\min}(B)}}.
\]
To see the Frobenius norm inequality, take eigenbases of \(A\) on
the left and \(B\) on the right. Each entry of \(X\) is multiplied
by a sum of square roots at least \(\sqrt{\lambda_{\min}(B)}\).
We can now couple the two representative vectors by applying the
two square roots to a common standard Gaussian. Duplicating the
representatives increases the cost by at most \(\sqrt d\). This gives
\[
 W_r(Z_T,Z)\ll_{K,d,r}D_T+\ell^{-1/2}.
\]

By \eqref{eq:main} and the two bounds, the asserted rate is equivalent
to \(D_T=O(\ell^{-1/2})\). When \(k_{ij}<1\) the cutoff is eventually
inactive. Rationalizing the difference of square roots gives the
first condition in \eqref{eq:criterion}. When \(k_{ij}=1\), we need
\(\max(0,\log(\delta_{ij}H))=O(1)\), with the maximum taken as zero
at coincidence. This is the second condition.
\end{proof}

\subsection{The sum and the difference at two heights}

\begin{proof}[Proof of Corollary~\ref{cor:pair}]
The phases cancel in \eqref{eq:kernel}. For \(1\le m=\log(hH)\le\ell\)
the off-diagonal entry of \(K_T\) is
\(1-m/\ell+O(\ell^{-1})\). By \eqref{eq:psd} the cost of changing
the covariance of the unnormalized Gaussian from \(\ell K_T/2\) to
\[
 C=\frac12\begin{pmatrix}\ell&\ell-m\\\ell-m&\ell\end{pmatrix}
\]
is \(O_r(1)\). Under \(\N(0,C)\) the sum and the difference are
independent Gaussians with variances \(2\ell-m\) and \(m\), respectively.
The linear map taking these two combinations and dividing by their
standard deviations has operator norm \(\sqrt{2/m}\). Applying it
to the unnormalized comparison in Theorem~\ref{thm:main}, with the
covariance change above, proves \eqref{eq:pair}.
\end{proof}

One can compute the leading error in approximating by the degenerate
limit. Let \(G\) be standard normal and \(c_r=(\E|G|^r)^{1/r}\).
Under the hypotheses of Corollary~\ref{cor:pair}, if \(m\to\infty\)
and \(m=o(\ell)\), then
\begin{equation}\label{eq:diagonal}
 W_r(R_T,(G,G))
 = c_r\sqrt{m/\ell}+O_{\chi,r}(\ell^{-1/2}+m/\ell)
 \sim c_r\sqrt{m/\ell}.
\end{equation}
Indeed, in orthonormal sum and difference coordinates a Gaussian
with covariance \(2C/\ell\) has the form
\((\sqrt{2-m/\ell}\,G_1,\sqrt{m/\ell}\,G_2)\) for independent standard
normals \(G_1,G_2\). The target becomes \((\sqrt2G,0)\). Every
coupling costs at least the \(L^r\) norm of the second coordinate.
Taking \(G=G_1\) gives an upper bound exceeding this by at most
\(c_r|\sqrt{2-m/\ell}-\sqrt2|=O_r(m/\ell)\). The comparison with
\(R_T\) costs \(O_{\chi,r}(\ell^{-1/2})\), as above.

\subsection{A test for the fixed-covariance rate}\label{sec:example}

Take two copies of \(\zeta\), both phases zero, and shifts \(0,h(T)\)
where \(h(T)=\exp(-\ell^{3/4})\). The limiting correlation vanishes,
but \((K_T)_{12}=\ell^{-1/4}+O(\ell^{-1})\). The bounds in the proof
of Corollary~\ref{cor:fixed} give
\[
 W_r(R_T,\N(0,I_2))\asymp_r\ell^{-1/4}.
\]

This example applies to the real-part assertion in Theorem~6 of
Tudor \cite[version~1, \S3.2]{tudor}. In that paper's notation take
\(d=1\), \(f_T^{(0)}=0\) and \(f_T^{(1)}=h(T)\). The distance in
equation~(44) is \(W_1\). Both \(\log h(T)/\ell\) and
\(\log(1/h(T))/\ell\) tend to zero, so equation~(58) gives zero
off-diagonal correlation under either sign convention. With unit
marginal variances the target is \(\N(0,I_2)\). Equation~(62) would
require
\(\sum_{p\le T}\cos(h(T)\log p)/p=O(1)\). Partial summation as in
\eqref{eq:cov} gives \(\ell^{3/4}+O(1)\).

We give a direct test of the asserted rate on the sampling interval
\([0,T]\) of \cite{tudor}, independently of Theorem~\ref{thm:main}.
Let \(R_T(v)\) denote the same normalized pair evaluated at height
\(v\), and write \(\E_I\) for the uniform average over \(v\in I\).
For \(f(x)=\cos((x_1-x_2)/\sqrt2)\) we claim that
\[
 \E_{[0,T]} f(R_T(v))-e^{-1/2}
   =\tfrac12e^{-1/2}\ell^{-1/4}
      +O\!\left(\sqrt{(1+\log\ell)/\ell}\right).
\]
Since \(f\) is \(1\)-Lipschitz and its expectation under \(\N(0,I_2)\)
is \(e^{-1/2}\), this excludes an \(O(\ell^{-1/2})\) bound under
the limit assumption alone.

Put \(X=T^{1/\ell^2}\), \(h=h(T)\), and set
\[
 a_p=\frac{1-p^{-\ii h}}{\sqrt{p\ell}},\qquad
 P(v)=\Re\sum_{p\le X}a_p p^{-\ii v},\qquad
 P^*=\Re\sum_{p\le X}a_p U_p .
\]
On each interval \([U,2U]\) with \(U=T/2^j\ge\sqrt T\), \(j\ge1\),
apply \eqref{eq:trunc} at height \(U\) with \(r=2\) and a fixed
sufficiently large \(D\). Keep the same shift \(h(T)\) and the same
normalization \(\sqrt{\ell/2}\) throughout. For large \(T\),
\(X\le U^{1/D}\), and the squared coefficients between these
cutoffs sum to \(O((1+\log\ell)/\ell)\).
By \eqref{eq:mean} with \(k=1\) and the Lipschitz bound for cosine,
\[
 \E_{[U,2U]}\abs{f(R_T(v))-\cos P(v)}
    \ll\sqrt{(1+\log\ell)/\ell}.
\]
These intervals leave at most \(2\sqrt T\) uncovered, at a cost
\(O(T^{-1/2})\) in the full average by boundedness.

Let \(k=\lfloor\ell\rfloor\). For \(1\le j\le2k\), expand \(P^j\).
The frequencies have the form \(\log(u/w)\) with \(u,w\le X^j\).
Those with \(u=w\) give the independent moment, and the others
have modulus at least \(X^{-j}\). The coefficient sum in absolute
value is at most \((4\sqrt X)^j\), so
\[
 \abs{\E_{[0,T]}P^j-\E(P^*)^j}
    \le 2\cdot4^j T^{-1} X^{3j/2}\le T^{-1/2}.
\]
Since \(h\log X\to\infty\), partial summation gives
\[
 \sigma_X^2=\tfrac12\sum_{p\le X}|a_p|^2
 =\frac1\ell\sum_{p\le X}\frac{1-\cos(h\log p)}p
 =1-\ell^{-1/4}+O((1+\log\ell)/\ell).
\]
Matching ordered prime tuples gives
\(\E|P^*|^{2k}\le k!(\sum_{p\le X}|a_p|^2)^k\le 3^k k!\).
Taylor expansion of cosine through degree \(2k-1\) gives
\[
 \abs{\E_{[0,T]}\cos P(v)-\E\cos P^*}
 \ll T^{-1/2}+\frac{3^k k!}{(2k)!}
 \ll T^{-1/2}+(3/k)^k.
\]
Finally the individual circle averages are
\(1-|a_p|^2/4+O(|a_p|^4)\). Their product is real and equals
\[
 \E\cos P^*=\exp(-\sigma_X^2/2+O(\ell^{-2})),
\]
since \(\sum_{p\le X}|a_p|^4\ll\ell^{-2}\). Expanding the exponential
and combining the estimates proves the claim.

\subsection{Zero counts and sharpness}

\begin{proof}[Proof of Corollary~\ref{cor:zeros}]
Let \(a\in\{0,1\}\) satisfy \(\chi(-1)=(-1)^a\). Set
\[
 \vartheta_\chi(v)=\frac v2\log(q/\pi)
     +\Im\log\Gamma\big((1/2+a+\ii v)/2\big),\qquad
 S_\chi(v)=\Im\log L(\tfrac12+\ii v,\chi).
\]
Choose a continuous logarithm of the gamma function on the right
half-plane. For endpoints away from the ordinates of zeros we have
\begin{equation}\label{eq:count}
 \pi N_\chi(t,t+h]=\vartheta_\chi(t+h)-\vartheta_\chi(t)
                      +S_\chi(t+h)-S_\chi(t).
\end{equation}
To verify the factor \(\pi\), consider the completed function
\[
 \Lambda_\chi(s)=(q/\pi)^{(s+a)/2}\Gamma((s+a)/2)L(s,\chi).
\]
Along the path from \(1/2+\ii t\) through \(2+\ii t\) and
\(2+\ii(t+h)\) to \(1/2+\ii(t+h)\), its argument increment is the
right side of \eqref{eq:count}. The branch at real part \(2\) agrees
with the horizontal continuation. Complete the positively oriented
rectangle by reversing the reflected path across the critical line.
By the functional equation
\(\Lambda_\chi(s)=\epsilon_\chi\overline{\Lambda_\chi(1-\bar s)}\),
the second path has the same argument increment. The root number is
constant and there are no poles at these heights. The argument principle
proves \eqref{eq:count}, including for complex characters.

Stirling's formula gives
\(\vartheta_\chi'(v)=\tfrac12\log(qv/(2\pi))+O(1/v)\).
With \(b_T=\tfrac h2\log(qT/(2\pi))\) it follows that
\[
 \abs{\vartheta_\chi(t+h)-\vartheta_\chi(t)-b_T}
       \le\tfrac h2\log2+O(h/T).
\]
Use \eqref{eq:pair} with \(\theta_1=\theta_2=\pi/2\) and project
onto the negative of the second coordinate. The last bound and
\eqref{eq:count} prove the upper bound in \eqref{eq:zeros}.

For the reverse bound, the function
\(f_T(x)=\cos(2\sqrt m\,x+2b_T)/(2\sqrt m)\) is \(1\)-Lipschitz.
Let \(X\) be the normalized count in \eqref{eq:zeros} and let \(G\)
be standard normal. Integrality and the Gaussian characteristic
function give
\[
 W_r(X,G)\ge W_1(X,G)\ge\abs{\E f_T(X)-\E f_T(G)}
 =\frac{1-e^{-2m}\cos(2b_T)}{2\sqrt m}
 \ge\frac{1-e^{-2m}}{2\sqrt m}.
\]
At \(x=(S_\chi(t+h)-S_\chi(t))/\sqrt m\) the cosine in \(f_T\)
is at least \(\cos(\log2+O(1/T))>1/2\) for large \(T\), by
\eqref{eq:count} and \(h\le1\). The Gaussian expectation is
\(O(e^{-2m}/\sqrt m)\). This proves a lower bound of the same order
for the argument difference. Projection therefore gives the desired
lower bound in \eqref{eq:pair}.
\end{proof}

The same estimates hold with the exact gamma increment as center
in \eqref{eq:zeros}. For \(h=1\), we have \(m=\ell\) and the
projection of \(R_T\) onto \((-1,1)/\sqrt2\) is precisely the
normalized argument increment. The projected comparison Gaussian
has variance \(1+O(\ell^{-1})\), so its distance from a standard
normal is \(O_r(\ell^{-1})\) by a common-normal coupling. The
lower bound for the increment thus proves sharpness of
\eqref{eq:main} over the full class of phases.

\subsection{Sharpness for two log moduli}\label{sec:modulus-lower}

The lattice of zero counts supplied the lower bound in
Corollary~\ref{cor:zeros}. For log moduli we use the singularities
at critical-line zeros. Write \(F(v)=\log|\zeta(1/2+\ii v)|\).
For \(h=c/H\), the increment \(D_h(t)=F(t+h)-F(t)\) is the log
modulus of the ratio
\[
 \frac{\zeta(1/2+\ii t+\ii c/H)}{\zeta(1/2+\ii t)}.
\]
This ratio occurs at \(s=-c/(2\pi)\) in the stochastic zeta conjecture
of Chhaibi, Najnudel and Nikeghbali \cite[Conjecture~4.1]{cnn}
and in \cite[Conjecture~1.1]{nn} with heights uniform on \([0,T]\).
Under the Riemann hypothesis, Rodgers
\cite[Theorem~1.4]{ratios} bounds moments of microscopic ratios when
the denominator is off the critical line. Under the same hypothesis,
Ye \cite[Theorem~1]{ye} proves an asymptotic formula for an average
of two ratios with positive horizontal shifts in both denominators.
Here both arguments of the ratio lie on the critical line.
Under the Riemann hypothesis, Lugar, Milinovich and Quesada-Herrera
\cite[Theorem~1.3.1]{lmq} relate the
second moment of this increment to the variance of zero counts.
We derive a consequence for the prescribed Gaussian in
Section~\ref{sec:lmq}. Theorems~\ref{thm:modulus}--\ref{thm:derivtails} are unconditional.

\begin{theorem}\label{thm:modulus}
There are absolute constants \(b,c_0,N,T_0>0\) such that whenever
\(T\ge T_0\), \(0<c\le c_0\) and \(h=c/H\), we have
\[
 \Prb\big(|F(t+h)-F(t)|\ge L\big)
    \ge bc\,e^{-N(L-2)}\qquad(L\ge2).
\]
Let \(Y=(F(t),F(t+h))\) and let \(R_T\) and \(K_T\) be as in
Theorem~\ref{thm:main}. For \(1\le r<\infty\),
\[
 W_r(R_T,\N(0,K_T))\ge \frac{(bc/2)^{1/r}}{\sqrt\ell}.
\]
For every fixed \(c\in(0,c_0]\) and every fixed \(1\le r<\infty\),
\[
 \inf_{\mu\in\R^2,\,\Sigma\succeq0}
 W_r(R_T,\N(\mu,\Sigma))\asymp_{c,r}\ell^{-1/2}.
\]
The infimum is over all bivariate Gaussian laws, including singular
ones, and is taken separately for each \(T\).
\end{theorem}

\begin{proof}
\emph{Selection of critical-line zeros.}
Let \(\mathcal C\) be the multiset of ordinates in \([T+1,2T-1]\)
of all critical-line zeros of \(\zeta\). By Karatsuba
\cite[p.~524, equation~(3)]{karatsuba}, for
\(\alpha=27/82+1/10000\) the interval \([U,U+U^\alpha)\)
contains \(\gg U^\alpha\log U\) ordinates of critical-line zeros
of odd order. Starting at \(U=T+1\), take consecutive intervals of
this form contained in \([T+1,2T-1]\). Their total length is
\(T-O(T^\alpha)\), whence \(\#\mathcal C\gg TH\).

Write \(\rho=\beta+\ii\gamma_\rho\) for a nontrivial zero and put
\[
 A(v)=\sum_\rho\frac{1}{1+H^2(v-\gamma_\rho)^2}.
\]
This sum includes all nontrivial zeros with multiplicity, even those
off the line. Equation~\eqref{eq:local} in Appendix~\ref{sec:analytic}
with exponent two gives \(\int_T^{2T}A(v)^2\dd v\ll T\).
For \(\zeta\) this bound also follows from Maples and Rodgers
\cite[Corollary~4.2]{mr} with \(k=2\),
\(\eta(x)=(1+4\pi^2x^2)^{-1}\) and a smooth compactly supported
nonnegative weight majorizing one on \([1,2]\). Indeed, the suprema
of \(\eta\) over unit intervals with integer endpoints are summable
and their tail term \(\epsilon_T(\eta)\) is \(O((\log T)/\sqrt T)\).

For \(\gamma\in\mathcal C\) and \(|v-\gamma|\le1/H\), termwise
comparison gives \(A(\gamma)\le3A(v)\). At most \(2A(v)\) of these
intervals cover any \(v\). Hence
\[
 \sum_{\gamma\in\mathcal C} A(\gamma)
 \le\frac{3H}{2}\sum_{\gamma\in\mathcal C}
       \int_{\gamma-1/H}^{\gamma+1/H} A(v)\dd v
 \le 3H\int_T^{2T} A(v)^2\dd v\ll TH .
\]
Choose a sufficiently large fixed integer \(M\) so that \(\gg TH\)
members of \(\mathcal C\) have \(A(\gamma)\le M\). Each retained
ordinate has at most \(5M\) ordinates within \(2/H\), counting itself
and multiplicities. Greedy selection gives a set \(\mathcal G\) of at
least \(\kappa_0 TH\) such ordinates, separated by more than \(2/H\),
for an absolute \(\kappa_0>0\).

\emph{A large second difference.}
Put \(N=4M+1\) and suppose \(0<c\le1/(8N)\). Fix \(L\ge2\) and set
\[
 C_*=4M\log(1+4N)+M/4+2,\qquad
 \epsilon=(1+\exp(2NL+C_*))^{-1/2}.
\]
Thus \(0<\epsilon<1/2\). Take \(|v-\gamma|\le\epsilon h\) for
some \(\gamma\in\mathcal G\), discarding the null set where \(v+jh\)
is a zero ordinate for some integer \(|j|\le N\).
Call a zero near if \(|\gamma_\rho-\gamma|\le1/H\). There are at
most \(2M\) near zeros. For each one, each of the two inequalities
\(|v\pm nh-\gamma_\rho|<h/4\) excludes at most one integer \(n\).
Thus at most \(4M\) integers are excluded, and there is an
\(n\in\{1,\ldots,N\}\) for which
\[
 |v+nh-\gamma_\rho|\ge h/4,\qquad |v-nh-\gamma_\rho|\ge h/4
 \qquad\text{for every near zero.}
\]
The integer \(n\) may depend on \(v\). The step \(h\) is fixed.

Put \(s=1/2+\ii v\), \(a=nh\), and
\(\xi(s)=\tfrac12 s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)\). The
Hadamard product, with the constant and linear terms canceling,
gives
\[
 \log\abs{\frac{\xi(s+\ii a)\xi(s-\ii a)}{\xi(s)^2}}
   =\sum_\rho\log\abs{1+\frac{a^2}{(s-\rho)^2}} .
\]
The series converges absolutely away from the excluded ordinates
by the unit-interval zero count. Removing the elementary and gamma
factors costs \(O(a^2/T)\) by Stirling's formula for the second
derivative along the vertical line.

For the selected critical zero \(1/2+\ii\gamma\) the summand is
\[
 \log\abs{1-\frac{a^2}{(v-\gamma)^2}}
 \ge\log(\epsilon^{-2}-1).
\]
For every other near zero, including each additional copy of the
selected zero, the choice
of \(n\) gives \(|s\pm\ii a-\rho|\ge h/4\), whence
\[
 |s-\rho|\le |s\pm\ii a-\rho|+a
       \le(1+4N)|s\pm\ii a-\rho|.
\]
Thus the combined contribution of the remaining near zeros is at
least \(-4M\log(1+4N)\). For a far zero put
\(d_\rho=|\gamma_\rho-\gamma|>1/H\). We have
\(|s-\rho|\ge d_\rho/2\), and hence
\(|a^2/(s-\rho)^2|\le4(Nc)^2\le1/16\). Using
\(\log|1+z|\ge-2|z|\) for \(|z|\le1/2\), we obtain the lower bound
\[
 -8a^2\sum_{\rho\ {\rm far}} d_\rho^{-2}
 \ge -16(aH)^2 A(\gamma)\ge-M/4
\]
for the sum over all far zeros. The error from removing the
elementary and gamma factors is at most one for all sufficiently
large \(T\), uniformly in \(c\) and \(L\). It follows that
\[
 \begin{aligned}
 F(v+a)+F(v-a)-2F(v)
 &\ge\log(\epsilon^{-2}-1)-4M\log(1+4N)-M/4-1\\
 &=2NL+1.
 \end{aligned}
\]

\emph{Return to the prescribed step.}
Telescoping the two differences gives \(2n\le2N\) signed
increments of step \(h\). Thus some \(-N\le j<N\) satisfies
\[
 |F(v+(j+1)h)-F(v+jh)|\ge L.
\]
Let \(E\) be the union of the intervals
\(|v-\gamma|\le\epsilon h\) for \(\gamma\in\mathcal G\), with the
exceptional null set removed. They are disjoint, so
\(|E|\ge2\epsilon\kappa_0 cT\). Since the selected ordinates lie in
\([T+1,2T-1]\) and \((N+\epsilon)h<1\), each translate \(E+jh\),
\(|j|\le N\), lies in \([T,2T]\). For
\(B=\{v\in[T,2T]:|F(v+h)-F(v)|\ge L\}\) we have
\[
 E\subseteq\bigcup_{j=-N}^{N-1}(B-jh),\qquad
 2\epsilon\kappa_0 cT\le |E|\le2N|B|.
\]
Since \(\epsilon\ge e^{-NL-C_*/2}/\sqrt2\), this proves the tail
bound with
\[
 b=\frac{\kappa_0}{\sqrt2\,N}\exp(-2N-C_*/2).
\]
The union over the \(2N\) translates allows \(n\) to depend on \(v\).
The step \(h\) is the same throughout.

\emph{Comparison with Gaussian laws.}
Write \(\Delta x=x_2-x_1\). For any coupling of \(Y\) and a random
vector \(G\) with a finite \(r\)-th moment, the event
\(\{|\Delta Y|\ge L,\ |\Delta G|\le L-1\}\) forces
\(|Y-G|\ge1/\sqrt2\). Consequently
\[
 W_r(Y,G)\ge\frac1{\sqrt2}
 \left(bc\,e^{-N(L-2)}-\Prb(|\Delta G|>L-1)\right)_+^{1/r},
 \qquad L\ge2,
\]
where \(u_+=\max(u,0)\). First take \(Z\sim\N(0,\ell K_T/2)\).
By \eqref{eq:kernel},
\[
 \E(\Delta Z)^2=\int_1^H(1-\cos(hu))\frac{\dd u}{u}
             \le h^2H^2/4=c^2/4.
\]
Set \(c_0=\min\{1/(8N),2b\}\). For \(G=Z\) and \(L=2\) the
probability subtracted above is at most \(c^2/4\le bc/2\).
Multiplying the bound by \(\sqrt{2/\ell}\) proves the stated
estimate for the prescribed covariance.

Now fix \(c\in(0,c_0]\). By Theorem~\ref{thm:main} at order one,
\[
 \E|\Delta Y|\le \E|\Delta Z|+\sqrt2\,W_1(Y,Z)\ll1.
\]
To obtain a positive lower bound for \(W_1(Y,G)\) over all Gaussian
vectors \(G\), it suffices to consider those with \(W_1(Y,G)\le1\).
For these, \(\E|\Delta G|\le\E|\Delta Y|+\sqrt2\le C\) with an
absolute \(C\). Writing \(\Delta G\sim\N(u,s^2)\), we have
\[
 |u|\le C,\qquad s\sqrt{2/\pi}=\E|\Delta G-u|\le2C.
\]
Hence there are absolute constants \(\alpha>0\) and \(L_0\ge2\)
such that \(\Prb(|\Delta G|>L-1)\le2e^{-\alpha L^2}\) for every
\(L\ge L_0\), including when \(s=0\). Choose \(L=L(c)\ge L_0\)
so large that \(2e^{-\alpha L^2}\le bc\,e^{-N(L-2)}/2\).
The coupling bound at order one now gives \(W_1(Y,G)\gg_c1\)
uniformly over all Gaussian laws. Since \(W_r\ge W_1\) and scaling
by \(\sqrt{2/\ell}\) maps the class of Gaussian laws onto itself,
this proves the lower bound for the infimum. The upper bound
follows from Theorem~\ref{thm:main} by taking \(\N(0,K_T)\).
\end{proof}

\subsection{A sharper tail bound from isolated zeros}\label{sec:isolated}

In the proof of Theorem~\ref{thm:modulus}, nearby zeros can force us
to take a second difference with step \(nh\) and then to split it
into \(2n\) increments. At a zero separated from both its neighbors
we can take \(n=1\). Lamzouri's theorem on isolated zeros supplies
the common input for this refinement and Theorem~\ref{thm:signed}.

\begin{theorem}\label{thm:isolated}
There are absolute constants \(b_1,c_1,T_1>0\) such that for
\(T\ge T_1\), \(0<c\le c_1\) and \(h=c/\log T\),
\[
 \Prb\big(|F(t+h)-F(t)|\ge L\big)
       \ge b_1 c\,e^{-(L-2)}\qquad(L\ge2).
\]
In particular, one may take \(N=1\) in Theorem~\ref{thm:modulus}
after adjusting the absolute constants.
\end{theorem}

\begin{proof}
\emph{Isolated zeros in the sampling interval.}
Order the positive ordinates \(\gamma_1\le\gamma_2\le\cdots\) of
all nontrivial zeros of \(\zeta\), counting multiplicities. Write
\(N_\zeta(U)=\#\{j:\gamma_j\le U\}\), and let \(B_0(U,1/6)\) count
the indices \(j\ge2\) with \(\gamma_j\le U\) for which
\[
 \min\{\gamma_j-\gamma_{j-1},\,\gamma_{j+1}-\gamma_j\}
       >\frac{\pi}{3\log U}.
\]
Lamzouri \cite[Theorem~1.1, (1.5)]{lamzouri} proved unconditionally that
\[
 \liminf_{U\to\infty}\frac{B_0(U,1/6)}{N_\zeta(U)}\ge0.50875.
\]
Apply this with \(U=2T\) and retain the ordinates in \([T+1,2T-1]\).
Denote their set by \(\mathcal S\). By the Riemann--von Mangoldt
formula, \(N_\zeta(T+1)/N_\zeta(2T)=1/2+o(1)\), and the last unit
interval contains \(O(H)\) ordinates. Thus
\[
 \#\mathcal S\ge B_0(2T,1/6)-N_\zeta(T+1)-O(H)
 \ge \big(0.50875-\tfrac12-o(1)\big)N_\zeta(2T)\gg TH .
\]
The strict excess over \(1/2\) is what permits this subtraction.

Each \(\gamma\in\mathcal S\) occurs only once. A zero off the critical
line would have a distinct reflected zero with the same ordinate.
Hence \(\rho_\gamma=1/2+\ii\gamma\) is a simple zero. Put
\(\delta=\pi/6\). Since \(\log(2T)\le2H\), every other nontrivial
zero \(\rho=\beta+\ii\gamma_\rho\) satisfies
\[
 d_\rho:=|\gamma_\rho-\gamma|>\delta/H.
\]

\emph{Controlling the other zeros.}
For the function \(A\) used in the proof of Theorem~\ref{thm:modulus}
we need only the first moment
\[
 \int_T^{2T}A(v)\dd v
 =\sum_\rho\int_T^{2T}\frac{\dd v}{1+H^2(v-\gamma_\rho)^2}\ll T .
\]
Indeed, the \(O(TH)\) zeros with \(0<\gamma_\rho\le4T\) each
contribute at most \(\pi/H\) to the integral. For the remaining
zeros, \(|v-\gamma_\rho|\gg T+|\gamma_\rho|\) throughout the interval.
The unit-interval zero count gives
\[
 \sum_{\gamma_\rho\notin(0,4T]}
 \frac{1}{1+H^2(v-\gamma_\rho)^2}
 \ll H^{-2}\sum_{m\ge0}\frac{\log(3+m)}{(T+m)^2}
 \ll \frac{1}{TH}.
\]
Let \(I_\gamma=[\gamma-\delta/(3H),\gamma+\delta/(3H)]\).
These intervals are disjoint and contained in \([T,2T]\).
For \(v\in I_\gamma\), the inequality
\(1+(x+y)^2\le3(1+x^2)\) for \(|y|\le1\) gives
\(A(\gamma)\le3A(v)\) term by term. Consequently
\[
 \sum_{\gamma\in\mathcal S}A(\gamma)
 \le\frac{9H}{2\delta}\sum_{\gamma\in\mathcal S}
                 \int_{I_\gamma} A(v)\dd v\ll TH .
\]
Since \(\#\mathcal S\gg TH\), the average of \(A(\gamma)\) on
\(\mathcal S\) is bounded by an absolute constant. Taking \(M_1\)
twice this upper bound retains at least half the ordinates. Thus
for an absolute \(\kappa>0\),
\[
 \mathcal G_1=\{\gamma\in\mathcal S:A(\gamma)\le M_1\},
 \qquad \#\mathcal G_1\ge\kappa TH .
\]

\emph{A second difference at the prescribed step.}
Take \(c>0\) so small that
\[
 c\le\delta/4,\qquad 8c^2(1+\delta^{-2})M_1\le1 .
\]
Fix \(L\ge2\), set \(\eta=(1+\exp(2L+3))^{-1/2}\), and take
\(|v-\gamma|\le\eta h\) with \(\gamma\in\mathcal G_1\).
Omit the null set where any of \(v,v-h,v+h\) is a zero ordinate.
For \(s=1/2+\ii v\), the symmetric Hadamard product used above gives
\[
 F(v+h)+F(v-h)-2F(v)
 =\sum_\rho\log\abs{1+\frac{h^2}{(s-\rho)^2}}+O(h^2/T).
\]
Indeed, put \(g(v)=\log|\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)|\).
Stirling's formula gives \(g''(u)\ll T^{-1}\) for \(|u-v|\le h\), so
\[
 \abs{g(v+h)+g(v-h)-2g(v)}
 =\abs{\int_{-h}^h(h-|w|)g''(v+w)\dd w}\ll h^2/T .
\]
This error is at most one in absolute value for all sufficiently large
\(T\), uniformly in \(c\) and \(L\). The term for \(\rho_\gamma\) is
\[
 \log\abs{1-\frac{h^2}{(v-\gamma)^2}}
 \ge\log(\eta^{-2}-1)=2L+3 .
\]
For \(\rho\ne\rho_\gamma\), we have
\(|s-\rho|\ge d_\rho-\eta h\ge d_\rho/2\) and hence
\(\abs{h^2/(s-\rho)^2}\le4(c/\delta)^2\le1/4\).
Using \(\log|1+z|\ge-2|z|\) for \(|z|\le1/2\) yields
\[
 \begin{aligned}
 \sum_{\rho\ne\rho_\gamma}\log\abs{1+\frac{h^2}{(s-\rho)^2}}
 &\ge -8h^2\sum_{\rho\ne\rho_\gamma}d_\rho^{-2}\\
 &\ge -8c^2(1+\delta^{-2})A(\gamma)\ge-1 .
 \end{aligned}
\]
Here \(d_\rho^{-2}\le H^2(1+\delta^{-2})/(1+H^2d_\rho^2)\)
because \(Hd_\rho>\delta\). It follows that
\[
 F(v+h)+F(v-h)-2F(v)\ge2L+1.
\]

\emph{Measuring the two translates.}
The last difference is
\(D_h(v)-D_h(v-h)\), so at least one of \(|D_h(v)|\) and
\(|D_h(v-h)|\) is at least \(L\). Let \(E\) be the union of the
intervals \([\gamma-\eta h,\gamma+\eta h]\) for
\(\gamma\in\mathcal G_1\), with the exceptional null set removed.
They are disjoint since \(2\eta h<\delta/H\). Both \(v\) and \(v-h\)
lie in \([T,2T]\) for \(v\in E\), since \((1+\eta)h<1\). Thus for
\(B=\{u\in[T,2T]:|D_h(u)|\ge L\}\) we have
\[
 E\subseteq B\cup(B+h),\qquad
 2\kappa cT\eta\le 2\eta h\,\#\mathcal G_1=|E|\le2|B|.
\]
Since \(1+e^{2L+3}\le2e^{2L+3}\), division by \(2T\) gives
\[
 \Prb(|D_h(t)|\ge L)\ge\kappa c\eta
 \ge \frac{\kappa e^{-3/2}}{\sqrt2}\,c e^{-L}
 = b_1 c\,e^{-(L-2)},\qquad b_1=\frac{\kappa e^{-7/2}}{\sqrt2}.
\]
Choose \(c_1\) to satisfy the two restrictions on \(c\) above and
\(c_1\le2b_1\). Then \(c^2/4\le b_1c/2\), as required for the
prescribed covariance in Theorem~\ref{thm:modulus}. Its comparison
with arbitrary Gaussian laws now applies with \(N=1\) and \(b=b_1\).
\end{proof}

\subsection{Lower bounds for the two tails separately}\label{sec:signed}

The second difference in Theorem~\ref{thm:isolated} gives a large
positive increment or a large negative one. To estimate each tail,
we control the variation of \(F\) after subtracting its logarithmic
singularity at a positive proportion of the isolated zeros.
Recall that \(D_h(t)=F(t+h)-F(t)\) and \(H=\log T\).

\begin{theorem}\label{thm:signed}
There exist absolute constants \(b_2,c_2,C,T_2>0\) such that for
\(T\ge T_2\), \(0<c\le c_2\), \(h=c/H\) and \(L\ge0\),
\[
 \min\big\{\Prb(D_h(t)\ge L),\,\Prb(D_h(t)\le-L)\big\}
 \ge \frac{b_2 c}{\exp(L+Cc)-1}.
\]
In particular, each probability is \(\gg c e^{-L}\) for \(L\ge1\)
and \(\gg\min\{1,c/L\}\) for \(0<L\le1\).
\end{theorem}

\begin{proof}
\emph{The regular part at an isolated zero.}
Use the set \(\mathcal G_1\) constructed in the proof of
Theorem~\ref{thm:isolated}. It contains at least \(\kappa TH\) ordinates
in \([T+1,2T-1]\). For each \(\gamma\in\mathcal G_1\), the zero
\(\rho_\gamma=1/2+\ii\gamma\) is simple, \(A(\gamma)\le M_1\), and
every other nontrivial zero \(\rho=\beta+\ii\gamma_\rho\) satisfies
\(d_\rho=|\gamma_\rho-\gamma|>\delta/H\), where \(\delta=\pi/6\).
Fix
\[
 a=\delta/16,\qquad u=a/H,\qquad
 I_\gamma=[\gamma-4u,\gamma+4u].
\]
On \(I_\gamma\) put \(R_\gamma(x)=F(x)-\log|x-\gamma|\), using
the smooth extension at \(x=\gamma\) given by the simple zero.
For \(s_x=1/2+\ii x\) and \(\rho\ne\rho_\gamma\),
\[
 |s_x-\rho|\ge d_\rho-4u\ge d_\rho/2.
\]
In the Hadamard product for \(\xi\), remove the factor
\(s_x-\rho_\gamma\) before taking the logarithm of the modulus.
Two derivatives in \(x\) annihilate the affine terms, and
\[
 \frac{\dd^2}{\dd x^2}\log|s_x-\rho|
      =\Re\frac{1}{(s_x-\rho)^2}.
\]
The resulting series converges absolutely and uniformly on
\(I_\gamma\), since its terms are bounded by \(4d_\rho^{-2}\).
The elementary and gamma factors contribute \(O(1/T)\) as before.
Consequently, for an absolute constant \(K\),
\[
 \sup_{x\in I_\gamma}|R_\gamma''(x)|
 \le 4\sum_{\rho\ne\rho_\gamma}d_\rho^{-2}+O(T^{-1})
 \le 4H^2(1+\delta^{-2})M_1+O(T^{-1})\le KH^2 .
\]

\emph{A mean bound at a fixed auxiliary step.}
To control the first derivative, we first show that for some
absolute \(A_0>0\),
\[
 \int_T^{2T}|D_u(x)|\dd x\le A_0T .
\]
Choose a sufficiently large fixed \(D\ge4\) in Lemma~\ref{lem:trunc}
at order two for the character of conductor one. Write
\(y=T^{1/D}\) and \(P(x)=\sum_{p\le y}p^{-1/2-\ii x}\).
Since \(0<u<1\), both integration intervals are contained in
\([T,2T+1]\). Taking real parts in \eqref{eq:trunc} therefore gives
\[
 \frac1T\int_T^{2T}\abs{D_u(x)-\Re\big(P(x+u)-P(x)\big)}^2\dd x\ll1.
\]
Applying \eqref{eq:mean} with \(k=1\) to the difference of the
prime sums costs at most a factor \(1+1/T\) when we restrict its
average to \([T,2T]\). Since \(y\le T^{1/4}\), we obtain
\[
 \begin{aligned}
 \frac1T\int_T^{2T}|P(x+u)-P(x)|^2\dd x
 &\le 2(1+1/T)\sum_{p\le y}\frac{|p^{-\ii u}-1|^2}{p}\\
 &\ll u^2\sum_{p\le y}\frac{(\log p)^2}{p}
 \ll u^2(\log y)^2\ll1 .
 \end{aligned}
\]
The penultimate estimate follows by partial summation from
\(\sum_{p\le z}\log p\ll z\). This proves the mean bound by
Cauchy--Schwarz.

\emph{A uniform derivative bound on many intervals.}
The intervals \(J_\gamma=[\gamma+u,\gamma+2u]\) are disjoint and
lie in \([T,2T]\). Choose \(B>2A_0/(a\kappa)\). The number of
intervals on which \(|D_u(x)|>B\) everywhere is at most
\[
 \frac{A_0T}{Bu}=\frac{A_0}{Ba}TH<\frac{\kappa}{2}TH.
\]
Thus there is a subset \(\mathcal G_2\subseteq\mathcal G_1\) of size
at least \(\kappa TH/2\) such that for each \(\gamma\in\mathcal G_2\)
some \(x\in J_\gamma\) satisfies \(|D_u(x)|\le B\). As
\(u\le x-\gamma\le2u\), we have
\[
 |R_\gamma(x+u)-R_\gamma(x)|
 \le B+\log\frac{x+u-\gamma}{x-\gamma}\le B+\log 2 .
\]
The mean value theorem gives a point \(x_0\in[x,x+u]\) with
\(|R_\gamma'(x_0)|\le(B+\log2)/u\). Since \(x_0\in[\gamma+u,\gamma+3u]\),
every point of \(I_\gamma\) lies within \(7u\) of \(x_0\). Hence
\[
 \sup_{I_\gamma}|R_\gamma'|
 \le\frac{B+\log2}{u}+7uKH^2\le CH,\qquad
 C=\max\left\{\frac1a,\frac{B+\log2}{a}+7aK\right\}.
\]
The set \(\mathcal G_2\) and this bound are independent of \(c\) and \(L\).

\emph{The two signs.}
Take \(c_2=a\), \(0<c\le c_2\) and \(L\ge0\). Put
\[
 w=\frac{h}{\exp(L+Cc)-1}.
\]
Even at \(L=0\) the denominator is at least \(Cc\), so
\(w\le1/(CH)\le u\). For \(\gamma\in\mathcal G_2\) and \(0<z\le w\),
we have \(z+h\le2u\). For each \(\sigma\in\{-1,1\}\) it follows that
\[
 \begin{aligned}
 &F(\gamma+\sigma(z+h))-F(\gamma+\sigma z)\\
 &\quad=\log(1+h/z)+R_\gamma(\gamma+\sigma(z+h))-R_\gamma(\gamma+\sigma z)\\
 &\quad\ge\log(1+h/z)-CHh
 \ge \log(1+h/w)-Cc=L .
 \end{aligned}
\]
For \(\sigma=1\) this is \(D_h(\gamma+z)\ge L\), whereas
for \(\sigma=-1\) it gives \(D_h(\gamma-z-h)\le-L\).
Thus the positive event contains \((\gamma,\gamma+w]\) and the
negative event contains \([\gamma-h-w,\gamma-h)\). Both intervals
lie in \(I_\gamma\subset[T,2T]\). The \(I_\gamma\) are disjoint
because \(8u<\delta/H\). Counting intervals for each sign separately,
we obtain
\[
 \Prb(\pm D_h(t)\ge L)
 \ge\frac{\#\mathcal G_2}{T}\,w
 \ge \frac{\kappa}{2}\frac{c}{\exp(L+Cc)-1}.
\]
This proves the assertion with \(b_2=\kappa/2\). For \(L\ge1\) the
denominator is at most \(e^{Cc_2}e^L\). For \(0<L\le1\) it is
at most \(e^{1+Cc_2}(L+Cc)\), and \(c/(L+c)\ge\frac12\min\{1,c/L\}\).
\end{proof}

\emph{Comparison with earlier results.}
Under the Riemann hypothesis Bui, Florea and Milinovich
\cite[Lemma~2.1]{bfm} compare \(\log|\zeta'(\rho)|\) and
\(\log|\zeta(\rho+1/H)|\) at separated zeros. Lamzouri
\cite[Lemma~4.4, (4.6)]{lamzouri} bounds absolute increments
averaged over shifts. Here both signs are controlled at each prescribed step.

Let \(P\) have degree \(n\) and \(n\) distinct real roots \(\gamma_j\)
with consecutive gaps greater than \(h\). Set \(E=\bigcup_j[\gamma_j-h,\gamma_j]\).
Qu and Jiang \cite[(2.4), (2.8)]{qujiang} give
\[
 \left|\left\{x\in\R\setminus E:
 \left(\frac{P(x+h)}{P(x)}\right)^{\!\pm1}>\lambda\right\}\right|
       =\frac{nh}{\lambda-1}\qquad(\lambda>1).
\]
For \(\zeta\) we must also control the remaining factors on the selected
intervals. A related local expansion with a bounded holomorphic remainder
on typical cells appears in \cite[Appendix~C.11, (C.18)]{speiser}.

\subsection{Matching bounds at small thresholds}\label{sec:smalltails}

Write \(H=\log T\) and \(h=c/H\). We now show that the lower
bound in Theorem~\ref{thm:signed} has the correct order up to level one.
In the local decompositions below we use the actual log modulus away
from critical-line zeros and extend the regular parts through those
zeros. The values assigned on exceptional ordinates do not affect
the probabilities.

\begin{theorem}\label{thm:smalltails}
For all sufficiently large \(T\), uniformly for \(0<c\le H\) and \(L>0\),
\[
 \Prb\big(|D_h(t)|\ge L\big)\ll\min\{1,c/L\}.
\]
Consequently, for each \(\sigma\in\{-1,1\}\),
\[
 \Prb\big(\sigma D_h(t)\ge L\big)\asymp\min\{1,c/L\}
 \qquad(0<c\le c_2,\quad 0<L\le1),
\]
where \(c_2\) is as in Theorem~\ref{thm:signed}. The implied constants
are absolute.
\end{theorem}

\begin{proof}
\emph{A local representation.}
Cover \([T,2T]\) by the unit intervals \([j,j+1]\) that meet it,
with \(j\) integral. For each \(j\), let \(\mathcal Z_j\) consist of
all nontrivial zeros \(\rho=\beta+\ii\gamma\) with
\(j-1\le\gamma\le j+3\), counted with multiplicity.
Thus \(n_j=\#\mathcal Z_j\ll H\). Put \(a_\rho=|\beta-1/2|\) and
\[
 \phi_\rho(v)=\tfrac12\log\big((v-\gamma)^2+a_\rho^2\big),\qquad
 E_j(v)=F(v)-\sum_{\rho\in\mathcal Z_j}\phi_\rho(v).
\]
On \([j,j+2]\), every real singularity cancels with its full multiplicity.
The resulting smooth extension satisfies
\(\sup_{[j,j+2]}|E_j'|\le K H\) for an absolute \(K\ge1\).

Indeed, for \(s=1/2+\ii v\) off the zeros and \(s_0=2+\ii v\),
the Hadamard product gives
\[
 \frac{\xi'}{\xi}(s)-\frac{\xi'}{\xi}(s_0)
 =\sum_\rho\left(\frac1{s-\rho}-\frac1{s_0-\rho}\right).
\]
Outside \(\mathcal Z_j\) the distance \(|v-\gamma|\) exceeds one.
The sum of the absolute differences there is
\(\ll\sum_{k\ge1}k^{-2}\log(3+T+k)\ll H\) by the unit-interval
zero count. The terms \(1/(s_0-\rho)\) inside \(\mathcal Z_j\)
contribute \(O(n_j)\). Stirling's formula and the absolutely convergent
series for \(\zeta'/\zeta\) at \(s_0\) give
\(\zeta'/\zeta(s)=\sum_{\mathcal Z_j}1/(s-\rho)+O(H)\).
Taking the negative imaginary part gives the claimed derivative bound
since \(-\Im(1/(s-\rho))=\phi_\rho'(v)\). Continuity gives the bound
at the removed singularities as well.

\emph{A weak-type estimate.}
For \(\Im z>0\) put
\[
 G_j(z)=\sum_{\rho\in\mathcal Z_j}\frac1{z-\gamma+\ii a_\rho},
 \qquad Q_{j,h}(z)=\int_0^h G_j(z+v)\dd v .
\]
For \(Q=G_j\) or \(Q=Q_{j,h}\), put \(m=n_j\) or \(m=hn_j\),
respectively. Write \(q(t)=\lim_{\eta\downarrow0}\Re Q(t+\ii\eta)\)
where the limit exists. We will use
\begin{equation}\label{eq:weak}
 \left|\{t\in\R:|q(t)|\ge\lambda\}\right|
 \le\frac{2\pi m}{\lambda}\qquad(\lambda>0).
\end{equation}
This is a form of the weak-type inequality of Loomis
\cite[(1.1)--(1.4)]{psz}. Indeed, each summand of \(G_j\) is the
Cauchy transform, with kernel \(1/(z-y)\), of the Poisson probability
measure centered at \(\gamma\) with scale \(a_\rho\), interpreted as
a point mass when \(a_\rho=0\). Integrating the translates from
\(0\) to \(h\) gives a positive measure of mass \(hn_j\).
The sharper constant \(\pi\) in place of \(2\pi\) follows from
Govorov and Grushevskii \cite[Theorem~9]{govorov} applied to \(-Q/\pi\).
See also Komarov \cite[Theorems~1.1 and~4.2]{komarov}.
For completeness we prove \eqref{eq:weak} directly.

In the upper half-plane \(Q\) is holomorphic, \(\Im Q\le0\), and
\(Q(z)=m/z+O_{j,h}(|z|^{-2})\) as \(|z|\to\infty\).
For \(s>0\) let \(W(z)=1-(1+\ii Q(z)/s)^{-1}\).
Writing \(1+\ii Q/s=p+\ii r\), we have \(p\ge1\) and
\[
 \Re W=1-\frac{p}{p^2+r^2}\ge0,\qquad
 \Re W\ge\tfrac12\quad\text{if }|\Re Q|\ge s ,
\]
since then \(p^2+r^2\ge p^2+1\ge2p\).
Fix \(\eta>0\). Integrate \(W\) along the segment from
\(-R+\ii\eta\) to \(R+\ii\eta\), closing by the upper semicircle
centered at \(\ii\eta\). The expansion
\(W(z)=\ii m/(sz)+O_{j,h,s}(|z|^{-2})\) makes the arc integral tend
to \(-\pi m/s\). Taking real parts gives
\[
 \int_{\R}\Re W(t+\ii\eta)\dd t=\frac{\pi m}{s},\qquad
 \left|\{t:|\Re Q(t+\ii\eta)|\ge s\}\right|\le\frac{2\pi m}{s}.
\]
For \(0<s<\lambda\), each point where \(|q(t)|\ge\lambda\) belongs
to the latter set for all sufficiently small \(\eta\). Fatou's lemma
followed by \(s\uparrow\lambda\) proves \eqref{eq:weak}.

\emph{Boundary values and increments.}
For \(Q=Q_{j,h}\), integration at positive height gives
\[
 \Re Q_{j,h}(t+\ii\eta)
 =\frac12\sum_{\rho\in\mathcal Z_j}
 \log\frac{(t+h-\gamma)^2+(a_\rho+\eta)^2}
           {(t-\gamma)^2+(a_\rho+\eta)^2}.
\]
Thus \(q(t)=\sum_{\mathcal Z_j}(\phi_\rho(t+h)-\phi_\rho(t))\)
except possibly at finitely many endpoints. The formula holds even
when a zero lies strictly between the endpoints. As \(h\le1\),
for almost every \(t\in[j,j+1]\) we have
\[
 |D_h(t)-q(t)|=|E_j(t+h)-E_j(t)|\le KHh=Kc.
\]
When \(L>2Kc\), apply \eqref{eq:weak} at \(\lambda=L/2\). On this unit interval
the set where \(|D_h|\ge L\) has measure at most
\(4\pi hn_j/L\ll c/L\). Summing over at most \(T+2\) intervals
and dividing by \(T\) gives the upper bound, using also the trivial
bound one. For \(0<L\le2Kc\) the trivial bound alone suffices.
The lower bound for each sign follows from Theorem~\ref{thm:signed}.
\end{proof}

\subsection{The logarithmic derivative on the critical line}\label{sec:derivtails}

Off the zeros \(F'(t)=-\Im(\zeta'/\zeta)(1/2+\ii t)\). Values at
the exceptional ordinates may be assigned arbitrarily.

\begin{theorem}\label{thm:derivtails}
For each \(\sigma\in\{-1,1\}\), uniformly for all sufficiently large
\(T\) and all \(x\ge0\),
\[
 \Prb\left(\sigma\frac{F'(t)}{\log T}\ge x\right)
 \asymp\frac{1}{1+x},
\]
with absolute implied constants.
\end{theorem}

\begin{proof}
For the lower bound, fix \(T\ge T_2\) and \(x\ge0\), and take \(L=cx\)
in Theorem~\ref{thm:signed}. As \(c\downarrow0\),
\(D_{c/H}(t)/c\to F'(t)/H\) almost surely. The closed-set inequality
for weak convergence gives
\[
 \Prb\big(\sigma F'(t)/H\ge x\big)
 \ge\limsup_{c\downarrow0}\Prb\big(\sigma D_{c/H}(t)\ge cx\big)
 \ge\lim_{c\downarrow0}\frac{b_2c}{e^{c(x+C)}-1}=\frac{b_2}{x+C}.
\]
For the upper bound, use \(Q=G_j\) in the preceding proof.
For almost every \(t\in[j,j+1]\) its boundary real part is
\(q(t)=\sum_{\mathcal Z_j}\phi_\rho'(t)=F'(t)-E_j'(t)\).
If \(x>2K\) and \(|F'(t)|\ge xH\), then \(|q(t)|\ge xH/2\).
By \eqref{eq:weak} the exceptional length in this interval is at most
\(4\pi n_j/(xH)\ll1/x\). Summing and dividing by \(T\) proves
the estimate for \(x>2K\), and the bound one suffices for \(0\le x\le2K\).
\end{proof}

The upper bound also follows from \cite[Appendix~C.11, (C.17)]{speiser},
which treats the modulus of the full logarithmic derivative.
In the notation of \cite[(9)]{speiser}, \(\Re A_T=2F'/H\).
The two tail limits in \cite[Theorem~5, (10)]{speiser} concern
subsequential limiting laws, with the height limit taken first.
Theorem~\ref{thm:derivtails} allows \(x\) to depend arbitrarily on \(T\).
For a Cauchy limit of the normalized logarithmic derivative, see
Sodin \cite[Section~3.4.5]{sodin} under the Riemann hypothesis and
Najnudel and Nikeghbali \cite[Theorem~1.1]{nncauchy} under a condition
on the horizontal displacements of the zeros. Their weak-type
estimate \cite[Proposition~8.6, (8.21)]{nncauchy} concerns the
correction from zeros off the line.
For a distribution theorem to the right of the critical line,
in a range where \((2\sigma-1)\log T\to\infty\), see Lester
\cite[Theorem~1]{lester}.

\subsection{A second proof via Krein's spectral shift formula}\label{sec:krein}

We give a proof of Theorems~\ref{thm:smalltails} and~\ref{thm:derivtails}
that allows multiple zeros and requires no spacing condition.
We use the spectral shift to bound each tail from below in terms
of the number of critical-line zeros. For the derivative this gives
the full lower bound.
For increments, translating a point mass through a distance \(h\)
spreads it over an interval of length \(h\). The resulting loss can
be absorbed at sufficiently small levels. We cover the remaining
levels by proving a separate lower bound at level one, using the
second moment of a zero count. The bounds in
Lemma~\ref{lem:phase} suffice for both applications. We study
the optimal constants separately in Sections~\ref{sec:sharp-phase}
and~\ref{sec:two-intervals}.

We use Karatsuba's positive proportion of critical-line zeros,
counted with multiplicity. For a stronger proportion involving
simple zeros see the preprint of Alp\"oge and Furman
\cite[Theorem~A]{af}. The argument below needs no simplicity assumption.

\begin{lemma}\label{lem:phase}
Let \(\mu\) be a finite positive measure on \(\R\) of mass \(m>0\).
Suppose that the Cauchy transform
\[
 Q(z)=\int_{\R}\frac{\dd\mu(v)}{z-v}\qquad(\Im z>0)
\]
has finite boundary values \(Q(t+\ii0)=q(t)-\ii p(t)\) almost
everywhere, so \(p\ge0\). Let \(E\subset\R\) be measurable with
finite length and suppose that, for some \(0\le m_0\le m\),
\[
 \int_{\R\setminus E}p(t)\dd t\le\pi(m-m_0).
\]
For either sign \(\sigma\) and every \(u>0\),
\begin{equation}\label{eq:phase-bounds}
 \frac{m_0^2}{4mu}-|E|
 \le \left|\{t\in\R:\sigma q(t)>u\}\right|
 \le \frac{2m}{u}.
\end{equation}
\end{lemma}

\begin{proof}
For \(s>0\) put
\[
 \mathcal D_s(z)=1-\sigma Q(z)/s,\qquad
 \Phi_s(z)=\sigma\Im\log\mathcal D_s(z).
\]
Since \(\Im Q(z)<0\), the sign of \(\Im\mathcal D_s(z)\) is \(\sigma\).
The principal logarithm is holomorphic here and
\(0<\Phi_s(z)<\pi\). We take the phase on the real axis by a limit
from the upper half-plane. In particular, when \(\mathcal D_s(t+\ii0)<0\)
is real, the limiting argument is \(\sigma\pi\).

The rank-one case of Krein's trace formula \cite{krein} gives
\begin{equation}\label{eq:phase-mass}
 \int_{\R}\Phi_s(t+\ii0)\dd t=\frac{\pi m}{s}.
\end{equation}
To check the normalization, let \(A\) be multiplication by \(v\) on
its natural domain in \(L^2(\mu)\) and let
\(V_sf=(\sigma/s)(\int f\dd\mu)\mathbf{1}\). The constant function
\(\mathbf{1}\) has squared norm \(m\). Thus \(V_s\) is self-adjoint
of rank one and
\[
 \operatorname{Tr} V_s=\sigma m/s,\qquad
 \det\big(I+V_s(A-z)^{-1}\big)
 =1+\frac{\sigma}{s}\int_{\R}\frac{\dd\mu(v)}{v-z}=\mathcal D_s(z).
\]
The argument tends to zero along the positive imaginary axis.
The spectral shift function is therefore
\(\pi^{-1}\lim_{\eta\downarrow0}\arg\mathcal D_s(t+\ii\eta)\) and its
integral is \(\operatorname{Tr}V_s\), by Yafaev
\cite[Theorem~2.1]{yafaev}. Multiplication by \(\sigma\pi\)
gives \eqref{eq:phase-mass}. For the rank-one phase representation
see also Poltoratski \cite[Section~3, (3.1)--(3.3) in the arXiv version]{polt}.

One can verify \eqref{eq:phase-mass} directly without any moment
condition on \(\mu\). The bounded harmonic function \(\Phi_s\) has
almost everywhere boundary values and is their Poisson integral.
Consequently
\[
 \pi y\Phi_s(\ii y)
 =\int_{\R}\frac{y^2}{t^2+y^2}\Phi_s(t+\ii0)\dd t .
\]
Since \(|\ii y/(\ii y-v)|\le1\), dominated convergence gives
\(\ii y Q(\ii y)\to m\). Expanding the logarithm at one yields
\(y\Phi_s(\ii y)\to m/s\). Monotone convergence on the right gives
\eqref{eq:phase-mass}.

Write \(B_u=\{t:\sigma q(t)>u\}\). On \(B_u\) the real part of
\(\mathcal D_u(t+\ii0)\) is negative, so \(\Phi_u(t+\ii0)\ge\pi/2\).
This proves the upper bound in \eqref{eq:phase-bounds}. It holds
also for \(\sigma q\ge u\) by taking levels increasing to \(u\).
For \(s>u\) and almost every \(t\notin B_u\) the real part of
\(\mathcal D_s(t+\ii0)\) is positive, whence
\[
 \Phi_s(t+\ii0)=\arctan\frac{p(t)}{s-\sigma q(t)}
 \le\frac{p(t)}{s-u}.
\]
Bound the phase by \(\pi\) on \(B_u\cup E\) and integrate on the
complement. By \eqref{eq:phase-mass},
\[
 |B_u|\ge\frac m s-\frac{m-m_0}{s-u}-|E|.
\]
For \(m_0>0\) take \(s=2mu/m_0\). The difference of the fractions
is \(m_0^2/(2u(2m-m_0))\ge m_0^2/(4mu)\). For \(m_0=0\)
the lower bound is trivial.
\end{proof}

The rank-one representation in \cite[Section~3]{polt} is given
for bounded operators. The trace-class perturbation formula in
\cite[Theorem~2.1]{yafaev} also covers multiplication by \(v\)
when the support of \(\mu\) is unbounded.

The one-sided upper bound in \eqref{eq:phase-bounds} also follows
from Govorov and Grushevskii \cite[Theorem~8, (63)]{govorov}.
Take \(f=-Q/\pi\), reverse the sign and set the level to \(u/\pi\).
Their estimate includes non-strict levels.

On the circle \(\mathbb T\), let \(\omega\) denote normalized arc length and
let \(\nu\) be a finite positive measure. Write
\[
 \widetilde\nu(x)=\operatorname{p.v.}\!\int
       \cot\!\left(\frac{x-y}{2}\right)\dd\nu(y),\qquad
 \Lambda=\{d\nu_{\rm ac}/d\omega>0\}.
\]
Put \(A(t)=\pi^{-1}\arctan(\nu(\mathbb T)/t)\) and
\(S_\sigma(t)=\{\sigma\widetilde\nu>t\}\) for \(t>0\).
Tsereteli \cite[Lemma~1, (1)--(3)]{tser77} proved
\(\big|\omega(S_\sigma(t))-A(t)\big|\le\omega(\Lambda)\).
Poltoratski \cite[Theorem~1.2 and Corollary~1.3 in the author's version]{poltdist}
obtained
\[
 A(t)-\omega(\Lambda)\le
 \omega(S_\sigma(t)\setminus\Lambda)\le A(t).
\]
See also Cima, Matheson and Ross \cite[Theorem~8.1]{cmr}.
Here \(\Lambda\) is the full set of positive density.
In Lemma~\ref{lem:phase} the set \(E\) may omit part of this set.
The hypothesis controls the integral of the density outside \(E\).

For a purely singular measure on the line, the one-sided length
is exactly \(m/u\) by the extension of Boole's identity due to
Hru\v{s}\v{c}\"ev and Vinogradov \cite{hv}, as recorded in
\cite[(1.5)]{psz}. See also Aizenman and Warzel
\cite[Proposition~2.6]{aw} and reflection. For a fixed measure
the large-level limit of \(u|\{\sigma q>u\}|\) is the mass of
its singular part \cite[(1.8)]{psz}. See also Bercovici and Timotin
\cite[Theorems~2.2--2.3]{bt}.

Tsereteli also studied the distribution of conjugate functions
on the circle. To compare the roles of the level and the exceptional
set, put \(f=\mathrm d\nu_{\rm ac}/\mathrm d\omega\). Under a
logarithmic integrability condition, the main theorem as stated
in the summary of \cite{tser1} gives an \(L^1(0,\infty)\) estimate
for the error
\[
 \frac1\pi\left(
  \arctan\frac{\int_{\{f>t\}}f\dd\omega}{t}
  +\arctan\frac{\nu_{\rm s}(\mathbb T)}{t}\right)
  -\omega(S_\sigma(t)).
\]
Here the density determines the set \(\{f>t\}\) at each level.
For a class of decreasing functions related to the logarithmic
condition, see Ephremidze \cite[p.~13, after (11)]{eph}.
Salimov \cite[p.~99, (1) and reference~2]{salimov} also attributes
to \cite{tser1} the cancellation formula
\[
 \lim_{R\to\infty}\int_{\{|\widetilde\nu|\le R\}}
                      \widetilde\nu\dd\omega=0
\]
for finite positive measures. The limit is unchanged by a fixed
positive rescaling of the kernel. For symmetry and related metric
properties see Tsereteli \cite{tsernote,tsersym,tsermetric}.

On the line Tsereteli's normalization in \cite{tser2} is \(q/\pi\).
Theorem~2 there controls an error integrated over the levels
under a logarithmic integrability condition. Theorem~5 and the
sentence following it give, for positive measures,
the limits of \(u|\{\sigma q>u\}|\) at zero and infinity, namely
\(m\) and the singular mass, respectively \cite[pp.~30--31]{tser2}.
Another quantitative extension of Boole's identity is due to
Matsaev and Sodin \cite{ms}. For a positive measure, the regularized
inverse Hilbert transform of the signed distribution function
of its Hilbert transform is nonnegative and has \(L^1\)-norm
equal to the absolutely continuous mass
\cite[Theorem~3.1 and Corollary~3.6 in the arXiv version]{mos}.
We use \eqref{eq:phase-bounds} at individual finite levels for
measures that vary with the height and the step.

\begin{proof}[Alternative proof of Theorems~\ref{thm:smalltails} and~\ref{thm:derivtails}]
\emph{The two kernels.}
For a finite multiset \(\mathcal Z\) of nontrivial zeros, write
\(n=\#\mathcal Z\) and let \(n_0\) count its critical-line zeros
with multiplicity. As in Section~\ref{sec:smalltails}, put
\[
 G(z)=\sum_{\rho\in\mathcal Z}\frac{1}{z-\gamma+\ii a_\rho},
 \qquad Q_h(z)=\int_0^h G(z+v)\dd v,\qquad a_\rho=|\beta-1/2|.
\]
We use the following choices, writing \(V(t)\) for the statistic
and \(y\) for the threshold.
\[
\begin{array}{c|ccccc}
 V & Q & r & m & m_0 & y\\ \hline
 F' & G & 1 & n & n_0 & xH\\
 D_h & Q_h & h & hn & hn_0 & L
\end{array}
\]
In both cases \(Q\) has the positive measure representation in
Lemma~\ref{lem:phase}, obtained from Poisson measures and their
translates. An empty multiset contributes zero. Write \(q-\ii p\)
for the boundary value. A zero off the line contributes to \(p\)
the kernel
\[
 \frac{a_\rho}{(t-\gamma)^2+a_\rho^2}
 \quad\text{or}\quad
 \int_0^h\frac{a_\rho\dd v}{(t+v-\gamma)^2+a_\rho^2},
\]
of integral \(\pi r\). For a zero on the line the contribution to
\(p\) is zero almost everywhere for \(G\). For \(Q_h\) it equals
\[
 \lim_{\eta\downarrow0}\int_0^h
 \frac{\eta\dd v}{(t+v-\gamma)^2+\eta^2}
 =\pi\ind_{(\gamma-h,\gamma)}(t)
\]
away from the endpoints, by the arctangent primitive. The real part
is the sum of the derivatives \(\phi_\rho'(t)\) or the sum of the
differences \(\phi_\rho(t+h)-\phi_\rho(t)\), respectively, as in
Section~\ref{sec:smalltails}.
Thus both boundary values exist almost everywhere, even when the
step crosses a zero. We take \(E=\varnothing\) for \(G\) and
\(E=\bigcup_{\beta=1/2}[\gamma-h,\gamma]\) for \(Q_h\), with the
union restricted to \(\mathcal Z\). Then
\[
 \int_{\R\setminus E}p(t)\dd t\le\pi r(n-n_0),\qquad
 |E|\le hn_0\quad\text{in the increment case}.
\]

\emph{Upper bounds.}
For the unit intervals and multisets \(\mathcal Z_j\) of
Section~\ref{sec:smalltails}, the local representation gives
\(|V-q|\le KrH\) almost everywhere on \([j,j+1]\).
For \(y>2KrH\), the event \(\sigma V\ge y\) there implies
\(\sigma q>y/2\), of length at most \(4rn_j/y\) by
\eqref{eq:phase-bounds}. Summing over both signs and over \(j\), using \(n_j\ll H\),
and bounding the probability by one for smaller levels gives
\[
 \Prb(|V|\ge y)\ll\min\{1,rH/y\}\qquad(y>0).
\]
This proves the upper bounds, including all \(0<h\le1\) for
increments. For \(F'\) we use the trivial bound also at \(x=0\).

\emph{Lower bounds from the critical-line mass.}
For increments we now take \(0<c\le c_2=\pi/96\), so \(h\le1/2\)
for large \(T\). Let \(B\ge6\) be a large fixed integer.
Partition \([T,2T]\) into consecutive intervals \(I=[a,b]\) of
length \(B\), omitting the last incomplete interval and ignoring
common endpoints. For each complete interval take the zeros with
ordinates in \([a-1,b+2]\). Split them into those with ordinates
in \([a+1,b-1]\) and the remaining ones. Write \(n_I,n_{0,I}\)
for the two counts \(n,n_0\) of the first multiset and \(e_I\)
for the size of the second. Unit-interval counts give
\[
 n_I\le A_1 BH,\qquad e_I\le A_2H
\]
with absolute \(A_1,A_2\), independent of \(B\).

Karatsuba's estimate \cite[p.~524, (3)]{karatsuba}, summed as in
Section~\ref{sec:modulus-lower}, gives at least \(a_0TH\)
critical-line zeros in \([T,2T]\) for an absolute \(a_0>0\).
We lose at most \(O(TH/B+BH)\) copies at the edges and in the
incomplete interval. Thus for all sufficiently large fixed \(B\)
and then all sufficiently large \(T\),
\[
 \sum_I n_{0,I}\ge a_0TH/2,\qquad
 \sum_{I:n_I>0}\frac{n_{0,I}^2}{n_I}
 \ge\frac{(\sum_I n_{0,I})^2}{\sum_I n_I}\ge dTH,
 \qquad d=\frac{a_0^2}{4A_1}.
\]
Here we used Cauchy--Schwarz and \(\sum_I n_I\le A_1 TH\). No
lower bound on the proportion in an individual interval is needed.

Let \(q_I\) and \(q_I^{\rm e}\) denote the boundary real parts
from the first and second multisets, respectively. On \(I\) we have
almost everywhere
\[
 V=q_I+q_I^{\rm e}+R_I,\qquad |R_I|\le K_B rH .
\]
Indeed, in the subtraction of logarithmic derivatives in
Section~\ref{sec:smalltails}, the omitted ordinates are at distance
at least one from \([a,b+1]\). Their paired differences contribute
\(O(H)\), and the reference terms for the included zeros contribute
\(O(BH)\). This bounds the derivative of the smooth remainder.
Its endpoint difference is bounded by \(h\) times this derivative bound.

For \(t\notin I\), the distance from \(t\) to any ordinate of the
first multiset is at least one. In the increment case it remains
at least \(1/2\) at \(t+v\) for \(0\le v\le h\). Hence \(|q_I(t)|\le2rn_I\)
outside \(I\). Fix \(M_B\ge\max\{1,2K_B,A_1B\}\).
If \(y\ge M_B rH\), the set \(\{\sigma q_I>2y\}\) is contained
in \(I\), and \(|R_I|\le y/2\) there. Outside the set
\(\{|q_I^{\rm e}|>y/2\}\), the inequality \(\sigma q_I>2y\)
then implies \(\sigma V\ge y\). By \eqref{eq:phase-bounds} the
excluded length is at most \(8re_I/y\), using both signs.
Applying the lower bound of \eqref{eq:phase-bounds} at \(u=2y\)
to the first multiset gives
\[
 |\{t\in I:\sigma V(t)\ge y\}|
 \ge \frac{r n_{0,I}^2}{8n_I y}-|E_I|-\frac{8re_I}{y},
\]
where the fraction is zero for \(n_I=0\) and \(E_I\) is the set
\(E\) for the first multiset. Put \(\Delta=0\) for \(F'\) and
\(\Delta=1\) for \(D_h\). Since
\(\sum_I |E_I|\le\Delta A_1 rTH\), summation gives
\begin{equation}\label{eq:phase-local}
 \Prb(\sigma V\ge y)
 \ge\frac{rH}{y}\left(\frac d8-\frac{8A_2}{B}
                         -\Delta A_1 y\right)
 \qquad(y\ge M_B rH).
\end{equation}

Choose \(B\) large enough for the count estimates and
\(8A_2/B\le d/32\), and fix \(M_B\) accordingly.
For \(F'\) this proves a lower bound \(\gg1/x\) for \(x\ge M_B\).
For \(0\le x<M_B\), use the event at \(x=M_B\).
This proves Theorem~\ref{thm:derivtails}.

For \(D_h\), put
\[
 L_*=\min\{1,d/(32A_1)\},\qquad c_*=\min\{c_2,L_*/M_B\}.
\]
If \(0<c\le c_*\) and \(M_Bc\le L\le L_*\), then
\eqref{eq:phase-local} gives \(\Prb(\sigma D_h\ge L)\ge dc/(16L)\).
At \(0<L<M_Bc\) the event at \(M_Bc\) gives a lower bound
\(d/(16M_B)\). This proves the required estimate throughout
\(0<c\le c_*,\ 0<L\le L_*\).

\emph{A lower bound at level one.}
To complete the proof for increments we show that, for both signs,
\begin{equation}\label{eq:level-one}
 \Prb(\sigma D_h\ge1)\gg c\qquad(0<c\le c_2).
\end{equation}
The term involving \(\Delta\) in \eqref{eq:phase-local} prevents
us from simply setting \(L=1\) there. Instead we select intervals
that contain a critical-line zero and have a controlled total zero
count. We will move away from this zero in each direction separately.

Let \(N\ge 8\) be an integer to be fixed. For a centre
\(w\in[T+1,2T-1]\), let \(\mathcal N_w\) be the multiset of all
nontrivial zeros with \(|\gamma_\rho-w|\le N/(2H)\), and put
\(n(w)=\#\mathcal N_w\). Let \(n_0(w)\) count the critical-line
zeros with \(|\gamma_\rho-w|\le N/(8H)\). Write \(\E_w\) for
uniform averaging over the centres. For \(T\) sufficiently large
in terms of \(N\) we have, with absolute constants,
\begin{equation}\label{eq:phase-count}
 \E_w n_0(w)\gg N,\qquad
 \E_w\!\left[\big(n(w)-N/(2\pi)\big)^2\right]\ll\log N.
\end{equation}
Indeed, each critical-line zero in \([T+2,2T-2]\) contributes
\(N/(4H)\) to the integral of \(n_0(w)\). There are \(\gg TH\)
such zeros by the preceding count, since the end intervals cost
\(O(H)\) zeros.

For the second estimate put \(b=N/H\le1\) and write
\(S(v)=\Im\log\zeta(1/2+\ii v)\). Apply \eqref{eq:pair} with
\(\theta_1=\theta_2=\pi/2\), separation \(b\), moment order two
and \(m=\log N\). Project onto the difference coordinate, couple
it to a standard normal and use the triangle inequality in \(L^2\).
After multiplication by \(\sqrt{\log N}\) this gives
\[
 \left(\frac1T\int_T^{2T}|S(t+b)-S(t)|^2\dd t\right)^{1/2}
 \le\sqrt{\log N}+O(1).
\]
This uses the bound for \(m\ge1\) in \eqref{eq:pair}, so \(N\)
may be fixed. For \(t=w-b/2\) we have \(t\in[T,2T]\).
The count in \eqref{eq:count} equals \(n(w)\) almost everywhere,
and the gamma increment is \(bH/2+O(b)=N/2+O(1)\) by Stirling's
formula. Restriction to the translated interval of length \(T-2\)
costs at most \(T/(T-2)\) in the second moment. This proves
\eqref{eq:phase-count}.

When \(n(w)>N\), we have
\(n(w)-N/(2\pi)\ge(1-1/(2\pi))n(w)\) and \(n(w)\le n(w)^2/N\).
It follows that
\[
 \E_w\big[n(w)\ind_{\{n(w)>N\}}\big]\ll(\log N)/N .
\]
Since \(n_0\le n\), we may fix \(N\) large enough that
\(\E_w[n_0(w)\ind_{\{n(w)\le N\}}]\gg N\).
On this event \(n_0\le N\), so a positive proportion of centres
satisfy \(n_0(w)\ge1\) and \(n(w)\le N\).

\emph{The smooth part near a selected centre.}
Recall \(A(w)=\sum_\rho(1+H^2(w-\gamma_\rho)^2)^{-1}\).
We may impose the additional conditions
\[
 A(w)\le K,\qquad |F'(w)|\le KH,\qquad
 |w-\gamma_\rho|\ge1/(KH)\quad\text{for every }\rho
\]
and retain a set \(\mathcal W\) of length \(\gg T\), by choosing
a sufficiently large fixed \(K\). Indeed, each of the \(O(TH)\)
terms with \(0<\gamma_\rho\le4T\) contributes at most \(\pi/H\)
to the integral of \(A\) over \([T,2T]\). The remaining terms
have pointwise sum
\[
 \ll H^{-2}\sum_{j\ge0}\frac{\log(3+j)}{(T+j)^2}
 \ll\frac1{TH}
\]
by the unit-interval count. Thus \(\int_T^{2T}A(w)\dd w\ll T\).
Markov's inequality, the derivative upper bound proved above and
the union bound over \(O(TH)\) ordinates each exclude a set of
length \(O(T/K)\).

Fix \(w\in\mathcal W\) and put
\[
 J_w=[w-N/(4H),w+N/(4H)],\qquad
 R_w(v)=F(v)-\sum_{\rho\in\mathcal N_w}\phi_\rho(v).
\]
All critical-line singularities in \(J_w\) cancel. Since
\(|\phi_\rho'(w)|\le1/|w-\gamma_\rho|\le KH\), we have
\(\abs{R_w'(w)}\le(N+1)KH\). For \(\rho\notin\mathcal N_w\) put
\(d_\rho=|\gamma_\rho-w|>N/(2H)\). For \(v\in J_w\),
\[
 |1/2+\ii v-\rho|\ge d_\rho/2,\qquad
 d_\rho^{-2}\le\frac{2H^2}{1+H^2d_\rho^2}.
\]
After removal of the local factors, the second derivative of the
log modulus of the Hadamard product for \(\xi\) is a sum of
\(\Re(1/2+\ii v-\rho)^{-2}\) over the remaining zeros. The affine
terms disappear. The displayed majorant gives absolute uniform
convergence, and the elementary and gamma factors cost \(O(1/T)\).
Thus
\[
 \sup_{J_w}|R_w''|
 \le 4\sum_{\rho\notin\mathcal N_w}d_\rho^{-2}+O(1/T)
 \le 8H^2 A(w)+O(1/T).
\]
Integrating from \(w\) over a distance at most \(N/(4H)\)
gives \(\sup_{J_w}|R_w'|\le C_0H\), where \(C_0\) is fixed
independently of \(w,c,T\).

\emph{Moving in each direction.}
Choose a critical-line zero with \(|\gamma-w|\le N/(8H)\).
Set \(J=N+1\) and
\[
 \varepsilon=\tfrac12\exp\{-J-N\log(1+4J)-C_0Jc_2\}.
\]
Take \(|v-\gamma|\le\varepsilon h\), discarding the finite set
for which \(v+jh\) is a zero ordinate for an integer \(|j|\le J\).
All these translates are in \(J_w\), since
\[
 |v+jh-w|\le\frac{N}{8H}+\frac{(N+2)c_2}{H}
 \le\frac{N}{4H},
 \qquad c_2=\frac{\pi}{96}.
\]
For each fixed \(\sigma\) choose \(1\le k\le J\) such that
\[
 |v+\sigma kh-\gamma_\rho|\ge h/4
 \qquad(\rho\in\mathcal N_w).
\]
This is possible because each of at most \(N\) ordinates excludes
at most one integer \(k\). The chosen \(k\) may depend on \(v\)
and on the direction.

Write \(v'=v+\sigma kh\). One copy of the selected zero contributes
\(\log(|v'-\gamma|/|v-\gamma|)\ge\log(1/(2\varepsilon))\)
to \(F(v')-F(v)\), since \(|v'-\gamma|\ge(1-\varepsilon)h\).
For every other local copy the triangle inequality gives
\[
 |1/2+\ii v-\rho|
 \le |1/2+\ii v'-\rho|+Jh
 \le (1+4J)|1/2+\ii v'-\rho|.
\]
Its contribution is at least \(-\log(1+4J)\), even if its ordinate
equals \(\gamma\). The smooth part contributes at least \(-C_0Jc\).
Consequently
\[
 F(v')-F(v)
 \ge\log(1/(2\varepsilon))-N\log(1+4J)-C_0Jc_2=J .
\]
For \(\sigma=1\) this difference is the sum of the \(k\) increments
\(D_h(v+jh)\) for \(0\le j<k\). For \(\sigma=-1\) it is the sum
of \(-D_h(v-jh)\) for \(1\le j\le k\). Since \(k\le J\), some
summand is at least one.

Put \(S_\sigma=\{t\in[T,2T]:\sigma D_h(t)\ge1\}\).
For each sign the interval of starting points \(v\), up to the
excluded finite set, is covered by at most \(J\) translates of
\(S_\sigma\cap J_w\). Thus
\(|S_\sigma\cap J_w|\ge2\varepsilon h/J\).
The last bound holds for each \(w\in\mathcal W\), so we need
no measurable choice of \(\gamma\) or \(k\). Tonelli's theorem gives
\[
 \frac{2\varepsilon h}{J}|\mathcal W|
 \le\int_{\mathcal W}|S_\sigma\cap J_w|\dd w
 \le\frac{N}{2H}|S_\sigma|.
\]
Indeed, the centres \(w\) with \(t\in J_w\) lie in an interval of
length \(N/(2H)\). Since \(|\mathcal W|\gg T\) and \(hH=c\),
this proves \eqref{eq:level-one}.

Finally, if \(0<L\le1\), \(0<c\le c_2\), and either \(L>L_*\)
or \(c>c_*\), then
\[
 \Prb(\sigma D_h\ge L)\ge\Prb(\sigma D_h\ge1)\gg c
 \ge\min\{L_*,c_*\}\min\{1,c/L\}.
\]
Together with the small-level estimate from \eqref{eq:phase-local},
this proves Theorem~\ref{thm:smalltails} over its full stated range.
\end{proof}

\begin{proof}[Independent proof of the second estimate in \eqref{eq:phase-count} via Fujii's theorem]
Write \(H=\log T\), \(b=N/H\) and
\[
 S_F(v)=\frac1\pi\Im\log\zeta(1/2+\ii v).
\]
Thus \(S=\pi S_F\) in the preceding proof. For \(X\) sufficiently
large and \(0<b\le b_0\), with \(b_0\le1\) a small absolute constant,
the case \(k=1\) of the unconditional moment formula recalled by
Fujii \cite[p.~75, first display]{fujii90} gives
\[
 \int_0^X |S_F(v+b)-S_F(v)|^2\dd v
 =\frac{X}{\pi^2}\log(2+b\log X)
   +O\!\left(X\sqrt{\log(2+b\log X)}\right).
\]
See also \cite{fujii,fujii75} and \cite[(1.8)]{lmq}. For the
corrections concerning the range of shifts see
\cite{fujii81,fujii99} and the footnote to Theorem~2.2 in \cite{mr}.
The upper bound we use is stated directly for \(0<b\le1\) in
\cite[p.~18, after (7.4)]{nncauchy}.

Fix \(N\ge8\) and take \(T\) large enough that \(b\le b_0\).
For \(X=2T\) we have \(b\log X=N+b\log2\le N+\log2\). Positivity
of the integrand and \(\log(2+N+\log2)\ll\log N\) give
\[
 \int_T^{2T}|S_F(t+b)-S_F(t)|^2\dd t\ll T\log N
\]
with an absolute constant. Only an upper bound is needed, so this
works even when \(N\) stays fixed.

For \(w\in[T+1,2T-1]\) set \(t=w-b/2\). Both \(t\) and \(t+b\)
belong to \([T,2T]\). Except for a null set of centres with a zero
at an endpoint, \(n(w)\) counts the zeros in \((t,t+b]\) with
multiplicity. Write \(\vartheta\) for the gamma phase in
\eqref{eq:count} at conductor one. Stirling's formula gives
\(\vartheta'(v)=H/2+O(1)\) uniformly on \([T,2T]\). Hence
\[
 \begin{aligned}
 n(w)-\frac{N}{2\pi}
 &= S_F(t+b)-S_F(t)
    +\frac1\pi\int_t^{t+b}\big(\vartheta'(v)-H/2\big)\dd v\\
 &= S_F(t+b)-S_F(t)+O(b).
 \end{aligned}
\]
Using \((A+B)^2\le2A^2+2B^2\) and translating the interval of
centres without changing its length, we obtain
\[
 \begin{aligned}
 \E_w\!\left[\big(n(w)-N/(2\pi)\big)^2\right]
 &\le\frac{2}{T-2}\int_T^{2T}|S_F(t+b)-S_F(t)|^2\dd t+O(b^2)\\
 &\ll \frac{T}{T-2}\log N+b^2\ll\log N .
 \end{aligned}
\]
This proves the required estimate independently of \eqref{eq:pair}.
\end{proof}

\subsection{Sharp one-sided bounds for Cauchy transforms}\label{sec:sharp-phase}

We return to the general measure in Lemma~\ref{lem:phase}. Write
\[
 B_\sigma(u)=\{t\in\R:\sigma q(t)>u\},\qquad
 \sigma\in\{-1,1\},\quad u>0.
\]
We first optimize the auxiliary level in the proof of the lemma.
We then replace the phase by a subharmonic function and determine
the best constant in the quadratic lower bound. For the use of
subharmonic functions in upper estimates for boundary values
see Govorov and Grushevskii \cite[Theorem~6 and pp.~13--14]{govorov}.
For sharp one-sided upper bounds for Hilbert transforms and related
constructions using superharmonic functions see Os\k{e}kowski
\cite{ose} and Strzelecki \cite[Sections~3--4]{strz}.

\begin{corollary}\label{cor:phase-opt}
Under the hypotheses of Lemma~\ref{lem:phase},
\[
 |B_\sigma(u)|\ge
 \max\left\{0,\frac{(\sqrt m-\sqrt{m-m_0})^2}{u}-|E|\right\}.
\]
\end{corollary}

\begin{proof}
Put \(B=B_\sigma(u)\). Keeping the union in the last integral
estimate of Lemma~\ref{lem:phase} gives, for every \(s>u\),
\[
 \frac{\pi m}{s}
 \le\pi|B\cup E|+\frac{1}{s-u}\int_{(B\cup E)^c}p(t)\dd t
 \le\pi|B\cup E|+\frac{\pi(m-m_0)}{s-u}.
\]
Let \(\alpha=\sqrt m\), \(\beta=\sqrt{m-m_0}\) and \(v=u/s\).
Completing the square gives
\[
 u\left(\frac{m}{s}-\frac{m-m_0}{s-u}\right)
 =\alpha^2v-\frac{\beta^2 v}{1-v}
 =(\alpha-\beta)^2-\frac{(\alpha(1-v)-\beta)^2}{1-v}.
\]
For \(0<m_0<m\) take \(s=u/(1-\beta/\alpha)\). For \(m_0=m\)
let \(s\downarrow u\), and for \(m_0=0\) let \(s\to\infty\).
Thus \(u|B\cup E|\ge(\alpha-\beta)^2\). Subtracting \(|E|\)
even gives the stated bound for \(|B\setminus E|\).
\end{proof}

The optimized numerator satisfies
\[
 (\sqrt m-\sqrt{m-m_0})^2
 =\frac{m_0^2}{(\sqrt m+\sqrt{m-m_0})^2}\ge\frac{m_0^2}{4m}.
\]
As \(m_0/m\downarrow0\) the quotient of this numerator by
\(m_0^2/m\) tends to \(1/4\). To improve the uniform coefficient
one must go beyond the optimization in Corollary~\ref{cor:phase-opt}.

\begin{theorem}\label{thm:phase-sharp}
Under the hypotheses of Lemma~\ref{lem:phase}, for either sign and
every \(u>0\),
\begin{equation}\label{eq:phase-sharp}
 u\left(|B_\sigma(u)|+\tfrac12|E\setminus B_\sigma(u)|\right)
 \ge m-\sqrt{m^2-m_0^2}.
\end{equation}
When \(E=\varnothing\), equality is attainable for every
\(0\le m_0\le m\) and \(u>0\), for each sign separately.
The coefficient \(1/2\) of the exceptional length cannot be decreased.
\end{theorem}

\begin{proof}
It suffices to treat \(\sigma=1\). For the reflected measure
\(\mu^-(A)=\mu(-A)\) the Cauchy transform is
\(-\overline{Q(-\bar z)}\), so its boundary functions are
\(-q(-t)\) and \(p(-t)\). Reflecting \(E\) as well preserves all
the hypotheses and gives the other sign.

\emph{A subharmonic function on the upper half-plane.}
The factor \(1/(s-u)\) in the phase bound becomes large as
\(s\downarrow u\). We seek a replacement for the argument function
that is bounded by \(\pi\) everywhere and by \(\Im w\) in the
right half of the upper half-plane. The second bound will allow
us to take \(s\downarrow u\) before optimizing a separate scale.

Write \(\mathbb H=\{w:\Im w>0\}\) and
\(\Omega=\mathbb H\setminus\{\ii y:0<y\le1\}\).
For \(w=x+\ii y\in\Omega\), define
\[
 R(w)=\sqrt{1+w^2},\qquad
 g(w)=\log(1+R(w))+w-R(w),\qquad U(w)=\Im g(w).
\]
We choose the root with positive imaginary part and the principal
logarithm. These choices are holomorphic on \(\Omega\), since
\(1+w^2\) avoids the nonnegative real axis there. For \(0<y<1\),
the right and left limits of \(R\) at \(\ii y\) are \(r\) and
\(-r\), respectively, where \(r=\sqrt{1-y^2}\). Both \(1+r\)
and \(1-r\) are positive. Thus \(U\) extends continuously to
\(\mathbb H\) by \(U(\ii y)=y\) for \(0<y\le1\), including the tip
where \(R\) tends to zero.

Differentiation gives
\[
 g'(w)=1-\frac{w}{1+R(w)},\qquad
 \left(\frac{w}{1+R(w)}\right)^2=\frac{R(w)-1}{R(w)+1}.
\]
The last fraction has imaginary part \(2\Im R/|R+1|^2>0\).
At \(w=2\ii\) the number \(w/(1+R)\) lies in the first quadrant
and hence stays there by connectedness of \(\Omega\).
Consequently \(U_x=\Im g'<0\) off the slit. For each fixed
\(y>0\), \(R(w)=w+O(1/|w|)\) as \(x\to\pm\infty\).
Thus \(U(x+\ii y)\) decreases from \(\pi\) to zero, by continuity
also across the slit. In particular \(0\le U\le\pi\).

Along the open slit the jump of the derivative in the increasing
\(x\)-direction is
\[
 U_x(0+,y)-U_x(0-,y)
 =-\frac{y}{1+r}+\frac{y}{1-r}=\frac{2r}{y}>0 .
\]
Indeed, the two harmonic branches extend locally across the open
slit and agree on it. The positive jump means that \(U\) is locally
their maximum, since the right branch exceeds the left branch on
the right and the reverse holds on the left. Thus \(U\) is
subharmonic there. The isolated tip is removable for a subharmonic
function bounded above, and continuity gives the specified value.
This proves subharmonicity throughout \(\mathbb H\).

For \(x\ge0\) we also have
\begin{equation}\label{eq:slit-majorant}
 0\le U(x+\ii y)\le\min\{y,\pi/2\}.
\end{equation}
By monotonicity in \(x\) it suffices to check \(x=0\).
For \(0<y\le1\) this follows from \(U(\ii y)=y\).
For \(y>1\), put \(b=\sqrt{y^2-1}\). Then
\(U(\ii y)=y-b+\arctan b\le y\).
Its derivative in \(y\) is \(1-b/y>0\) and its limit at infinity
is \(\pi/2\), proving \eqref{eq:slit-majorant}.

\emph{Poisson comparison.}
Put \(B=B_+(u)\), with \(+\) denoting \(\sigma=1\).
Fix \(s>u\) and \(\tau>0\), and define
\[
 W(z)=\tau(1-Q(z)/s),\qquad V(z)=U(W(z)),\qquad z\in\mathbb H.
\]
Since \(\Im Q<0\), \(W\) maps \(\mathbb H\) holomorphically into
itself. Thus \(V\) is continuous, subharmonic and bounded between
zero and \(\pi\). For \(Y,\eta>0\) the submean inequality gives
\[
 \pi Y V(\ii(Y+\eta))
 \le\int_{\R}\frac{Y^2}{t^2+Y^2} V(t+\ii\eta)\dd t .
\]
Indeed, map the unit disc onto \(\Im z>\eta\) by
\(z=\ii\eta+\ii Y(1+\zeta)/(1-\zeta)\). Apply the submean
inequality at zero on circles of radius less than one and let the
radius increase to one. Bounded convergence applies away from the
single boundary point mapping to infinity. Normalized angular
measure becomes \(Y\dd t/(\pi(t^2+Y^2))\).

At almost every \(t\notin B\) the limiting real part of \(W\)
is at least \(\tau(1-u/s)>0\). Hence \eqref{eq:slit-majorant}
gives
\[
 \limsup_{\eta\downarrow0}V(t+\ii\eta)
 \le\min\{\tau p(t)/s,\pi/2\}.
\]
The strict inequality \(s>u\) includes the entire level set \(q=u\)
in this argument. For fixed \(Y\), the integrand is dominated by
\(\pi Y^2/(t^2+Y^2)\). Taking the upper limit as \(\eta\downarrow0\)
and using the bound \(\pi\) on \(B\) gives
\[
 \begin{aligned}
 \pi Y V(\ii Y)
 &\le \pi|B|+\tfrac{\pi}{2}|E\setminus B|
       +\frac{\tau}{s}\int_{(B\cup E)^c}p(t)\dd t\\
 &\le \pi|B|+\tfrac{\pi}{2}|E\setminus B|
       +\frac{\pi\tau}{s}(m-m_0).
 \end{aligned}
\]
Here the upper limit passes inside as an inequality by the reverse
Fatou lemma. The length of \(B\) is finite by Lemma~\ref{lem:phase}.

As in the proof of \eqref{eq:phase-mass},
\(W(\ii Y)=\tau+\ii\tau m/(sY)+o(Y^{-1})\).
Near the positive real point \(\tau\), the chosen branch of \(g\)
extends holomorphically with real values on the real axis. Therefore
\[
 \lim_{Y\to\infty}Y V(\ii Y)
 =\frac{m}{s}\tau g'(\tau)
 =\frac{m}{s}\big(1+\tau-\sqrt{1+\tau^2}\big).
\]
Using this in the preceding inequality and then taking \(s\downarrow u\)
gives, for every \(\tau>0\),
\[
 u\big(|B|+\tfrac12|E\setminus B|\big)
 \ge m-m\sqrt{1+\tau^2}+m_0\tau .
\]
For \(0<m_0<m\) the right side has derivative
\(m_0-m\tau/\sqrt{1+\tau^2}\) and second derivative
\(-m(1+\tau^2)^{-3/2}\). Its maximum occurs at
\(\tau=m_0/\sqrt{m^2-m_0^2}\) and equals \(m-\sqrt{m^2-m_0^2}\).
For \(m_0=0\) let \(\tau\downarrow0\), and for \(m_0=m\) let
\(\tau\to\infty\). This proves \eqref{eq:phase-sharp}.

\emph{An extremal measure.}
Take \(0\le a<b\), set \(M=(a+b)/2\), \(d=(b-a)/2\),
\(A=\sqrt{ab}\), and let
\begin{equation}\label{eq:mixed-measure}
 \dd\mu(t)=uA\,\dd\delta_0(t)+
 \frac{u}{\pi t}\sqrt{(t-a)(b-t)}\,\ind_{(a,b)}(t)\dd t .
\end{equation}
Here \(\delta_0\) is unit mass at zero, and the density is defined
to be zero outside \((a,b)\). For \(a>0\) the measure
has both an atom and an absolutely continuous part. When \(a=0\)
the density is \(O(t^{-1/2})\) near zero, so it remains integrable.
We claim that
\begin{equation}\label{eq:mixed-transform}
 Q(z)=u\left(1-\frac{D(z)}{z}\right),\qquad
 D(z)=\sqrt{(z-a)(z-b)},\qquad D(z)/z\longrightarrow1,
\end{equation}
where the root is holomorphic off \([a,b]\) and the limit is at
infinity.

To verify this, let
\(\dd\nu(t)=\ind_{(a,b)}(t)\dd t/(\pi\sqrt{(t-a)(b-t)})\).
The substitution \(t=M+d\cos\theta\) shows that \(\nu\) has mass
one and mean \(M\). For real \(z>b\), putting
\(v=\tan(\theta/2)\) gives
\[
 \int\frac{\dd\nu(t)}{z-t}
 =\frac1\pi\int_0^\pi\frac{\dd\theta}{z-M-d\cos\theta}
 =\frac2\pi\int_0^\infty\frac{\dd v}{z-b+(z-a)v^2}
 =\frac1{D(z)}.
\]
Analytic continuation gives this identity off \([a,b]\).
Write \(P(t)=(t-a)(b-t)\). Since
\(P(t)=P(z)+(z-t)(z+t-2M)\) and \(P(z)=-D(z)^2\),
\[
 I(z):=\int\frac{P(t)}{z-t}\dd\nu(t)
 =-D(z)+z-M .
\]
The branch has \(D(x)<0\) for \(x<a\). Letting \(x\uparrow0\)
through negative values gives \(\int P(t)t^{-1}\dd\nu(t)=M-A\)
by monotone convergence applied to \(-I(x)\). This also covers
\(a=0\). Hence \(m=uM\). Partial fractions now give
\[
 Q(z)=\frac{uA}{z}+\frac{u}{z}
 \left(\int\frac{P(t)}{t}\dd\nu(t)+I(z)\right)
 =u\left(1-\frac{D(z)}z\right),
\]
as claimed.

The upper boundary value of \(D\) is negative on \((-\infty,a)\),
equals \(\ii\sqrt{(t-a)(b-t)}\) on \((a,b)\), and is positive on
\((b,\infty)\). It follows that, up to endpoints,
\[
 \{q>u\}=(0,a),\qquad \{q=u\}=(a,b),\qquad
 \int_{\R}p(t)\dd t=\pi u(M-A).
\]
Indeed \(q=u(1-D(t)/t)\) off the interval and the origin, and
\(p(t)=u\sqrt{(t-a)(b-t)}/t\) on \((a,b)\), vanishing almost
everywhere else. Thus the strict and non-strict upper tails at
this level have lengths \(a\) and \(b\), respectively.

For \(E=\varnothing\) take \(m_0=uA\). Given \(0\le m_0<m\)
and \(u>0\), choose
\[
 a=\frac{m-\sqrt{m^2-m_0^2}}{u},\qquad
 b=\frac{m+\sqrt{m^2-m_0^2}}{u}.
\]
These choices give \(uM=m\) and \(uA=m_0\). The strict tail has
length \(a\), proving equality in \eqref{eq:phase-sharp}. When
\(m_0=m\), the pure atom \(m\delta_0\) gives length \(m/u\).
Reflection gives equality for the negative tail.

Finally take \(a=0\), \(b>0\) in \eqref{eq:mixed-measure}, now
with \(E=(0,b)\). In this case \(p\) vanishes almost everywhere
off \(E\), so we may take \(m_0=m=ub/2\) even though the measure
has no atom. The strict upper tail is null. If the coefficient of
\(|E\setminus B|\) in \eqref{eq:phase-sharp} were \(\lambda\),
we would need \(u\lambda b\ge ub/2\). This proves sharpness of
that coefficient.
\end{proof}

For the endpoint \(a=0\) the extremizer here is a special case
of \cite[Theorem~8, (64)]{govorov}. With their lower signs,
level \(u/\pi\) and integration set \((0,b)\), one obtains
\[
 -\frac{Q(z)}{\pi}
 =\frac{u}{\pi}\left(\exp\!\left(\frac12\int_0^b
     \frac{\dd t}{t-z}\right)-1\right)
 =\frac{u}{\pi}\left(\sqrt{\frac{z-b}{z}}-1\right),
\]
with the root tending to one at infinity.

For \(0<a<b\) there is also a direct check of equality in the
subharmonic argument. At the optimizing scale
\(\tau_*=A/d\) and the limiting level \(s=u\), put
\(W_*=\tau_*D(z)/z\). Then
\[
 1+W_*^2=\left(\frac{M-A^2/z}{d}\right)^2 .
\]
The quantity in parentheses has positive imaginary part. Thus
\(W_*\) avoids the slit in \(\mathbb H\), so \(U\circ W_*\) is
harmonic there. On \(a<t<b\) the upper boundary value of \(W_*\)
is positive imaginary, of modulus at most one by the same identity.
It lies on the slit, where \(U(W_*)=\Im W_*\). On \((0,a)\)
the boundary value of \(W_*\) is negative real, so \(U\) tends
to \(\pi\). On the remaining intervals it is positive real, so
\(U\) tends to zero. These are precisely the boundary values
needed for equality in the Poisson comparison.

\begin{corollary}\label{cor:phase-constant}
The largest universal constant \(C\) for which
\[
 |B_\sigma(u)|\ge C\,\frac{m_0^2}{mu}-|E|
\]
holds under the hypotheses of Lemma~\ref{lem:phase} is \(1/2\).
The same constant is optimal if we require \(E=\varnothing\).
\end{corollary}

\begin{proof}
Lemma~\ref{lem:phase} gives \(C\ge1/4\) for the best constant.
For an upper bound take \(E=\varnothing\) and the mixed measures
in \eqref{eq:mixed-measure} with \(0<m_0<m\).
At fixed \(m,u\), letting \(m_0\downarrow0\) gives
\[
 C\le \frac{mu|B_+(u)|}{m_0^2}
 =\frac{m}{m+\sqrt{m^2-m_0^2}}\longrightarrow\frac12 .
\]
For the matching lower bound, rationalize the right side of
\eqref{eq:phase-sharp} to obtain
\[
 |B_\sigma(u)|\ge
 \frac{m_0^2}{u(m+\sqrt{m^2-m_0^2})}
   -\tfrac12|E\setminus B_\sigma(u)|
 \ge\frac{m_0^2}{2mu}-\tfrac12|E|.
\]
This proves the assertion even with the smaller exceptional loss.
The mixed example also rules out a uniform lower bound proportional to
\(m_0/u\) for \(E=\varnothing\), since \(u|B_+(u)|/m_0\to0\).
\end{proof}

The same best constant holds for non-strict tails. Indeed, the
lower bound follows by inclusion. Conversely, if it holds for
\(\{\sigma q\ge v\}\) at all \(v>u\), let \(v\downarrow u\).
These sets increase to \(B_\sigma(u)\), so the strict bound follows
with the same constant.

The example also recovers the sharp upper constant in
\cite[Theorem~8, (63)--(64)]{govorov}. Take \(a=0\) in \eqref{eq:mixed-measure}.
Then \(|\{q\ge u\}|=b=2m/u\). For \(0<v<u\) we have
\(v|B_+(v)|/m\ge vb/m=2v/u\). Letting \(v\uparrow u\) shows that
the upper coefficient \(2\) in \eqref{eq:phase-bounds} is optimal
even for strict tails. Reflection gives the other sign.

\subsection{Sharp coefficients in the quadratic bound}\label{sec:two-intervals}

At \(a=0\) the last example in the proof of
Theorem~\ref{thm:phase-sharp} forces an exceptional length coefficient
of at least \(1/2\) in \eqref{eq:phase-sharp}. Replacing its right
side by \(m_0^2/(2m)\) halves that side when \(m_0=m\), so the same
example now forces only \(1/4\). We determine the exact coefficient
for this weaker bound by spreading the atom in
\eqref{eq:mixed-measure} over a second interval.

\begin{theorem}\label{thm:two-intervals}
Under the hypotheses of Lemma~\ref{lem:phase}, for either sign
and all \(u>0\),
\begin{equation}\label{eq:sharp-pair}
 u\left(|B_\sigma(u)|+\tfrac12|E\setminus B_\sigma(u)|\right)
 \ge \frac{m_0^2}{2m}.
\end{equation}
Suppose that finite constants \(C,\lambda\ge0\) satisfy
\[
 u\big(|B_\sigma(u)|+\lambda L\big)\ge C\,\frac{m_0^2}{m}
\]
uniformly, where \(L=|E\setminus B_\sigma(u)|\) or \(L=|E|\).
For either choice, \(C\le1/2\), and if \(C=1/2\) then
\(\lambda\ge1/2\). Both restrictions already hold for one fixed
sign and \(u=1\), with \(\mu\) absolutely continuous, supported
on two disjoint compact intervals, \(E\) the interior of one
of them and \(m_0=\mu(E)\).
\end{theorem}

\begin{proof}
The bound \eqref{eq:sharp-pair} follows from \eqref{eq:phase-sharp}
and
\[
 m-\sqrt{m^2-m_0^2}
 =\frac{m_0^2}{m+\sqrt{m^2-m_0^2}}\ge\frac{m_0^2}{2m}.
\]
It also holds with \(|E|\) in place of \(|E\setminus B_\sigma(u)|\).
We test both coefficients on the same family, with \(u=1\) and
\(\sigma=1\).

\emph{Averaging the atom.}
Let \(0<\delta<a<1\), put \(E=(0,\delta)\),
\(J=E\cup(a,1)\), and write
\[
 D_{c,d}(z)=\sqrt{(z-c)(z-d)},\qquad
 D_{c,d}(z)/z\longrightarrow1\quad(z\to\infty)
\]
for the branch off \([c,d]\). Take the arcsine probability measure
\[
 \dd\nu_\delta(t)=\frac{\dd t}{\pi\sqrt{t(\delta-t)}}
 \qquad (0<t<\delta).
\]
As in the derivation of \eqref{eq:mixed-transform}, it has mean
\(\delta/2\) and Cauchy transform \(1/D_{0,\delta}\).
For \(t\in E\), take the measure \eqref{eq:mixed-measure} at
level one with endpoints \(a-t,1-t\) and translate it by \(t\).
This gives
\[
 \dd\mu_t(x)=\sqrt{(a-t)(1-t)}\,\dd\delta_t(x)
  +\frac{\sqrt{(x-a)(1-x)}}{\pi(x-t)}
      \ind_{(a,1)}(x)\dd x ,
\]
where \(\delta_t\) is unit mass at \(t\) and the second density
is zero outside \((a,1)\). Since
\(D_{a-t,1-t}(z-t)=D_{a,1}(z)\), the transform of \(\mu_t\) is
\(1-D_{a,1}(z)/(z-t)\) by \eqref{eq:mixed-transform}.
Its mass is \((1+a-2t)/2\).

Define \(\mu\) by \(\mu(S)=\int_E\mu_t(S)\dd\nu_\delta(t)\)
for Borel sets \(S\). Tonelli's theorem gives
\begin{equation}\label{eq:two-density}
 \frac{\mathrm d\mu}{\mathrm dx}(x)=\frac1\pi
 \begin{cases}
 \displaystyle\sqrt{\frac{(a-x)(1-x)}{x(\delta-x)}} & 0<x<\delta,\\[6pt]
 \displaystyle\sqrt{\frac{(x-a)(1-x)}{x(x-\delta)}} & a<x<1,\\[6pt]
 0 & \text{otherwise}.
 \end{cases}
\end{equation}
Indeed, averaging the atoms gives the first density. For \(a<x<1\)
the integral of \(1/(x-t)\) against \(\nu_\delta\) is
\(1/\sqrt{x(x-\delta)}\), giving the second density. Thus \(\mu\)
has no singular part. Its mass and transform are
\begin{equation}\label{eq:two-transform}
 m=\frac{1+a-\delta}{2},\qquad
 Q(z)=1-R(z),\qquad R(z)=\frac{D_{a,1}(z)}{D_{0,\delta}(z)}.
\end{equation}
Here we integrated the mass and transform of \(\mu_t\). Fubini's
theorem applies since \(|z-x|^{-1}\le1/\Im z\) on \(\mathbb H\)
and the masses are uniformly bounded.

\emph{The boundary values and the strict tail.}
The upper boundary value of \(D_{c,d}\) is negative real to the
left of \(c\), positive imaginary between \(c\) and \(d\), and
positive real to the right of \(d\). Thus \(R(x+\ii0)\) is
positive imaginary on both components of \(J\). On \(E\) it is
a negative real number divided by a positive imaginary number.
On \((a,1)\) it is a positive imaginary number divided by a
positive real number. In the gap \((\delta,a)\) it is negative
real, and on the two exterior intervals it is positive real.
Consequently, up to endpoints,
\[
 \{q>1\}=(\delta,a),\qquad \{q=1\}=J,\qquad
 p(x)=\pi\,\frac{\mathrm d\mu}{\mathrm dx}(x).
\]
In particular, with \(m_0=\mu(E)\),
\begin{equation}\label{eq:two-event}
 |B_+(1)|=a-\delta,\qquad |E\setminus B_+(1)|=|E|=\delta,\qquad
 \int_{E^c}p(x)\dd x=\pi(m-m_0).
\end{equation}
Here \(0<m_0<m\) even though the measure is absolutely continuous.
In this example \(m_0\) is exactly the mass in the first interval.

One may also recover \eqref{eq:two-density} directly from
\eqref{eq:two-transform}. Across each open interval in \(J\) the
jump \(Q(x+\ii0)-Q(x-\ii0)\) is \(-2\ii|R(x+\ii0)|\).
At infinity \(D_{c,d}(z)=z-(c+d)/2+O(1/z)\), so
\(Q(z)=(1+a-\delta)/(2z)+O(1/z^2)\).
Apply Cauchy's formula to \(Q(\zeta)/(\zeta-z)\) on a large
disc with the two cuts removed, for fixed \(z\in\mathbb H\).
The outer integral tends to zero. The contributions from circles
of radius \(\varepsilon\) about the endpoints are
\(O(\sqrt{\varepsilon})\), since the worst singularities are
inverse square roots at \(0\) and \(\delta\). On closed subintervals
of each cut the boundary limits are uniform, and the endpoint
bounds are integrable. Traversing the upper banks from left to
right gives
\[
 Q(z)=\frac{1}{2\pi\ii}\int_J
 \frac{-2\ii|R(x+\ii0)|}{x-z}\dd x
 =\int_J\frac{|R(x+\ii0)|}{\pi(z-x)}\dd x .
\]
This also verifies the sign and normalization of both densities.

\emph{The two necessary conditions.}
Set \(\delta=a^{3/2}\) and let \(a\downarrow0\). This choice makes
\(a^2=o(\delta)\) and \(\delta=o(a)\), so the term of order
\(\delta\) can be separated from both the leading term and the
error. Substituting \(x=\delta v\) in the first density gives
\[
 m_0=\frac{\sqrt a}{\pi}\int_0^1
 \frac{\sqrt{(1-\sqrt a\,v)(1-a^{3/2}v)}}{\sqrt{v(1-v)}}\dd v .
\]
For \(a\le1/4\), both arguments \(\sqrt a\,v\) and \(a^{3/2}v\)
lie in \([0,1/2]\). Taylor's formula for \(\sqrt{1-x}\) on this
interval yields, uniformly for \(0\le v\le1\),
\[
 \sqrt{(1-\sqrt a\,v)(1-a^{3/2}v)}
 =1-\tfrac12\sqrt a\,v+O(a).
\]
The arcsine probability measure on \((0,1)\) has mean \(1/2\).
Integrating the uniform error against this measure and then
squaring, we obtain
\[
 m_0=\sqrt a\big(1-\tfrac14\sqrt a+O(a)\big),\qquad
 m_0^2=a-\tfrac12\delta+O(a^2).
\]
Since \(2m=1+a-\delta\) and \((1+a-\delta)^{-1}=1+O(a)\),
we obtain
\begin{equation}\label{eq:two-mass}
 \frac{m_0^2}{2m}
 =\frac{a-\delta/2+O(a^2)}{1+a-\delta}
 =a-\tfrac12\delta+O(a^2).
\end{equation}
Combining \eqref{eq:two-event} and \eqref{eq:two-mass}, the proposed
inequality for either choice of \(L\) requires
\[
 a+(\lambda-1)\delta\ge
 2C\big(a-\tfrac12\delta+O(a^2)\big).
\]
Divide by \(a\) and take the limit with \(\lambda\) fixed to get
\(1\ge2C\). Now fix \(C=1/2\). Subtracting the strict tail length
before dividing by the exceptional length gives
\[
 \lambda\ge
 \frac{m_0^2/(2m)-|B_+(1)|}{\delta}
 =\frac{\delta/2+O(a^2)}{\delta}
 =\tfrac12+O(\sqrt a).
\]
Thus \(\lambda\ge1/2\). Reflecting both the measure and \(E\)
gives the same restrictions for the negative tail.
\end{proof}

The order of the two assertions matters. For \(0\le C<1/2\),
multiplying \eqref{eq:sharp-pair} by \(2C\) and using
\(2C|B_\sigma(u)|\le |B_\sigma(u)|\) shows that \(\lambda=C\)
is admissible. Thus the lower bound on \(\lambda\) in
Theorem~\ref{thm:two-intervals} refers to the maximal value of \(C\).

The same sharp pair holds for non-strict tails when the inequality
is required at every level. Indeed, for a measurable set \(S\),
\[
 |S|+\tfrac12|E\setminus S|
 =|S\setminus E|+\tfrac12|S\cap E|+\tfrac12|E|
\]
is increasing under inclusion. This proves sufficiency for
\(\{\sigma q\ge u\}\), and the version with \(|E|\) follows as
well. Conversely, let \(v\downarrow u\) through \(v>u\).
The sets \(\{\sigma q\ge v\}\) increase to \(B_\sigma(u)\), and
their complements in \(E\) decrease to \(E\setminus B_\sigma(u)\).
Since \(|E|<\infty\), passing to the limit recovers the bound
for strict tails with the same coefficients. The example above
has \(|\{q\ge1\}|=1\), whereas \(|\{q>1\}|=a-\delta\).

\emph{The phase and the two intervals.}
With the logarithm tending to zero at
infinity, \eqref{eq:two-transform} gives
\[
 \log(1-Q(z))=\frac12\int_0^a\frac{\dd t}{t-z}
                   +\frac12\int_\delta^1\frac{\dd t}{t-z}.
\]
Indeed, twice the right side is a logarithm of \(R(z)^2\),
and the normalization fixes the branch. The two integrals
give a normalized phase \(\pi^{-1}\arg(1-Q)\) equal to \(1/2\)
on \(J\), to one on the overlap \((\delta,a)\), and to zero
elsewhere, up to endpoints. Thus the overlap gives exactly the
strict tail. For the use of averages of Krein functions to form
geometric means of Herglotz functions, see Poltoratski and Remling
\cite[Section~2, (2.1) in the longer version]{pr}.

The ratio in \eqref{eq:two-transform} is also related to the
classical parametrization of reflectionless measures. In
\cite[(1.1)--(1.2)]{yud} take the compact set
\([0,\delta]\cup[a,1]\) and choose the right endpoint \(a\) as
the parameter in the gap. The corresponding function is
\[
 G(z)=-\frac{z-a}{D_{0,1}(z)D_{\delta,a}(z)}
     =\int\frac{\dd\rho(t)}{t-z},\qquad \rho(\R)=1 .
\]
In fact \((1-z)G(z)=R(z)\), as follows by squaring and checking
the limit at infinity. Since
\[
 1-(1-z)G(z)=\int\frac{1-t}{z-t}\dd\rho(t),
\]
our measure is \(\dd\mu(t)=(1-t)\dd\rho(t)\).

\emph{Relation to constrained Wishart densities.}
For the general inversion of Cauchy singular integrals on a
finite union of arcs see Pritsker \cite[Theorem~2.2]{pritsker}.
The particular density \eqref{eq:two-density} occurs in the study of the
number of eigenvalues of a Wishart matrix on one side of a barrier.
To compare normalizations, put
\[
 r=\frac4{1+a-\delta},\qquad \zeta=r\delta,\qquad
 a_{\rm MV}=ra,\qquad 1-\kappa=\frac{m_0}{m}.
\]
Then \(4+\zeta-a_{\rm MV}=r\). In the notation of Majumdar and
Vivo \cite[(14)--(15) in the arXiv version]{mv}, the two intervals
are \([0,\zeta]\) and \([a_{\rm MV},r]\). Their equilibrium density
\(f_\kappa^\star\) satisfies
\[
 2 f_\kappa^\star(rx)
 =\frac1\pi\sqrt{\frac{(x-a)(1-x)}{x(x-\delta)}}
 =\frac{\mathrm d\mu}{\mathrm dx}(x),\qquad x\in J.
\]
Indeed \(m=2/r\) and
\(\int_0^\zeta f_\kappa^\star(y)\dd y=rm_0/2=m_0/m\).
The two real branches off the support also appear in
\cite[(17) in the arXiv version]{mv}.

The same transform appears in Camacho Melo and P\'erez Castillo
\cite[(7)--(9)]{mpc}. In their notation take
\(\alpha=0\), \(x=\zeta\) and
\(\omega=ra/(4\delta)-1\). Their cubic then factors as
\[
 P_3(w)=(w-\zeta)w(w-4)+4\zeta w\omega
       =w(w-ra)(w-r).
\]
For the branch \(S(w)\sim1/w\) at infinity this gives
\[
 2S(rz)=1-\frac1{rz}\sqrt{\frac{P_3(rz)}{rz-\zeta}}
       =1-R(z)=Q(z),
\]
where the square root is asymptotic to \(rz\).
In the present application the two inner
endpoints approach zero at different rates. The term of order
\(\delta\) in \eqref{eq:two-mass} determines the optimal loss
for the exceptional interval.

\subsection{The deficit for two intervals}\label{sec:two-deficit}

The proof of Theorem~\ref{thm:two-intervals} uses \(\delta=a^{3/2}\).
We now determine exactly when the lower bound on the exceptional
length coefficient from \eqref{eq:two-density} tends to \(1/2\).
Keep \(u=1\), \(E=(0,\delta)\) and \(m_0=\mu(E)\). Write
\[
 \Delta(a,\delta)=a-\frac{\delta}{2}-\frac{m_0^2}{2m},
 \qquad
 \lambda_{a,\delta}=\frac{m_0^2/(2m)-(a-\delta)}{\delta}
                    =\frac12-\frac{\Delta(a,\delta)}{\delta}.
\]
By \eqref{eq:two-event}, \(\Delta\) is the difference between the
two sides of \eqref{eq:sharp-pair} for the positive tail. At
\(C=1/2\) this example requires \(\lambda\ge\lambda_{a,\delta}\)
for either choice of \(L\) in Theorem~\ref{thm:two-intervals}.

\begin{proposition}\label{prop:two-deficit}
Let \(0<\delta<a<1\). Let \(X\) have the arcsine law \(\nu_\delta\)
on \((0,\delta)\) and put \(A(t)=\sqrt{(a-t)(1-t)}\). Then
\begin{equation}\label{eq:variance-deficit}
 \Delta(a,\delta)=
 \frac{a(a-\delta)+\delta^2/8+\operatorname{Var}(A(X))}
      {1+a-\delta}>0.
\end{equation}
For any \(\delta=\delta(a)\) with \(0<\delta<a\), as \(a\downarrow0\),
\begin{equation}\label{eq:two-scales}
 \lambda_{a,\delta}\longrightarrow\frac12
 \quad\Longleftrightarrow\quad
 a^2=o(\delta)\quad\text{and}\quad\delta=o(a).
\end{equation}
\end{proposition}

\begin{proof}
\emph{The identity.}
By the first line of \eqref{eq:two-density}, \(m_0=\E A(X)\).
Writing \(X=\delta\sin^2\theta\) with \(\theta\) uniform on
\((0,\pi/2)\) gives
\[
 \E X=\frac{\delta}{2},\qquad
 \E X^2=\frac{2\delta^2}{\pi}\int_0^{\pi/2}\sin^4\theta\dd\theta
       =\frac{3\delta^2}{8},\qquad
 \operatorname{Var}(X)=\frac{\delta^2}{8}.
\]
Since \(A(X)^2=a-(1+a)X+X^2\), it follows that
\[
 m_0^2=a-\frac{(1+a)\delta}{2}+\frac{3\delta^2}{8}
              -\operatorname{Var}(A(X)).
\]
Subtract this from
\[
 (1+a-\delta)(a-\delta/2)
 =a+a^2-\delta/2-3a\delta/2+\delta^2/2.
\]
As \(2m=1+a-\delta\), this gives \eqref{eq:variance-deficit}.
In particular \(a(a-\delta)>0\) prevents equality at fixed endpoints.

\emph{The variance bounds.}
For \(0\le t\le\delta\) we have
\[
 -A'(t)=\frac{1+a-2t}{2\sqrt{(a-t)(1-t)}}
 \ge\frac{1-a}{2\sqrt a}.
\]
Indeed \(1+a-2t\ge1-a\) and \(A(t)\le\sqrt a\).
If \(\delta\le a/2\) and \(a\le1/4\), then \(a-t\ge a/2\) and
\(1-t\ge1/2\), so
\[
 -A'(t)\le\frac{1+a}{2\sqrt{(a/2)(1/2)}}\le\frac{2}{\sqrt a}.
\]
For an independent copy \(X'\) of \(X\), expanding the square gives
\[
 \operatorname{Var}(A(X))=\tfrac12\E\big(A(X)-A(X')\big)^2.
\]
Apply the mean value theorem between \(X\) and \(X'\), and use
\(\tfrac12\E(X-X')^2=\delta^2/8\). We obtain
\begin{equation}\label{eq:two-var-bounds}
 \frac{(1-a)^2\delta^2}{32a}
 \le\operatorname{Var}(A(X))\le\frac{\delta^2}{2a}.
\end{equation}
The lower bound holds for all \(0<\delta<a<1\). In the upper
bound we assume \(\delta\le a/2\) and \(a\le1/4\).

\emph{Necessity.}
If \(\lambda_{a,\delta}\to1/2\), then \(\Delta/\delta\to0\).
Since \(1+a-\delta\to1\), all three nonnegative terms in the
numerator of \eqref{eq:variance-deficit}, divided by \(\delta\),
tend to zero. In particular
\[
 \frac{a^2}{\delta}-a=\frac{a(a-\delta)}{\delta}\longrightarrow0,
 \qquad
 0\le\frac{(1-a)^2}{32}\frac{\delta}{a}
 \le\frac{\operatorname{Var}(A(X))}{\delta}\longrightarrow0.
\]
This proves both necessary conditions without assuming in advance
that \(\delta/a\) is small.

\emph{Sufficiency.}
If \(a^2=o(\delta)\) and \(\delta=o(a)\), then eventually
\(\delta\le a/2\) and \(a\le1/4\). By \eqref{eq:variance-deficit}
and \eqref{eq:two-var-bounds}, using \(1+a-\delta\ge1\), we get
\[
 0<\frac{\Delta}{\delta}
 \le \frac{a^2}{\delta}+\frac{\delta}{8}+\frac{\delta}{2a}
 \longrightarrow0.
\]
This proves \eqref{eq:two-scales}.
\end{proof}

Thus the powers \(\delta=a^\gamma\) that recover the optimal
exceptional coefficient are exactly those with \(1<\gamma<2\).
The equivalence concerns this particular family of measures.

\emph{A second proof of the two restrictions in
Theorem~\ref{thm:two-intervals}.}
For \(\delta=a^{3/2}\) and \(0<a\le1/4\), the estimates above give
\[
 0<\Delta\le a^2+\frac{\delta^2}{8}+\frac{\delta^2}{2a}
   =a^2\left(\frac32+\frac a8\right)<2a^2.
\]
The proposed bound with constants \(C,\lambda\) would imply
\[
 C\le\frac{a+(\lambda-1)\delta}{2(a-\delta/2-\Delta)}
 \le\frac{1+(\lambda-1)\sqrt a}{2(1-\sqrt a/2-2a)}.
\]
The numerator is positive for \(\lambda\ge0\), and
\(1-\sqrt a/2-2a\ge1/4\). Sending \(a\) to zero for fixed finite
\(\lambda\) gives \(C\le1/2\). At \(C=1/2\) we have
\[
 \lambda\ge\lambda_{a,\delta},\qquad
 \frac12-2\sqrt a<\lambda_{a,\delta}<\frac12.
\]
For any proposed \(\lambda<1/2\), every choice
\(0<a<\min\{1/4,(1/2-\lambda)^2/4\}\) therefore gives a
counterexample. By \eqref{eq:two-event} this works for both
lengths, and reflection again treats the other sign.

We can also compute the first correction to the limiting
coefficient. Still taking \(\delta=a^{3/2}\), we have uniformly
for \(0\le t\le\delta\)
\[
 -2\sqrt a\,A'(t)
 =\frac{1+a-2t}{\sqrt{(1-t/a)(1-t)}}=1+O(\sqrt a),
\]
since \(t/a\le\sqrt a\le1/2\). Squaring the mean value estimate
for \(A(X)-A(X')\) and averaging as above yields
\[
 \operatorname{Var}(A(X))
 =\frac{\delta^2}{32a}\big(1+O(\sqrt a)\big).
\]
In \eqref{eq:variance-deficit} we have \(a(a-\delta)=a^2-a^{5/2}\),
\(\delta^2=a^3\) and \(1+a-\delta=1+O(a)\). Hence
\[
 \Delta(a,a^{3/2})=\frac{33}{32}a^2+O(a^{5/2}),\qquad
 \lambda_{a,a^{3/2}}=\frac12-\frac{33}{32}\sqrt a+O(a).
\]

\subsection{A second proof by splitting the phase}\label{sec:phase-split}

We give a proof of \eqref{eq:phase-sharp} and \eqref{eq:sharp-pair}
that works directly at the prescribed level \(u\). The idea is to
vary the phase in opposite directions on \(E^c\) and keep it fixed
on \(E\). The resulting two measures control both the singular mass
on the whole line and the absolutely continuous mass on \(E\).

It suffices to consider the positive tail. Use the notation
\[
 \nu=\mu/u,\qquad M=m/u,\qquad
 F(z)=1-Q(z)/u=1+\int_\R\frac{\dd\nu(t)}{t-z}.
\]
Write \(\nu=\nu_{\rm ac}+\nu_{\rm s}\) for its Lebesgue decomposition.
We may replace \(E\) by a Borel representative, since all hypotheses
and conclusions involving \(E\) use only Lebesgue integrals or lengths.
Set
\[
 \xi(x)=\frac1\pi\lim_{y\downarrow0}\Im\log F(x+\ii y),
 \qquad
 h=\ind_{E^c}\min\{\xi,1-\xi\},\qquad H=\int_\R h(x)\dd x .
\]
Here \(0<\Im\log F<\pi\) in \(\mathbb H\).
The limit exists almost everywhere by bounded harmonicity.
Set \(\xi=0\) on the null set where the limit fails to exist.
By \eqref{eq:phase-mass}, \(0\le\xi\le1\) and \(\int_\R\xi=M\).
In particular \(0\le H\le M\).

\begin{proposition}\label{prop:phase-split}
With the notation above and \(B=B_+(u)\), one has
\begin{equation}\label{eq:split-mass}
 \big(\nu_{\rm s}(\R)+\nu_{\rm ac}(E)\big)^2+H^2\le M^2
\end{equation}
and
\begin{equation}\label{eq:split-length}
 M-H=\int_E\xi(x)\dd x+\int_{E^c}(2\xi(x)-1)_+\dd x
 \le |B|+\tfrac12|E\setminus B|.
\end{equation}
\end{proposition}

\begin{proof}
\emph{The two phases.}
For an integrable function \(\alpha\) put
\[
 L_\alpha(z)=\int_\R\frac{\alpha(t)}{t-z}\dd t.
\]
The bounded harmonic function \(\Im\log F\) is the Poisson integral
of \(\pi\xi\), hence equals \(\Im L_\xi\). The analytic functions
\(\log F\) and \(L_\xi\) differ by a real constant. Both tend to zero
at \(\ii Y\) as \(Y\to\infty\), by finiteness of \(\nu\) and
integrability of \(\xi\). Thus \(\log F=L_\xi\).

We use the geometric mean construction of Poltoratski and Remling
\cite[Section~2, (2.1) in the longer version]{pr}. Here the
normalization is at infinity. At each point of \(E^c\) we take the
largest nonnegative displacement that keeps both phases in
\([0,1]\). More precisely, put
\[
 \xi_\pm=\xi\pm h,\qquad F_\pm(z)=\exp L_{\xi_\pm}(z).
\]
Then \(0\le\xi_\pm\le1\), \(\int_\R\xi_\pm=M\pm H\), and
\begin{equation}\label{eq:split-product}
 F^2=F_+F_- .
\end{equation}
For \(\alpha=\xi_\pm\), the imaginary part of \(L_\alpha\) is
the Poisson integral of \(\pi\alpha\). It is strictly less than
\(\pi\) because \(\alpha\) is integrable and the Poisson kernel
is strictly positive. It is positive unless \(\alpha=0\) almost
everywhere. Thus each \(F_\pm\) maps \(\mathbb H\) into itself
or is identically one.

\emph{The masses of the two measures.}
Since \(|Y/(t-\ii Y)|\le1\) and \(Y/(t-\ii Y)\to\ii\), dominated
convergence gives
\[
 YL_{\xi_\pm}(\ii Y)\longrightarrow\ii(M\pm H),\qquad
 Y(F_\pm(\ii Y)-1)\longrightarrow\ii(M\pm H).
\]
The second limit follows by expanding the exponential at zero.
In the Herglotz representation of \(F_\pm\), let \(b_\pm\ge0\)
be the coefficient of \(z\) and let \(\nu_\pm\) be the positive
representing measure. Then
\[
 Y\Im F_\pm(\ii Y)=b_\pm Y^2+
  \int_\R\frac{Y^2}{t^2+Y^2}\dd\nu_\pm(t).
\]
The finite limit forces \(b_\pm=0\). Monotone convergence gives
\(\nu_\pm(\R)=M\pm H\). We can therefore absorb the subtraction
term in the representation into the real constant. Since
\(F_\pm(\ii Y)\to1\), we have proved
\begin{equation}\label{eq:split-rep}
 F_\pm(z)=1+\int_\R\frac{\dd\nu_\pm(t)}{t-z},
 \qquad \nu_\pm(\R)=M\pm H .
\end{equation}
This includes \(F_-\equiv1\) with \(\nu_-=0\) if \(H=M\).

\emph{Boundary values on \(E\).}
Each of \(\xi,\xi_+,\xi_-\) belongs to \(L^1\cap L^2\). For any
one of these functions \(\alpha\), \(L_\alpha\) has finite boundary
values almost everywhere. Indeed, with
\(\widehat\alpha(s)=\int_\R e^{-\ii st}\alpha(t)\dd t\), Fubini gives
\[
 L_\alpha(x+\ii y)
  =\ii\int_0^\infty e^{\ii sx-sy}\widehat\alpha(s)\dd s
  \qquad(y>0).
\]
The absolute integral before interchanging the integrals is
\(\|\alpha\|_1/y\). By Plancherel the right side is the Poisson
integral of the \(L^2\) function with Fourier transform
\(2\pi\ii\ind_{(0,\infty)}\widehat\alpha\), so convergence holds
at its Lebesgue points. Also \(\Im L_\alpha(x+\ii0)=\pi\alpha(x)\)
almost everywhere. Thus outside a common null set all three
exponentials have finite, nonzero boundary values.

For any of the measures \(\eta=\nu,\nu_+,\nu_-\), denote the
corresponding function in the above normalization by \(F_\eta\)
and put \(w_\eta=\mathrm d\eta_{\rm ac}/\mathrm dx\). Then
\(\Im F_\eta(x+\ii0)=\pi w_\eta(x)\) almost everywhere, by the
boundary differentiation theorem for Poisson integrals of measures.
At almost every point of \(E\) the three limiting arguments
coincide, since \(h=0\) there. Taking absolute values in
\eqref{eq:split-product} and
multiplying by \(\sin^2(\pi\xi)/\pi^2\) now gives
\begin{equation}\label{eq:split-ac}
 w_\nu^2=w_{\nu_+}w_{\nu_-}
 \qquad\text{Lebesgue almost everywhere on }E.
\end{equation}
This step also covers phases equal to zero or one.

\emph{The singular parts on the whole line.}
Let \(\rho=\nu+\nu_++\nu_-\) and put
\[
 F_\rho(z)=1+\int_\R\frac{\dd\rho(t)}{t-z}.
\]
We use Poltoratski's theorem on normalized Cauchy transforms
\cite[Theorem~2.7]{poltratio} in the half-plane form of
\cite[Theorem~2.1 and the following comment in the longer version]{pr}.
For each \(\eta=\nu,\nu_+,\nu_-\) it gives
\[
 \lim_{y\downarrow0}\frac{F_\eta(x+\ii y)}{F_\rho(x+\ii y)}
   =\frac{\mathrm d\eta}{\mathrm d\rho}(x)
 \qquad\text{for }\rho_{\rm s}\text{-almost every }x.
\]
Indeed all measures are finite and \(0\le\mathrm d\eta/\mathrm d\rho
\le1\). The real constants in the representations do not affect
the limit, since \(|F_\rho(x+\ii y)|\to\infty\) at
\(\rho_{\rm s}\)-almost every point. This also gives the zero limit
for \(\eta=0\). Divide \eqref{eq:split-product} by \(F_\rho^2\)
before taking the three limits. We obtain
\[
 \left(\frac{\mathrm d\nu}{\mathrm d\rho}\right)^2
  =\frac{\mathrm d\nu_+}{\mathrm d\rho}
   \frac{\mathrm d\nu_-}{\mathrm d\rho}
 \qquad \rho_{\rm s}\text{-almost everywhere}.
\]

Choose a Borel null set \(N\) carrying \(\rho_{\rm s}\). It carries
the singular parts of all three measures. Put \(S=E\cup N\) and
\(\dd\beta=\dd x+\dd\rho_{\rm s}\). On \(N\) we have
\(\rho|_N=\beta|_N\), whereas off \(N\) the three densities with
respect to \(\beta\) are \(w_\eta\). Combining the last identity
with \eqref{eq:split-ac} and using nonnegativity, we have on \(S\)
\[
 \frac{\mathrm d\nu}{\mathrm d\beta}
  =\sqrt{\frac{\mathrm d\nu_+}{\mathrm d\beta}
         \frac{\mathrm d\nu_-}{\mathrm d\beta}}
 \qquad\beta\text{-almost everywhere}.
\]
Consequently Cauchy--Schwarz and \eqref{eq:split-rep} yield
\[
 \big(\nu_{\rm s}(\R)+\nu_{\rm ac}(E)\big)^2
  =\nu(S)^2\le\nu_+(S)\nu_-(S)
  \le(M+H)(M-H).
\]
This proves \eqref{eq:split-mass}, including the case
\(\rho_{\rm s}=0\) when we may take \(N=\varnothing\).

\emph{The strict level.}
The boundary value of \(F\) has real part \(1-q/u\) and is nonzero
almost everywhere. Thus \(B=\{\xi>1/2\}\) up to a null set, with
\(\xi=1/2\) almost everywhere on the level set \(q=u\).
On \(E\), \(\xi-h=\xi\) is bounded by one on \(B\) and by \(1/2\)
on \(B^c\). On \(E^c\),
\[
 \xi-h=\xi-\min\{\xi,1-\xi\}=(2\xi-1)_+\le\ind_B .
\]
Integrating and using \(\int_\R\xi=M\) gives
\[
 M-H\le|E\cap B|+\tfrac12|E\setminus B|+|B\setminus E|,
\]
which proves \eqref{eq:split-length}.
\end{proof}

One can express the phase term in \eqref{eq:split-mass} directly
in terms of the original boundary functions. Since
\(uF(x+\ii0)=u-q(x)+\ii p(x)\), the smaller of the angles to
the two real half-axes gives
\[
 H=\frac{1}{\pi}\int_{E^c}\arctan\frac{p(x)}{|u-q(x)|}\dd x .
\]
The integrand is \(\pi/2\) when \(q=u\) and \(p>0\).
The set where \(q=u\) and \(p=0\) is null by the nonvanishing
of the boundary values proved above.

\begin{proof}[Alternative proof of \eqref{eq:phase-sharp} and \eqref{eq:sharp-pair}]
Since \(\mathrm d\nu_{\rm ac}/\mathrm dx=p/(\pi u)\) almost everywhere, the hypothesis of
Lemma~\ref{lem:phase} gives
\[
 \nu_{\rm s}(\R)+\nu_{\rm ac}(E)
   =M-\frac{1}{\pi u}\int_{E^c}p(x)\dd x
   \ge\frac{m_0}{u}.
\]
It follows from \eqref{eq:split-mass} that
\(0\le H\le\sqrt{M^2-(m_0/u)^2}\). Hence \eqref{eq:split-length}
implies
\[
 \begin{aligned}
 u\big(|B|+\tfrac12|E\setminus B|\big)
 &\ge u(M-H)\ge m-\sqrt{m^2-m_0^2}\\
 &=\frac{m_0^2}{m+\sqrt{m^2-m_0^2}}\ge\frac{m_0^2}{2m}.
 \end{aligned}
\]
The argument includes \(m_0=0\) and \(m_0=m\). For the negative
tail, replace \(\mu\) by its reflection and \(E\) by \(-E\).
The boundary functions become \(-q(-x)\) and \(p(-x)\), so the
mass condition is unchanged.
\end{proof}

\emph{Equality for the mixed measure.}
Take \eqref{eq:mixed-measure} with \(0\le a<b\), \(E=\varnothing\)
and \(m_0=u\sqrt{ab}\). The boundary values in
\eqref{eq:mixed-transform} give
\[
 \xi=\ind_{(0,a)}+\tfrac12\ind_{(a,b)},\qquad
 \xi_+=\ind_{(0,b)},\qquad \xi_-=\ind_{(0,a)} .
\]
Since \(\exp\int_0^c\dd t/(t-z)=1-c/z\), the two measures are
\(b\delta_0\) and \(a\delta_0\). Thus \(M=(a+b)/2\),
\(H=(b-a)/2\), \(M^2-H^2=ab\) and \(M-H=a=|B|\).
Both estimates in Proposition~\ref{prop:phase-split} are equalities.
For \(\mu=m\delta_0\) and \(E=\varnothing\), we have
\(F(z)=1-M/z\) and \(\xi=\xi_+=\xi_-=\ind_{(0,M)}\).
Thus \(H=0\) and \(M=|B|\), giving equality also when \(m_0=m\).

\emph{Where the variance enters.}
For \eqref{eq:two-density} we have \(u=1\) and \(E=(0,\delta)\).
The phase computed in Section~\ref{sec:two-intervals} gives
\(h=\tfrac12\ind_{(a,1)}\), so \(H=(1-a)/2\). The two phases now
have the form
\[
 \xi_\pm=\tfrac12\ind_{(0,\delta)}+\ind_{(\delta,c_\pm)},
 \qquad c_+=1,\quad c_-=a.
\]
Exponentiating their Cauchy integrals yields
\[
 F_\pm(z)=\frac{z-c_\pm}{D_{0,\delta}(z)}
         =1+\int_0^\delta\frac{c_\pm-t}{t-z}\dd\nu_\delta(t).
\]
For the first equality one can square both sides and use the
normalization at infinity. The second follows by writing
\(c_\pm-t=(c_\pm-z)-(t-z)\) and using the arcsine transform.
Thus \(\dd\nu_\pm(t)=(c_\pm-t)\dd\nu_\delta(t)\), with masses
\(1-\delta/2\) and \(a-\delta/2\), respectively. Both measures
give full mass to \(E\). In particular
\[
 M-H=a-\delta/2=|B|+\tfrac12|E\setminus B|.
\]
The only loss in \eqref{eq:split-mass} is now Cauchy--Schwarz on
\((0,\delta)\) for \(\sqrt{1-t}\) and \(\sqrt{a-t}\) with respect
to \(\nu_\delta\). In the notation of Proposition~\ref{prop:two-deficit}
this loss equals
\[
 \begin{aligned}
 (M+H)(M-H)-m_0^2
  &=(1-\delta/2)(a-\delta/2)-\big(\E A(X)\big)^2\\
  &=\operatorname{Var}(A(X))-\delta^2/8 .
 \end{aligned}
\]
It is strictly positive since the two functions are not proportional
when \(a<1\). Finally \(M=m\), so
\[
 2m\Delta=(M-H)^2+\big((M+H)(M-H)-m_0^2\big).
\]
Substituting \(M-H=a-\delta/2\) recovers
\eqref{eq:variance-deficit}. Together with \eqref{eq:two-scales}
and the bounds following it, this completes the alternative proof
of Theorem~\ref{thm:two-intervals}.

\subsection{Asymptotically optimal length of the first interval}\label{sec:optimal-spacing}

Proposition~\ref{prop:two-deficit} identifies the paths on which
\(\lambda_{a,\delta}\to1/2\). In the family \eqref{eq:two-density}
we now fix the second interval \([a,1]\) and vary the length
\(\delta\) of the first interval \([0,\delta]\). The gap between
the intervals has length \(a-\delta\). At the quadratic coefficient
\(C=1/2\) put
\[
 d(a,\delta)=\frac12-\lambda_{a,\delta}
            =\frac{\Delta(a,\delta)}{\delta}.
\]
Thus the strongest restriction on \(\lambda\) within this family
comes from minimizing \(d\). We first determine the leading term
as \(a\downarrow0\). Proposition~\ref{prop:unique-length} below
proves uniqueness of the maximizer of \(\lambda_{a,\delta}\) for
each \(a\in(0,1)\) and gives the next terms in the expansions.

\begin{proposition}\label{prop:optimal-spacing}
For \(0<\delta<a\le1/2\),
\begin{equation}\label{eq:spacing-bounds}
 \frac{a^2}{6\delta}+\frac{\delta}{192a}
 \le d(a,\delta)\le
 \frac{a^2}{\delta}+\frac{\delta}{a}.
\end{equation}
As \(a\downarrow0\),
\begin{equation}\label{eq:spacing-sup}
 \sup_{0<\delta<a}\lambda_{a,\delta}
 =\frac12-\sqrt{\frac a8}+O(a).
\end{equation}
More precisely, for any choice \(0<\delta(a)<a\),
\begin{equation}\label{eq:spacing-iff}
 \frac{d(a,\delta(a))}{\sqrt a}\longrightarrow\frac1{\sqrt8}
 \quad\Longleftrightarrow\quad
 \frac{\delta(a)}{a^{3/2}}\longrightarrow4\sqrt2 .
\end{equation}
\end{proposition}

\begin{proof}
\emph{Bounds uniform in the two endpoints.}
Keep \(A\) and \(X\) from Proposition~\ref{prop:two-deficit}.
Writing \(V_A=\operatorname{Var}(A(X))\), we can regroup
\eqref{eq:variance-deficit} as
\begin{equation}\label{eq:spacing-square}
 (1+a-\delta)\Delta=(a-\delta/2)^2+V_A-\delta^2/8.
\end{equation}
The last two terms together are the loss in Cauchy--Schwarz
computed at the end of Section~\ref{sec:phase-split}.
To bound them from below, differentiate once more. On \([0,\delta]\)
we have
\[
 A''(t)=-\frac{(1-a)^2}{4A(t)^3}<0,\qquad
 -A'(t)\ge -A'(0)=\frac{1+a}{2\sqrt a}.
\]
For an independent copy \(X'\) of \(X\), the mean value theorem gives
\[
 V_A=\tfrac12\E\big(A(X)-A(X')\big)^2
      \ge\frac{(1+a)^2}{4a}\operatorname{Var}(X)
      =\frac{(1+a)^2\delta^2}{32a}.
\]
Subtracting \(\delta^2/8\) leaves at least
\((1-a)^2\delta^2/(32a)\). As \(a-\delta/2\ge a/2\),
\(1-a\ge1/2\) and \(1+a-\delta\le3/2\), it follows that
\[
 \Delta\ge\frac23\left(\frac{a^2}{4}+\frac{\delta^2}{128a}\right).
\]

For the upper bound we use the range of \(A\), which stays bounded
even as \(\delta\uparrow a\). The mean minimizes the mean square
distance to a constant. Comparing it with the midpoint of
\([A(\delta),\sqrt a]\) gives
\[
 V_A\le\frac{(\sqrt a-A(\delta))^2}{4}
 =\frac{\delta^2(1+a-\delta)^2}{4(\sqrt a+A(\delta))^2}
 \le\frac{\delta^2}{a}.
\]
Here \(a-A(\delta)^2=\delta(1+a-\delta)\) and \(1+a-\delta<2\).
Since \(1+a-\delta\ge1\), \eqref{eq:spacing-square} implies
\(\Delta\le a^2+\delta^2/a\). Dividing both bounds by \(\delta\)
proves \eqref{eq:spacing-bounds}. In particular the two positive
terms in the lower bound give both necessities in
\eqref{eq:two-scales} at once.

\emph{The leading constant.}
Write \(\delta=k a^{3/2}\). First restrict \(k\) to a fixed compact
subinterval of \((0,\infty)\). For \(0\le t\le\delta\) we have
\(t/a\le k\sqrt a\), which is at most \(1/2\) for all sufficiently
small \(a\), uniformly in this range of \(k\). Hence
\[
 -2\sqrt a\,A'(t)
   =\frac{1+a-2t}{\sqrt{(1-t/a)(1-t)}}=1+O(\sqrt a).
\]
Applying the mean value theorem to the two copies of \(X\) as
above yields \(V_A=\delta^2(1+O(\sqrt a))/(32a)\). It follows from
\eqref{eq:variance-deficit} that
\begin{equation}\label{eq:spacing-profile}
 \begin{aligned}
 d(a,\delta)
 &=\frac{a^2/\delta-a+\delta/8+V_A/\delta}{1+a-\delta}\\
 &=\sqrt a\left(\frac1k+\frac{k}{32}\right)+O(a).
 \end{aligned}
\end{equation}
The error is uniform on each such compact interval. The choice
\(k=1\) recovers the coefficient \(33/32\) in
Section~\ref{sec:two-deficit}.

It remains to justify minimizing this expansion. For every
admissible \(k\), \eqref{eq:spacing-bounds} gives
\[
 \frac{d(a,k a^{3/2})}{\sqrt a}\ge\frac1{6k}+\frac{k}{192}.
\]
At \(k=\sqrt{32}\) the quotient tends to \(1/\sqrt8<1\).
Thus for small \(a\) it suffices to take the infimum over the
choices with \(d(a,\delta)\le\sqrt a\). The last lower bound
confines all these choices to \(1/6\le k\le192\). We may now
use \eqref{eq:spacing-profile} uniformly. The identity
\[
 \frac1k+\frac{k}{32}-\frac1{\sqrt8}
 =\frac{(k-\sqrt{32})^2}{32k}
\]
gives \(\inf_{0<\delta<a}d(a,\delta)=\sqrt{a/8}+O(a)\), proving
\eqref{eq:spacing-sup}. If \(d(a,\delta)/\sqrt a\to1/\sqrt8\),
the same compactness argument applies and the square forces
\(k\to\sqrt{32}\). Conversely this convergence of \(k\) suffices
by \eqref{eq:spacing-profile}. This proves \eqref{eq:spacing-iff}.
\end{proof}

Related constructions use a narrow interval to divide an atom.
In the splitting lemma of Poltoratski and Remling
\cite[Lemma~3.4 in the preprint]{prsplit}, an interval of length
\(\varepsilon^2\) with phase \(1/2\) separates two nearby atoms
on a scale of order \(\varepsilon\). The authors prescribe the
limiting proportions of their masses. Li
\cite[Lemmas~2.1, 2.3 and 2.4]{liwidom} uses algebraic multipliers
to insert intervals and redistribute atomic mass in a construction
of reflectionless measures with a singular continuous component.
For the two intervals \([0,\delta]\) and \([a,1]\), the product in
\cite[(2.3)]{liwidom} with gap parameter \(a\) gives
\[
 -\frac{z-a}{D_{0,\delta}(z)D_{a,1}(z)}=G(z)
\]
in the notation of Section~\ref{sec:two-intervals}. Indeed the
two products of roots in the denominators have the same square
and agree at infinity. Our measure \eqref{eq:two-density} is
absolutely continuous on the two intervals. The optimization
above concerns the deficit divided by the length of the first
interval.

\subsection{A local proof of the phase mass bound}\label{sec:phase-local-proof}

We return to the notation of Proposition~\ref{prop:phase-split}.
The proof there uses the ratio theorem for Cauchy transforms.
For related arguments on the singular parts of geometric means
see Poltoratski and Remling \cite[(2.2)--(2.5) in the longer version]{pr}.
For another proof of the ratio theorem see Jak\v{s}i\'c and Last
\cite[Theorem~1.1]{jlratio}. To prove \eqref{eq:split-mass} directly,
we keep the phase fixed on an open set containing both \(E\) and
a null set carrying the singular part of \(\nu\). Stieltjes inversion
then compares the full measures there. Only the integral of the
phase change has to pass to the limit.

\begin{proof}[Local proof of \eqref{eq:split-mass}]
\emph{A local identity.}
Let \(W\subset\R\) be open. Recall that
\(h=\ind_{E^c}\min\{\xi,1-\xi\}\). Put
\[
 h_W=h\ind_{W^c},\qquad H_W=\int_\R h_W(t)\dd t,\qquad
 G_{\pm,W}=\exp(\pm L_{h_W}),\qquad F_{\pm,W}=F G_{\pm,W}.
\]
As \(0\le h_W\le h\), both \(\xi\pm h_W\) take values in \([0,1]\).
Applying the argument of \eqref{eq:split-rep} to these two phases gives
\[
 F_{\pm,W}(z)=1+\int_\R\frac{\dd\nu_{\pm,W}(t)}{t-z},\qquad
 \nu_{\pm,W}(\R)=M\pm H_W .
\]
Every compact subinterval of \(W\) is at positive distance from
\(W^c\), and \(h_W\) vanishes on \(W\). Thus \(L_{h_W}\) extends
analytically across \(W\) and is real there. The multipliers
\(G_{\pm,W}\) are positive on \(W\) and reciprocal to each other.
We claim the following equality of measures on \(W\), including
their singular parts,
\begin{equation}\label{eq:local-multiplier}
 \dd\nu_{\pm,W}(x)=G_{\pm,W}(x)\dd\nu(x)\qquad(x\in W).
\end{equation}

To prove it, write \(G=G_{\pm,W}\) and take a real
\(\phi\in C_c(W)\), extended by zero to \(\R\).
Stieltjes inversion in its weak form gives
\[
 \int\phi\dd\nu_{\pm,W}
 =\lim_{y\downarrow0}\frac1\pi\int_\R
   \phi(x)\Im\big(G(x+\ii y)F(x+\ii y)\big)\dd x .
\]
Indeed, for \(P_y(x)=y/(\pi(x^2+y^2))\) the last integral, including
the factor \(1/\pi\), equals \(\int (P_y*\phi)\dd\nu_{\pm,W}\),
and \(P_y*\phi\to\phi\) uniformly. For the inversion formula and
the use of a local analytic multiplier, see Kostenko, Sakhnovich
and Teschl \cite[Lemma~3.2, (3.10) and the proof of Lemma~3.3]{kstinv}.

Decompose \(\Im(GF)=(\Re G)\Im F+(\Im G)\Re F\).
On the support of \(\phi\), \(\Re G(x+\ii y)\to G(x)\) uniformly.
Since \(\int_\R\Im F(x+\ii y)\dd x=\pi M\), the first term gives
\(\int\phi G\dd\nu\) in the limit. For the second term,
\(\Im G(x+\ii y)=O(y)\) uniformly on the same compact set.
For every real \(x\), even at an atom,
\[
 y\Re F(x+\ii y)
  =y+\int_\R\frac{y(t-x)}{(t-x)^2+y^2}\dd\nu(t)
  \longrightarrow0,\qquad
 |y\Re F(x+\ii y)|\le y+M/2 .
\]
Indeed the kernel is bounded in modulus by \(1/2\) and tends to
zero for every \(t\), including \(t=x\). Dominated convergence,
first in \(t\) and then against \(\phi(x)\dd x\), shows that the
second term contributes zero. This proves \eqref{eq:local-multiplier}.

\emph{An open neighborhood of the singular mass.}
Let \(N_0\) be a Borel null set carrying \(\nu_{\rm s}\). For any
\(\varepsilon>0\), outer regularity and \(|E|<\infty\) give an
open \(W\supset E\cup N_0\) with \(|W\setminus E|<\varepsilon\).
By \eqref{eq:local-multiplier} and Cauchy--Schwarz,
\[
 \begin{aligned}
 \big(\nu_{\rm s}(\R)+\nu_{\rm ac}(E)\big)^2
 &\le\nu(W)^2
 =\left(\int_W\sqrt{G_{+,W}G_{-,W}}\dd\nu\right)^2\\
 &\le\nu_{+,W}(W)\nu_{-,W}(W)
 \le(M+H_W)(M-H_W).
 \end{aligned}
\]
As \(h=0\) on \(E\) and \(0\le h\le1/2\),
\[
 0\le H-H_W=\int_{W\setminus E}h(x)\dd x<\varepsilon/2.
\]
Letting \(\varepsilon\downarrow0\) proves \eqref{eq:split-mass}.
Only the scalar \(H_W\) had to converge in this argument.
\end{proof}

\emph{Recovering the identity of densities.}
The local argument also recovers the product identity on the
singular part used in Section~\ref{sec:phase-split}. For this
identity we allow \(E\) to be any Borel set, even of infinite
length. Indeed \(0\le h\le\xi\) still gives \(h\in L^1\), and
\eqref{eq:local-multiplier} holds for every open \(W\).
We will use this extension in Section~\ref{sec:phase-equality}.

Let \(\rho=\nu+\nu_++\nu_-\), choose a Borel null set \(N\)
carrying \(\rho_{\rm s}\), and put \(S=E\cup N\). With
\[
 f=\frac{\mathrm d\nu}{\mathrm d\rho},\qquad
 f_\pm=\frac{\mathrm d\nu_\pm}{\mathrm d\rho},
\]
we will show that
\begin{equation}\label{eq:local-product}
 f=\sqrt{f_+f_-}\qquad \rho\text{-almost everywhere on }S .
\end{equation}
In particular this includes singular continuous mass outside \(E\).

Fix a nonempty compact set \(J\subset S\) and take
\(W_j=\{x:\operatorname{dist}(x,J)<1/j\}\). Since \(h=0\)
Lebesgue almost everywhere on \(J\), dominated convergence gives
\(\|h_{W_j}-h\|_1\to0\). Write \(\nu_{\pm,j}=\nu_{\pm,W_j}\).
Applying \eqref{eq:local-multiplier} on \(J\) gives
\[
 \nu(J)^2\le\nu_{+,j}(J)\nu_{-,j}(J).
\]
The bound
\[
 |L_{h_{W_j}}(z)-L_h(z)|\le\frac{\|h_{W_j}-h\|_1}{\Im z}
\]
implies local uniform convergence of \(F_{\pm,W_j}\) to \(F_\pm\)
in \(\mathbb H\). Hence for fixed \(y>0\) and \(\phi\in C_c(\R)\),
\[
 \int (P_y*\phi)\dd\nu_{\pm,j}\longrightarrow
 \int (P_y*\phi)\dd\nu_\pm
\]
by integrating imaginary parts over the support of \(\phi\).
Since \(\nu_{\pm,j}(\R),\nu_\pm(\R)\le2M\), uniform approximation
of \(\phi\) by \(P_y*\phi\) gives convergence against \(\phi\) itself.
Approximating \(\ind_J\) from above by continuous functions of
compact support now gives
\(\limsup_j\nu_{\pm,j}(J)\le\nu_\pm(J)\). Thus
\[
 \nu(J)^2\le\limsup_{j\to\infty}\big(\nu_{+,j}(J)\nu_{-,j}(J)\big)
 \le\nu_+(J)\nu_-(J).
\]
The arithmetic--geometric mean inequality now gives
\[
 2\nu(J)\le r\nu_+(J)+r^{-1}\nu_-(J)\quad(r>0).
\]
For each fixed \(r>0\), inner regularity extends the bound
\(2\nu\le r\nu_++r^{-1}\nu_-\) to every Borel subset of \(S\).
Taking densities with respect to \(\rho\), we obtain
\(2f\le r f_++r^{-1}f_-\) on a common set of full
\(\rho\)-measure in \(S\) for all positive rational \(r\).
Taking the infimum gives \(f\le\sqrt{f_+f_-}\) there, also when
one factor vanishes.

The reverse inequality holds on the whole line. For
\(z=x+\ii y\in\mathbb H\), put \(\theta_\pm=\Im L_{\xi_\pm}(z)\).
Then \(\arg F(z)=(\theta_++\theta_-)/2\) and
\[
 \sin^2\!\left(\frac{\theta_++\theta_-}{2}\right)
 -\sin\theta_+\sin\theta_-
 =\sin^2\!\left(\frac{\theta_+-\theta_-}{2}\right)\ge0 .
\]
By \eqref{eq:split-product} we have
\(\Im F\ge\sqrt{\Im F_+\Im F_-}\).
Cauchy--Schwarz with respect to \(P_y(x-t)\dd\rho(t)\) therefore
gives
\[
 (P_y*\nu)(x)\ge
 \sqrt{(P_y*\nu_+)(x)(P_y*\nu_-)(x)}
 \ge \big(P_y*(\sqrt{f_+f_-}\,\rho)\big)(x).
\]
Integrating against nonnegative functions in \(C_c(\R)\) and
letting \(y\downarrow0\) gives \(\nu\ge\sqrt{f_+f_-}\,\rho\).
This proves \eqref{eq:local-product}.

\subsection{A positive-part inequality for the phase}\label{sec:phase-dual}

There is also a direct link between the subharmonic function of
Section~\ref{sec:sharp-phase} and the phase estimate
\eqref{eq:split-mass}. Keep \(F,\nu,M,\xi\) as in
Section~\ref{sec:phase-split} and put
\[
 \psi=\min\{\xi,1-\xi\},\qquad
 w=\frac{\mathrm d\nu_{\rm ac}}{\mathrm dx}=\frac{p}{\pi u}.
\]
Both functions are nonnegative and integrable. For each choice of
\(E\), \(H=\int_{E^c}\psi\).

\begin{proposition}\label{prop:phase-dual}
For every \(\tau>0\),
\begin{equation}\label{eq:phase-positive}
 \int_\R\big(\psi(x)-\tau w(x)\big)_+\dd x
 \le M\big(\sqrt{1+\tau^2}-\tau\big).
\end{equation}
For fixed \(\nu\), this family of inequalities is equivalent to
\eqref{eq:split-mass} for all measurable \(E\) of finite length.
For each \(M>0\) and \(\tau>0\), equality in
\eqref{eq:phase-positive} is attainable.
\end{proposition}

\begin{proof}
\emph{Equivalence.}
For a measurable set \(D\subset\R\) write
\(s_D=\int_D w(x)\dd x\), so \(0\le s_D\le M\).
For \(D=E^c\) we have
\(\nu_{\rm s}(\R)+\nu_{\rm ac}(E)=M-s_D\).
Thus \eqref{eq:split-mass} says exactly that
\begin{equation}\label{eq:phase-subset}
 \int_D\psi(x)\dd x\le\sqrt{s_D(2M-s_D)} .
\end{equation}
If this holds whenever \(|D^c|<\infty\), apply it to
\(D\cup\{x:|x|>n\}\) and let \(n\to\infty\). Integrability of
\(\psi,w\) gives \eqref{eq:phase-subset} for arbitrary \(D\).

For \(0\le s\le M\) the vector
\((\sqrt{s(2M-s)},M-s)\) has length \(M\). Its scalar product
with \((1,\tau)\) gives
\[
 \sqrt{s(2M-s)}-\tau s
 \le M\big(\sqrt{1+\tau^2}-\tau\big).
\]
Taking \(D=\{\psi>\tau w\}\) in \eqref{eq:phase-subset} yields
\eqref{eq:phase-positive}. Conversely, if \eqref{eq:phase-positive}
holds for all \(\tau>0\), then
\[
 \int_D\psi(x)\dd x
 \le \tau s_D+\int_\R(\psi-\tau w)_+\dd x
 \le M\sqrt{1+\tau^2}-(M-s_D)\tau .
\]
For \(0<s_D<M\), take
\(\tau=(M-s_D)/\sqrt{s_D(2M-s_D)}\) to recover
\eqref{eq:phase-subset}. When \(s_D=0\) let \(\tau\to\infty\),
and when \(s_D=M\) let \(\tau\downarrow0\).

\emph{A pointwise estimate on the slit plane.}
We next prove \eqref{eq:phase-positive} directly. For this purpose
let \(U,R,g\) be the functions used in the proof of
Theorem~\ref{thm:phase-sharp}. For \(z=x+\ii y\in\mathbb H\)
and \(\theta=\arg z\) we claim that
\begin{equation}\label{eq:phase-envelope}
 U(z)\le\theta-\big(\min\{\theta,\pi-\theta\}-y\big)_+ .
\end{equation}
First, \(U(z)\le\arg z\). Indeed, \(U-\arg\) is bounded and
subharmonic on \(\mathbb H\), with boundary limit zero at every
nonzero real point. On the positive axis \(R\) tends to a positive
real number, and on the negative axis it tends to a real number
less than \(-1\), with \(1+R\) approaching the negative axis from
above. Thus \(\Im\log(1+R)\) tends to zero and \(\pi\), respectively,
and \(\Im(z-R)\to0\). Map the unit disc to \(\mathbb H\) taking
its centre to the point in question. The submean inequality on
concentric circles and bounded convergence give the assertion,
since only the two boundary points corresponding to zero and
infinity need be omitted.

Off the slit, \(R(-\bar z)=-\overline{R(z)}\) by the choice of root.
The principal arguments of \(1-R(z)\) and \(1+R(z)\) have opposite
signs, so their sum belongs to \((-\pi,\pi)\). Since
\((1-R(z))(1+R(z))=-z^2\), we have
\[
 \arg(1-R(z))+\arg(1+R(z))=2\theta-\pi .
\]
As \(\Im(-\bar z-R(-\bar z))=\Im(z-R(z))\), we get
\[
 U(-\bar z)-U(z)=\pi-2\theta .
\]
Continuity extends the identity to the slit. On the right half
of \(\mathbb H\), \eqref{eq:slit-majorant} gives \(U(z)\le y\).
On the left half, reflection gives \(U(z)\le y+2\theta-\pi\).
Consequently
\[
 U(z)\le\min\{\theta,y+(2\theta-\pi)_+\}
 =\theta-\big(\min\{\theta,\pi-\theta\}-y\big)_+,
\]
as claimed.

\emph{Poisson comparison at the given level.}
Fix \(\tau>0\). The function \(V(z)=U(\tau F(z))\) is subharmonic
and \(0\le V\le\pi\). Apply \eqref{eq:phase-envelope} before
taking boundary limits. At almost every \(x\),
\[
 \arg(\tau F(x+\ii\eta))\longrightarrow\pi\xi(x),
 \qquad
 \Im(\tau F(x+\ii\eta))\longrightarrow\pi\tau w(x)
 \qquad(\eta\downarrow0).
\]
It follows that
\[
 \limsup_{\eta\downarrow0}V(x+\ii\eta)
 \le\pi\big(\xi(x)-(\psi(x)-\tau w(x))_+\big).
\]
The expression in parentheses lies between zero and \(\xi(x)\).
For fixed \(Y>0\) the disc comparison used in
Theorem~\ref{thm:phase-sharp} gives
\[
 \pi YV(\ii(Y+\eta))
 \le\int_\R\frac{Y^2}{x^2+Y^2}V(x+\ii\eta)\dd x .
\]
The integrand is bounded by the integrable function
\(\pi Y^2/(x^2+Y^2)\). Taking the upper limit as \(\eta\downarrow0\)
and applying the reverse Fatou lemma yields
\[
 YV(\ii Y)\le\int_\R\frac{Y^2}{x^2+Y^2}
       \big(\xi(x)-(\psi(x)-\tau w(x))_+\big)\dd x .
\]
Since \(F(\ii Y)=1+\ii M/Y+o(Y^{-1})\) and \(g\) extends analytically
across the real axis near \(\tau>0\) with real values there, the left side tends to
\[
 M\tau g'(\tau)=M\big(1+\tau-\sqrt{1+\tau^2}\big).
\]
On the right we may use dominated convergence with majorant \(\xi\).
As \(\int_\R\xi=M\), rearrangement proves \eqref{eq:phase-positive}.
By the equivalence just proved, this also gives
\eqref{eq:split-mass} directly from \(U\).

\emph{Equality.}
Given \(M,\tau>0\), take
\[
 r=\frac{M}{\sqrt{1+\tau^2}},\qquad a=M-r,\qquad b=M+r
\]
in the mixed measure \eqref{eq:mixed-measure} at level \(u=1\).
Then \(0<a<b\) and the mass is \(M\). The phase calculation in
Section~\ref{sec:phase-split} gives
\(\psi=\tfrac12\ind_{(a,b)}\) almost everywhere. The atom has mass
\(\sqrt{ab}=\tau r\), so \(\int_\R w=M-\tau r\). Consequently
\[
 \int_\R(\psi-\tau w)_+\dd x
 \ge r-\tau(M-\tau r)
 =M\big(\sqrt{1+\tau^2}-\tau\big).
\]
The opposite inequality is \eqref{eq:phase-positive}, proving equality.
\end{proof}

One can also check the positive part directly. On \((a,b)\) put
\(P(x)=(x-a)(b-x)\). Since \(ab=\tau^2r^2\),
\[
 r^2x^2-abP(x)=(Mx-ab)^2\ge0,\qquad
 \tau w(x)=\frac{\tau\sqrt{P(x)}}{\pi x}\le\frac1\pi<\psi(x).
\]
Off this interval both \(w\) and \(\psi\) vanish almost everywhere.
Thus the positive part does not change the integral in this
example. Theorem~\ref{thm:phase-equality} below describes all
cases of equality.

\subsection{The unique optimal length and its asymptotics}\label{sec:unique-length}

We return to the measures \eqref{eq:two-density}. The leading
term in Proposition~\ref{prop:optimal-spacing} determines which
lengths are asymptotically optimal. To find the maximizer for
each fixed \(a\), we use the dependence of the variance in
\eqref{eq:variance-deficit} on the length of the first interval.

\begin{proposition}\label{prop:unique-length}
For each \(0<a<1\), the function \(\delta\mapsto d(a,\delta)\)
is strictly convex on \((0,a)\). It has a unique minimum at a point
\(\delta_*(a)\in(0,a)\). As \(a\downarrow0\),
\begin{equation}\label{eq:unique-length}
 \begin{aligned}
 \delta_*(a)&=4\sqrt2\,a^{3/2}-16a^2+O(a^{5/2}),\\
 \max_{0<\delta<a}\lambda_{a,\delta}
 &=\frac12-\sqrt{\frac a8}+\frac a2+O(a^{3/2}).
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
\emph{Strict convexity.}
Fix \(a\in(0,1)\). Let \(U\) have the arcsine law on \((0,1)\),
so that \(X=\delta U\) has law \(\nu_\delta\). Write
\[
 A(t)=\sqrt{(a-t)(1-t)},\qquad
 m_0(\delta)=\E A(\delta U),\qquad
 V(\delta)=\operatorname{Var}(A(\delta U)).
\]
The identity \eqref{eq:spacing-square} follows algebraically from
\eqref{eq:variance-deficit} for all \(0<\delta<a<1\). The restriction
\(a\le1/2\) in \eqref{eq:spacing-bounds} is unnecessary here.
Dividing by \(\delta(1+a-\delta)\) and using partial fractions gives
\begin{equation}\label{eq:convex-deficit}
 \begin{aligned}
 d(a,\delta)
 &=\frac{(a-\delta/2)^2}{\delta(1+a-\delta)}
   +\frac{V(\delta)-\delta^2/8}{\delta(1+a-\delta)}\\
 &=\frac{a^2}{(1+a)\delta}
   +\frac{(1-a)^2}{4(1+a)(1+a-\delta)}-\frac14
   +\frac{V(\delta)-\delta^2/8}{\delta(1+a-\delta)} .
 \end{aligned}
\end{equation}

We show that the last term is convex by expanding \(A\) at zero.
For \(|t|<a\) write \(A(t)=\sqrt a-\sum_{j\ge1}c_jt^j\).
We have \(c_1=(1+a)/(2\sqrt a)>0\). All other \(c_j\) are positive
as well, since
\[
 -A''(t)=\frac{(1-a)^2}{4a^{3/2}}
             (1-t/a)^{-3/2}(1-t)^{-3/2}
\]
has strictly positive Taylor coefficients. On every interval
\(|\delta|\le b<a\) the series for \(A(\delta U)\) converges
absolutely and uniformly in \(U\in[0,1]\). We may therefore multiply
the series and take expectations term by term to get
\[
 V(\delta)=\sum_{i,j\ge1}c_i c_j\,\delta^{i+j}
                    \Cov(U^i,U^j).
\]
For an independent copy \(U'\) of \(U\) we have
\[
 2\Cov(U^i,U^j)=\E\big[(U^i-(U')^i)(U^j-(U')^j)\big]>0
 \qquad(i,j\ge1),
\]
because both powers are strictly increasing and \(U\ne U'\)
almost surely. The coefficient of \(\delta^2\) in
\(V(\delta)-\delta^2/8\) is
\[
 c_1^2\operatorname{Var}(U)-\frac18
 =\frac{(1-a)^2}{32a}>0 .
\]
The higher coefficients are all positive. Dividing by \(\delta\)
and multiplying by the geometric series for \((1+a-\delta)^{-1}\)
gives a power series starting in degree one with nonnegative
coefficients, convergent for \(|\delta|<a\). Its second derivative
is nonnegative for \(0<\delta<a\). The first two fractions in the
last line of \eqref{eq:convex-deficit} have strictly positive second
derivatives. Thus \(\partial_\delta^2 d(a,\delta)>0\).

\emph{Existence of an interior minimum.}
At the left endpoint \eqref{eq:convex-deficit} gives
\[
 \partial_\delta d(a,\delta)
 =-\frac{a^2}{(1+a)\delta^2}+O_a(1)
 \qquad(\delta\downarrow0).
\]
At the right endpoint we use \(m_0'(\delta)=\E[U A'(\delta U)]\).
Differentiation under the integral is valid on compact subintervals
of \((0,a)\). Since \(A''<0\), the nonnegative integrand
\(-U A'(\delta U)\) increases as \(\delta\uparrow a\). Its limiting
integral diverges, since
\[
 \frac{-v A'(av)}{\pi\sqrt{v(1-v)}}
 \sim\frac{\sqrt{1-a}}{2\pi\sqrt a}\,\frac1{1-v}
 \qquad(v\uparrow1).
\]
Monotone convergence gives \(m_0'(\delta)\to-\infty\), while
bounded convergence gives \(m_0(\delta)\to\E A(aU)>0\). In
\[
 d(a,\delta)=\frac a\delta-\frac12
             -\frac{m_0(\delta)^2}{\delta(1+a-\delta)}
\]
the denominator in the last term tends to \(a>0\). It follows
that \(\partial_\delta d(a,\delta)\to+\infty\) as \(\delta\uparrow a\).
The derivative is continuous and strictly increasing, so it has
exactly one zero. At this point \(d\) attains its unique minimum
and \(\lambda_{a,\delta}\) its unique maximum.

\emph{Second-order asymptotics.}
Set \(s=\sqrt a\), \(\delta=ks^3\), \(k_0=\sqrt{32}\) and
\(k_*(s)=\delta_*(s^2)/s^3\). By \eqref{eq:spacing-sup} the minimum
divided by \(s\) tends to \(1/\sqrt8\). Hence \eqref{eq:spacing-iff}
gives \(k_*(s)\to k_0\).

Fix a compact interval \(I\subset(0,\infty)\) with \(k_0\) in its
interior. We need an expansion that also controls derivatives in
\(k\). Below, \(O_{C^2(I)}(s^j)\) denotes a remainder whose value
and first two \(k\)-derivatives are \(O_I(s^j)\) uniformly on \(I\).
For \(s>0\) sufficiently small and \(k\in I\),
\[
 \frac{A(ks^3 U)}{s}
 =\sqrt{(1-ksU)(1-ks^3 U)}
 =1-\frac{kU}{2}s-\frac{k^2U^2}{8}s^2+O_{C^2(I)}(s^3).
\]
Indeed both factors under the root are at least \(1/2\) for all
\(U\in[0,1]\) and sufficiently small \(|s|\). The third derivatives
in \(s\) of the square root and of its first two \(k\)-derivatives
are then uniformly bounded. Taylor's formula gives the asserted
uniformity, which is preserved under expectation.

The substitution \(U=\sin^2\theta\), with \(\theta\) uniform on
\((0,\pi/2)\), gives \(\E U^3=5/16\). Thus
\(\Cov(U,U^2)=5/16-(1/2)(3/8)=1/8=\operatorname{Var}(U)\).
After centering and squaring the expansion, we get
\[
 \begin{aligned}
 V(ks^3)
 &=\frac{k^2s^4}{4}\operatorname{Var}(U)
   +\frac{k^3s^5}{8}\Cov(U,U^2)+O_{C^2(I)}(s^6)\\
 &=\frac{k^2s^4}{32}+\frac{k^3s^5}{64}+O_{C^2(I)}(s^6).
 \end{aligned}
\]
Using \eqref{eq:variance-deficit} we obtain
\begin{equation}\label{eq:second-profile}
 \begin{aligned}
 \frac{d(s^2,ks^3)}s
 &=\frac{1/k-s+ks^2/8+V(ks^3)/(ks^4)}{1+s^2-ks^3}\\
 &=g(k)+s\,j(k)+O_{C^2(I)}(s^2),\\
 g(k)&=\frac1k+\frac{k}{32},\qquad
 j(k)=\frac{k^2}{64}-1 .
 \end{aligned}
\end{equation}
For small \(s\), \(k_*=k_*(s)\) lies in the interior of \(I\).
Differentiating \eqref{eq:second-profile} at the minimum gives
\(0=g'(k_*)+s\,j'(k_*)+O_I(s^2)\).
Since \(g'(k_0)=0\) and \(g''(k)=2/k^3\) is bounded below by a
positive constant on \(I\), we first get \(k_*-k_0=O(s)\).
Expanding the derivative at \(k_0\) now gives
\[
 k_*=k_0-s\,\frac{j'(k_0)}{g''(k_0)}+O(s^2)
     =k_0-\frac{k_0^4}{64}s+O(s^2)
     =k_0-16s+O(s^2).
\]
Multiplication by \(s^3\) gives the first line of
\eqref{eq:unique-length}. Finally \(g(k_*)=g(k_0)+O(s^2)\)
and \(j(k_*)=j(k_0)+O(s)=-1/2+O(s)\). Hence
\[
 d(s^2,k_*s^3)=\frac{s}{\sqrt8}-\frac{s^2}{2}+O(s^3).
\]
Subtracting this from \(1/2\) proves the second line.
\end{proof}

\subsection{Equality in the positive-part inequality}\label{sec:phase-equality}

We now classify the equality cases in Proposition~\ref{prop:phase-dual}.
We use its notation \(F,\nu,M,\xi,\psi,w\), with \(M>0\).
For a finite positive measure \(\sigma\) write
\[
 C_\sigma(z)=\int_\R\frac{\dd\sigma(t)}{t-z}\qquad(z\in\mathbb H),
\]
so \(F=1+C_\nu\). In this section all logarithms of functions
mapping \(\mathbb H\) into itself have imaginary part in \((0,\pi)\).

\begin{theorem}\label{thm:phase-equality}
Fix \(\tau>0\) and put
\[
 r=\frac{M}{\sqrt{1+\tau^2}},\qquad c_-=M-r,\qquad c_+=M+r.
\]
Equality holds in \eqref{eq:phase-positive} at \(\tau\) if and only
if there exists a probability measure \(\sigma\) singular with
respect to Lebesgue measure such that
\begin{equation}\label{eq:phase-extremizers}
 F(z)=\exp\!\left(\frac{\log(1+c_-C_\sigma(z))+
                         \log(1+c_+C_\sigma(z))}{2}\right).
\end{equation}
Every such \(\sigma\) gives a measure \(\nu\) of mass \(M\).
The parameter \(\sigma\) is unique and
\(\nu_{\rm s}=\sqrt{c_-c_+}\,\sigma=\tau r\,\sigma\).
\end{theorem}

\begin{proof}
\emph{An identity on the whole line.}
Let \(D\) be an arbitrary Borel set and put
\[
 E=D^c,\qquad h=\ind_D\psi,\qquad H=\int_D\psi(x)\dd x,\qquad
 s_D=\int_D w(x)\dd x .
\]
Use the phases \(\xi_\pm=\xi\pm h\) and their functions
\(F_\pm=\exp L_{\xi_\pm}=1+C_{\nu_\pm}\) from
Section~\ref{sec:phase-split}. The representation
\eqref{eq:split-rep} holds since \(0\le h\le\xi\in L^1\)
and \(0\le\xi_\pm\le1\). In particular the masses are \(M\pm H\).
Take \(\rho=\nu+\nu_++\nu_-\) and write \(f,f_+,f_-\) for the
densities of these three measures with respect to \(\rho\).
Choose a Borel null set \(N\) carrying \(\rho_{\rm s}\) and set
\(S=E\cup N\). We claim that
\begin{equation}\label{eq:whole-affinity}
 \int_\R\sqrt{f_+f_-}\dd\rho=\nu(S)=M-s_D .
\end{equation}

On \(S\) the integrand equals \(f\) by \eqref{eq:local-product}.
In the compact-set argument proving that identity, the convergence
\(\|h_{W_j}-h\|_1\to0\) uses only \(h\in L^1\) and the vanishing
of \(h\) Lebesgue almost everywhere on each compact subset of
\(S\). Thus the argument applies even when \(|E|=\infty\).
For almost every \(x\in D\) one has \(\xi_-(x)=0\) if
\(\xi(x)\le1/2\) and \(\xi_+(x)=1\) if \(\xi(x)\ge1/2\).
As in Section~\ref{sec:phase-split}, the boundary values of
\(F_\pm\) are finite and nonzero almost everywhere. Hence the
densities \(w_\pm(x)=\pi^{-1}\Im F_\pm(x+\ii0)\) satisfy
\[
 w_+(x)w_-(x)=0\qquad\text{for almost every }x\in D.
\]
On \(D\setminus N\) the measure \(\rho\) has density
\(w+w_++w_-\). Wherever this sum is positive we can divide
\(w_\pm\) by it to obtain \(f_\pm\). Thus \(f_+f_-=0\)
\(\rho\)-almost everywhere on \(D\setminus N\). This proves the
first equality in \eqref{eq:whole-affinity}. The second follows
because \(\nu(D\setminus N)=s_D\).

For \(H<M\), expanding a square and using \eqref{eq:whole-affinity}
gives the exact difference
\begin{equation}\label{eq:phase-mass-deficit}
 \sqrt{M^2-H^2}-(M-s_D)
 =\frac{\sqrt{M^2-H^2}}{2}
 \int_\R\left(\sqrt{\frac{f_+}{M+H}}-
              \sqrt{\frac{f_-}{M-H}}\right)^2\dd\rho .
\end{equation}
Indeed each normalized density integrates to one. It follows that
\(H^2+(M-s_D)^2\le M^2\), with equality precisely when
\begin{equation}\label{eq:proportional-split}
 \frac{\nu_+}{M+H}=\frac{\nu_-}{M-H}.
\end{equation}
If \(H=M\), then \(\nu_-=0\) and \eqref{eq:whole-affinity} gives
\(M-s_D=0\). The mass bound is then an equality without any
normalization of \(\nu_-\).

\emph{Necessity.}
Suppose that equality holds in \eqref{eq:phase-positive}. Take
\(D=\{\psi>\tau w\}\), choosing a Borel representative.
The integral on the left is \(H-\tau s_D\), so
\[
 M\sqrt{1+\tau^2}
 =H+\tau(M-s_D)
 \le\sqrt{1+\tau^2}\sqrt{H^2+(M-s_D)^2}
 \le M\sqrt{1+\tau^2}.
\]
Equality in the first inequality makes \((H,M-s_D)\) a positive
multiple of \((1,\tau)\), and equality in the second fixes its
length at \(M\). Thus
\[
 H=r,\qquad M-s_D=\tau r=\sqrt{c_-c_+}.
\]
In particular \(0<H<M\). By \eqref{eq:proportional-split} there is
a probability measure \(\sigma\) with \(\nu_\pm=c_\pm\sigma\).
Since \(\log F=L_\xi=(L_{\xi_+}+L_{\xi_-})/2\) and the two
logarithms have the specified branches, this proves
\eqref{eq:phase-extremizers}.

We next show that \(\sigma\) is singular. Write
\(w_\sigma=\mathrm d\sigma_{\rm ac}/\mathrm dx\). For almost every
\(x\in D\) we have \(0=w_+(x)w_-(x)=c_+c_-w_\sigma(x)^2\).
Since \(c_+c_->0\), this gives \(w_\sigma=0\) almost everywhere
on \(D\). On \(E\) the boundary arguments of \(F_+\)
and \(F_-\) agree almost everywhere. At these boundary points,
using \(F_\pm=1+c_\pm C_\sigma\), we get
\[
 0=\Im(F_+\overline{F_-})=(c_+-c_-)\Im C_\sigma .
\]
Since \(c_+-c_-=2r>0\) and
\(\Im C_\sigma(x+\ii0)=\pi w_\sigma(x)\) almost everywhere,
the density vanishes on \(E\) as well.

\emph{Sufficiency and uniqueness.}
Conversely, let \(\sigma\) be any singular probability measure and
define \(F\) by \eqref{eq:phase-extremizers}. Put
\(G_c=1+cC_\sigma\) for \(c=c_-,c_+\). Both functions take values
in \(\mathbb H\), so the average of their arguments lies strictly
between zero and \(\pi\). Hence \(F\) maps \(\mathbb H\) into
itself. Dominated convergence gives \(YC_\sigma(\ii Y)\to\ii\).
Expanding the two logarithms at one yields
\[
 F(\ii Y)=1+\frac{\ii(c_-+c_+)}{2Y}+o(Y^{-1})
         =1+\frac{\ii M}{Y}+o(Y^{-1}).
\]
As in the proof of \eqref{eq:split-rep}, the limit of
\(Y\Im F(\ii Y)\) rules out a linear term in the Herglotz
representation and gives total mass \(M\) by monotone convergence.
The limit of \(F(\ii Y)\) fixes the real constant. Thus
\(F=1+C_\nu\) for a unique finite positive measure \(\nu\) of
mass \(M\).

Let \(\xi_c\) be the boundary function of the bounded harmonic
function \(\pi^{-1}\Im\log G_c\). Thus \(0\le\xi_c\le1\).
The Poisson integral argument for \eqref{eq:phase-mass} gives
\(\int_\R\xi_c=c\), since \(Y\log G_c(\ii Y)\to\ii c\).
This step uses only the boundary values of the bounded phase.
As in Section~\ref{sec:phase-split}, we get
\(\log G_c=L_{\xi_c}\) and \(\xi_c\in L^1\cap L^2\).
The boundary value argument there gives finite limits of
\(L_{\xi_c}\) almost everywhere, so \(G_c\) has finite nonzero
boundary values almost everywhere. These values are real since
\(\sigma\) is singular. Writing \(t_\sigma(x)=C_\sigma(x+\ii0)\), we have
\[
 \xi_c(x)=\ind_{\{t_\sigma(x)<-1/c\}},\qquad
 \xi_{c_-}\le\xi_{c_+}\quad\text{almost everywhere}.
\]
Indeed the levels \(t_\sigma=-1/c\) are null sets by nonvanishing, and
\(-1/c_-<-1/c_+\). Averaging the two logarithms and using these
ordered indicator functions gives
\[
 \xi=\frac{\xi_{c_-}+\xi_{c_+}}2,\qquad
 \psi=\frac{\xi_{c_+}-\xi_{c_-}}2,\qquad
 \int_\R\psi(x)\dd x=r .
\]

Now split the phase with \(E=\varnothing\), so \(h=\psi\).
The resulting functions are exactly \(G_{c_+},G_{c_-}\), and
their representing measures are \(c_+\sigma,c_-\sigma\).
Take \(N\) as in \eqref{eq:local-product} for this split. Since
\(\sigma\) is singular, \(N\) carries both of these measures.
On \(N\), equation~\eqref{eq:local-product} gives
\[
 \frac{\mathrm d\nu}{\mathrm d\rho}
 =\sqrt{c_-c_+}\,\frac{\mathrm d\sigma}{\mathrm d\rho}
 \qquad \rho\text{-almost everywhere}.
\]
Restricting to \(N\) thus gives
\(\nu_{\rm s}=\sqrt{c_-c_+}\,\sigma=\tau r\,\sigma\).
In particular \(\sigma\) is uniquely determined by \(\nu\), and
\(\int_\R w(x)\dd x=M-\tau r\). We conclude that
\[
 \int_\R(\psi-\tau w)_+\dd x
 \ge r-\tau(M-\tau r)
 =M\big(\sqrt{1+\tau^2}-\tau\big).
\]
The reverse inequality is \eqref{eq:phase-positive}.
\end{proof}

The two parts of every extremal measure have positive mass, since
\(0<\tau r<M\). The absolutely continuous density can also be
read off from the real boundary values \(t_\sigma(x)\) above. Only
where \(1+c_-t_\sigma(x)\) and \(1+c_+t_\sigma(x)\) have opposite signs does
the average argument equal \(\pi/2\). By
\eqref{eq:phase-extremizers},
\[
 w(x)=\frac1\pi
 \sqrt{\big[-(1+c_-t_\sigma(x))(1+c_+t_\sigma(x))\big]_+}
 \qquad\text{almost everywhere}.
\]
For \(\sigma=\delta_0\), \(t_\sigma(x)=-1/x\) and this gives
\eqref{eq:mixed-measure} with \(u=1\), \(a=c_-\) and \(b=c_+\).
Taking instead the standard Cantor probability measure for
\(\sigma\) gives an extremal measure with a nonzero singular
continuous part and no atoms.

\subsection{A second-moment comparison under the Riemann hypothesis}\label{sec:lmq}

For the prescribed covariance, a conditional lower bound in \(W_2\)
also follows from the second-moment formulas of Lugar, Milinovich
and Quesada-Herrera \cite[Theorem~1.3.1]{lmq}. We give the deduction
to clarify the role of the tail estimate in Theorem~\ref{thm:modulus}.

Assume the Riemann hypothesis throughout this subsection. Fix
\(0<c<\pi\) and put \(h=c/H\). Let \(S_{\ind}(v)=\Im\log\zeta(1/2+\ii v)\)
as in \eqref{eq:count} for the character of conductor one. The argument
in \cite{lmq} is normalized by \(\pi\), so their two formulas for
\(0<h=o((\log U)^2)\) give
\[
 \int_0^U D_h(v)^2\dd v
 =\int_0^U \big(S_{\ind}(v+h)-S_{\ind}(v)\big)^2\dd v+o(U).
\]
Subtract the identity at \(U=T\) from that at \(U=2T\), using the
same \(h=c/\log T\) in both, and divide by \(T\).
Write \(J=N_\zeta(t+h)-N_\zeta(t)\). Equation~\eqref{eq:count} and
Stirling's formula give, almost surely,
\[
 S_{\ind}(t+h)-S_{\ind}(t)=\pi J-c/2+O_c(H^{-1}).
\]
By the Riemann--von Mangoldt formula,
\[
 \E J=\frac1T\left(\int_{2T}^{2T+h}N_\zeta(v)\dd v
             -\int_T^{T+h}N_\zeta(v)\dd v\right)
       =\frac{c}{2\pi}+o(1).
\]
Thus the error on squaring and averaging is \(O_c((1+\E J)/H)=o(1)\).
Since \(J\) is a nonnegative integer, \(J^2\ge J\), whence
\[
 \E[D_h(t)^2]=\pi^2\E[J^2]-\pi c\,\E J+c^2/4+o(1)
 \ge\pi c/2-c^2/4+o(1).
\]
Let \(Z\sim\N(0,\ell K_T/2)\) and \(\Delta Z=Z_2-Z_1\).
Projection onto \((-1,1)/\sqrt2\) sends \(R_T\) and \(\sqrt{2/\ell}\,Z\)
to \(D_h(t)/\sqrt\ell\) and \(\Delta Z/\sqrt\ell\), respectively.
The integral in \eqref{eq:kernel} gives \(\norm{\Delta Z}_2\le c/2\)
for this entire range of \(c\). For any coupling, the reverse
triangle inequality in \(L^2\) therefore gives
\[
 \sqrt\ell\, W_2(R_T,\N(0,K_T))
 \ge \norm{D_h(t)}_2-\norm{\Delta Z}_2.
\]
Taking the lower limit yields
\[
 \liminf_{T\to\infty}\sqrt\ell\,W_2(R_T,\N(0,K_T))
 \ge \sqrt{\pi c/2-c^2/4}-c/2>0 .
\]
A Gaussian with freely chosen covariance can match the second
moment of the projected increment. For sufficiently small fixed \(c>0\), the tail
comparison in Theorem~\ref{thm:modulus} gives an unconditional
\(W_1\) lower bound of order \(\ell^{-1/2}\) uniformly over all
Gaussian means and covariances.

\clearpage
\appendix
\section{A fixed-moment approximation on the critical line}\label{sec:analytic}

We prove Lemma~\ref{lem:trunc}. Fix \(\chi\), and write \(\Eu\) for
uniform averaging on \(\mathcal I=[T,2T+1]\). The average in
\eqref{eq:trunc} is \(1+1/T\) times this expectation. Throughout the
appendix, \(\rho=\beta+\ii\gamma\) runs over all nontrivial zeros of
\(L(s,\chi)\), with multiplicity. We estimate the complex logarithm
itself to retain both the log modulus and the full horizontal argument.

\subsection{Zero density and moments of Dirichlet polynomials}

Put \(w_\rho=H|\beta-1/2|\). The zero-density theorems of Selberg
\cite{selberg} and Fujii \cite[Lemma~1, p.~226]{fujii} give, for some
\(\kappa=\kappa_\chi>0\),
\begin{equation}\label{eq:density}
 \#\{\rho:0<\gamma\le4T,\ w_\rho\ge z\}
 \ll_\chi TH e^{-\kappa z}\qquad(z\ge0).
\end{equation}
See also \cite[equation~(2.3) and Remark~2.3]{inoueli}. For the right
half of the strip, use the threshold \(\sigma=1/2+z/H\).
In Fujii's short-interval estimate, take the starting height \(V\)
and length \(V/2\) for sufficiently large \(V\) and fixed conductor.
For \(\sigma=1/2+v\), \(0<v\le1/2\), this gives
\(O_\chi(V^{1-v/4}\log V)\). Summing over intervals with successive
endpoints in the ratio \(3/2\) gives the required exponential decay
on taking \(v=z/H\). Strict real-part thresholds can be approached
from below. An endpoint at ordinate \(4T\) costs \(O_\chi(H)\) by
the unit-interval estimate below, which is absorbed for \(0<v\le1/2\).
The map \(\rho\mapsto1-\bar\rho\) preserves the zero multiset of the
same character. At \(z=0\) use the total zero count, and for \(z>H/2\)
the set is empty. We shall also use the standard bound
\(O_\chi(\log(3+|v|))\) for the number of ordinates in a unit interval
centered at \(v\).

Writing \(e^{\alpha w}=e^{\alpha z}+\int_z^w\alpha e^{\alpha v}\dd v\)
for \(w\ge z\) and applying \eqref{eq:density} gives, uniformly for
\(0\le\alpha\le\kappa/2\),
\begin{equation}\label{eq:weighted}
 \sum_{\substack{0<\gamma\le4T\\ w_\rho\ge z}}e^{\alpha w_\rho}
 \ll_\chi TH e^{-\kappa z/2}.
\end{equation}

For \(P(u)=\sum_{n\le M}c_n n^{-\ii u}\), expansion of the square
and \(|\log(n/m)|\ge1/M\) for distinct \(m,n\le M\) yield
\[
 \Eu|P|^2\le\sum_{n\le M}|c_n|^2+\frac{2M}{T}
      \left(\sum_{n\le M}|c_n|\right)^2
 \le(1+2M^2/T)\sum_{n\le M}|c_n|^2 .
\]
If \(P\) is supported only on primes or only on prime squares, each
integer in \(P^k\) arises from at most \(k!\) ordered tuples. Apply
Cauchy--Schwarz to these tuples and the preceding bound to \(P^k\).
For a positive integer \(k\) this gives
\begin{equation}\label{eq:mean}
 \Eu|P|^{2k}\le2 k!\left(\sum_{n\le M}|c_n|^2\right)^k
       \qquad(M^k\le T^{1/4}).
\end{equation}

\subsection{Local moments of zero ordinates}

Define
\[
 A(u)=\sum_\rho\frac{1}{1+H^2(\gamma-u)^2}.
\]
Summing the unit-interval bounds gives \(A(u)\le C_\chi H\) for
\(u\in\mathcal I\).
We need the stronger estimate
\begin{equation}\label{eq:local}
 \Eu A(u)^a\ll_{a,\chi}1\qquad\text{for every fixed }a\ge1 .
\end{equation}
We prove it by varying the bandwidth of an explicit formula with
the threshold in a tail estimate. This allows for both the horizontal
displacement of the zeros from the critical line and the possible
clustering of their ordinates.

\subsection{An explicit formula with variable bandwidth}

Let \(\sinc z=\sin z/z\) with value \(1\) at zero and set
\[
 F(z)=\sum_{\xi\in\{0,\pi/2,-\pi/2\}}\sinc^2(z-\xi).
\]
The identity \(\sin^2 x+\cos^2 x=1\) and positivity on compact
intervals give \(F(x)\asymp(1+x^2)^{-1}\) for \(x\in\R\). We have
\(|F(x+\ii y)|\ll e^{2|y|}/(1+x^2)\), using the removable values
near each center. Cauchy's estimate gives
\(|F'(x+\ii y)|\ll(1+x^2)^{-1}\) for \(|y|\le1\).
Thus for some \(\delta,c_0>0\),
\[
 \Re F(x+\ii y)\ge\frac{c_0}{1+x^2}\qquad(|y|\le\delta).
\]
We use \(\widehat F(\xi)=\int_{\R}F(x)e^{-\ii x\xi}\dd x\).
Since \(\sinc z=\tfrac12\int_{-1}^1e^{\ii vz}\dd v\), the Fourier
transform of \(F\) is supported on \([-2,2]\).

Fix an integer \(k>a/2\) and put \(c=\kappa\delta/2\).
For \(1\le V\le C_\chi H\), take \(B=C_a\log(2+V)\), where the
constant, also allowed to depend on \(\chi,k\), is chosen so that
\(B\ge\max(8k,4/\kappa,4)\) and \(c C_a>a+1\) throughout the range.
Put \(\lambda=H/B\), which is at least one for large \(T\), and
\(f(z)=F(\lambda(z-u))\). With \(\Lambda(n)\) the von Mangoldt
function, we have
\begin{equation}\label{eq:explicit}
 \begin{aligned}
 S(u)&=\sum_\rho f\big((\rho-1/2)/\ii\big)\\
 &=O_\chi(B)-\frac{1}{\pi\lambda}\Re
   \sum_{n\le e^{2\lambda}}\frac{\Lambda(n)\chi(n)}{n^{1/2+\ii u}}
                       \widehat F\left(\frac{\log n}{\lambda}\right).
 \end{aligned}
\end{equation}

For the normalization write
\[
 I_\sigma=\frac{1}{2\pi\ii}\int_{(\sigma)}
   \frac{\Lambda_\chi'}{\Lambda_\chi}(z) f\big((z-1/2)/\ii\big)\dd z,
\]
with the line oriented upwards. The functional equation and
\(f(\bar z)=\overline{f(z)}\) give \(I_{-1}=-\overline{I_2}\).
The residue theorem therefore gives
\[
 S(u)=2\Re I_2+\ind_{\{q=1\}}\big(f(\ii/2)+f(-\ii/2)\big).
\]
The two pole terms of the completed zeta function are
\(O(e^\lambda/(\lambda^2T^2))\). Expand \(L'/L\) on the right line.
For each \(n\), shifting the integral of \(n^{-z}f((z-1/2)/\ii)\)
to the critical line gives \(n^{-1/2}\widehat f(\log n)/(2\pi)\)
after division by \(2\pi\ii\). Here
\(\widehat f(\xi)=\lambda^{-1}e^{-\ii u\xi}\widehat F(\xi/\lambda)\).
Moving the conductor and gamma terms to the same line bounds their
contribution by
\[
 C_\chi\int_\R |f(v)|\log(3+|v|)\dd v\ll_\chi H/\lambda=B .
\]
These calculations give \eqref{eq:explicit}. We justify the horizontal
contour limits for this and the next formula in
Section~\ref{sec:shift}. All parameters are held fixed during each
contour shift.

\newpage
\subsection{From the explicit formula to the moment bound}

The squared coefficients of the primes in \eqref{eq:explicit} sum to
at most
\[
 C\lambda^{-2}\sum_{p\le e^{2\lambda}}\frac{(\log p)^2}{p}\ll1.
\]
Prime squares contribute at most
\(O(\lambda^{-1}\sum_{p\le e^\lambda}(\log p)/p)=O(1)\) in absolute
value, and the higher powers converge absolutely. The two prime
estimates follow by partial summation from Chebyshev's bound.
Since \(e^{2k\lambda}\le T^{1/4}\), equation~\eqref{eq:mean} gives
\(\|S\|_{2k}\ll_{\chi,k}B\). The threshold \(V\) is fixed during
each average, so the coefficients are independent of the sample \(u\).

Write
\[
 R(u)=\sum_{w_\rho>\delta B}
      \frac{e^{2w_\rho/B}}{1+\lambda^2(\gamma-u)^2}.
\]
For \(w_\rho\le\delta B\) the argument of \(F\) has imaginary part
of absolute value at most \(\delta\). Since \(\lambda\le H\), the
positivity estimate bounds the corresponding terms of \(A(u)\) by
a constant times the real part of their contribution to \(S(u)\).
For the remaining zeros, the absolute contributions to both sums
are \(O(R(u))\). Hence \(A(u)\ll |S(u)|+R(u)\).

The integral in \(u\) of each reciprocal denominator in \(R(u)\) is
at most \(\pi/\lambda\). By \eqref{eq:weighted} with
\(\alpha=2/B\le\kappa/2\),
\[
 \Eu\sum_{\substack{0<\gamma\le4T\\ w_\rho>\delta B}}
      \frac{e^{2w_\rho/B}}{1+\lambda^2(\gamma-u)^2}
 \ll_\chi\frac{TH e^{-\kappa\delta B/2}}{T\lambda}=B e^{-cB}.
\]
All other ordinates satisfy \(|\gamma-u|\gg T+|\gamma|\), and
\(e^{2w_\rho/B}\le T^{1/B}\). Summing over unit intervals bounds
their contribution uniformly by
\(O_\chi(T^{1/B}H/(T\lambda^2))=O_\chi(T^{-1/2})\).
Markov's inequality now gives
\begin{equation}\label{eq:prob}
 \Prb(A>V)\ll_{k,\chi}
        (B/V)^{2k}+\frac{B e^{-cB}+T^{-1/2}}{V}.
\end{equation}
Integrate against \(aV^{a-1}\dd V\) from \(1\) to \(C_\chi H\).
The first term has bounded integral since \(2k>a\) and
\(B=C_a\log(2+V)\). The exponential term is integrable since
\(cC_a>a+1\). The remaining term contributes
\(O_{a,\chi}(T^{-1/2}(1+H)^a)\). The range below one contributes at
most one and the tail above \(C_\chi H\) is empty. This proves
\eqref{eq:local}.

\newpage
\subsection{A smooth truncation of the logarithmic derivative}\label{sec:shift}

For now let \(r\) be a positive integer. Choose \(D\ge8r\) and
\[
 0<b<\min\{1/(2D),\kappa/(8r),1/(8r)\},\qquad x=T^b.
\]
For \(z=\sigma+\ii u\), \(\sigma\ge1/2\), use the kernel and weights
\[
 K_x(w)=\frac{x^{2w}-x^w}{(\log x)w^2},\qquad
 w_x(n)=\begin{cases}
    1,& n\le x,\\
    \log(x^2/n)/\log x,& x<n\le x^2,\\
    0,& n>x^2 .
 \end{cases}
\]
Integrate \(-(L'/L)(z+w,\chi)K_x(w)\) on \(\Re w=2\) with factor
\(1/(2\pi\ii)\) and move to \(\Re(z+w)=-1/2\). On the initial line
expand the absolutely convergent Dirichlet series and use Mellin
inversion for the weights. For \(u\) off the zero ordinates the
residue theorem gives
\begin{equation}\label{eq:mellin}
 \sum_{n\le x^2}\frac{\Lambda(n)\chi(n)w_x(n)}{n^z}
 =-\frac{L'}{L}(z,\chi)-\sum_\rho' K_x(\rho-z)
     +\ind_{\{q=1\}}K_x(1-z)+I(z).
\end{equation}
The numerator of \(K_x\) vanishes to first order at zero, leaving a
simple pole with residue one. The primed sum includes the trivial
zero at zero for even nonprincipal primitive characters in addition
to the nontrivial zeros. The pole term comes from the ordinary zeta
function at one. The new vertical integral \(I(z)\) satisfies, by
the functional equation on \(\Re(z+w)=-1/2\),
\[
 |I(z)|\ll_\chi\frac{x^{-\sigma-1/2}}{\log x}
             \int_\R\frac{\log(3+|u+v|)}{1+v^2}\dd v
 \ll_\chi\frac{x^{-\sigma-1/2}H}{\log x}.
\]

For both \eqref{eq:explicit} and \eqref{eq:mellin}, choose horizontal
edges at heights tending to \(+\infty\) and \(-\infty\) in the variable
of the \(L\)-function. By the unit-interval count we may choose each
height \(v\) at distance \(\gg_\chi1/\log|v|\) from every zero
ordinate. In the logarithmic derivative of the Hadamard product for
the completed function with its poles removed, subtract the value at
\(2+\ii v\). On \(-1\le\Re s\le2\), zeros farther than one in
ordinate then contribute
\[
 \ll_\chi\sum_{n\ge1}\frac{\log(3+|v|+n)}{n^2}\ll_\chi\log(3+|v|).
\]
The nearby zeros contribute \(O_\chi(\log^2|v|)\) by the choice of
height. Stirling's formula and absolute convergence to the right of
the strip give the required \(O_\chi(\log^2|v|)\) bound for the
logarithmic derivatives on the horizontal edges. Each kernel decays
quadratically there for fixed parameters, so the horizontal integrals
tend to zero.

For a nontrivial zero put \(A_0=(\beta-1/2)\log x\) and
\(B_0=(\gamma-u)\log x\ne0\). On substituting
\(v=(\beta-\sigma)\log x\) we find
\begin{equation}\label{eq:kernelbound}
 \int_{1/2}^\infty|K_x(\rho-z)|\dd\sigma
 =\int_{-\infty}^{A_0}
  \frac{|e^{2(v+\ii B_0)}-e^{v+\ii B_0}|}{v^2+B_0^2}\dd v
 \ll e^{2bw_\rho}g(B_0),
\end{equation}
where \(g(B)=1+\log(1/|B|)\) for \(0<|B|\le1\) and
\(g(B)=|B|^{-2}\) for \(|B|>1\). On \(|v|,|B_0|\le1\) the
numerator is \(O(|v+\ii B_0|)\), giving the logarithm upon integration.
Elsewhere use \(e^{2v}+e^v\) and the bound \(A_0\le bw_\rho\).

\newpage
\subsection{Integration past zero singularities and removal of prime powers}

Put \(z_\rho=H(\gamma-u)\), \(W_\rho=e^{2bw_\rho}g(bz_\rho)\), and
\[
 Q(u)=\sum_\rho W_\rho^{2r}(1+z_\rho^2)^{2r-1}.
\]
We first show that \(\Eu Q\ll_{\chi,r,b}1\). For the terms with
\(0<\gamma\le4T\), extend each integral to the whole real line.
Their contribution to the expectation is at most
\[
 \frac{1}{TH}\sum_{0<\gamma\le4T}e^{4rbw_\rho}
     \int_\R g(bv)^{2r}(1+v^2)^{2r-1}\dd v\ll_{\chi,r,b}1.
\]
The integrand has only a power of a logarithm at zero and decays as
\(O_{b,r}(|v|^{-2})\) at infinity. For the sum use
\eqref{eq:weighted} with \(4rb<\kappa/2\). For the other ordinates
use \(w_\rho\le H/2\), the quadratic decay of the integrand and
the unit-interval count. Their contribution is pointwise
\(O_{\chi,r,b}(T^{2rb}/(TH))\).

Factor each summand as
\[
 W_\rho=(1+z_\rho^2)^{-(1-1/(2r))}
          \left[W_\rho(1+z_\rho^2)^{1-1/(2r)}\right].
\]
H\"older's inequality in \(\rho\) with exponents \(2r/(2r-1)\)
and \(2r\), followed by Cauchy--Schwarz in \(u\), gives
\[
 \left(\sum_\rho W_\rho\right)^r\le A(u)^{r-1/2}Q(u)^{1/2},
 \qquad
 \Eu\left(\sum_\rho W_\rho\right)^r
 \le(\Eu A^{2r-1})^{1/2}(\Eu Q)^{1/2}\ll1,
\]
by \eqref{eq:local}. Tonelli's theorem applies to all nonnegative
sums in these estimates. In particular \eqref{eq:kernelbound} gives
absolute summability of the horizontally integrated zero terms for
almost every \(u\).

The integrated trivial-zero and pole terms in \eqref{eq:mellin} are
\(O_b(x/(T^2 H^2))\) by the same substitution as in
\eqref{eq:kernelbound}. The integral of \(|I(z)|\) is
\(O_\chi(x^{-1}H/(\log x)^2)\). By our choice of branch,
\[
 -\int_{1/2}^\infty\frac{L'}{L}(\sigma+\ii u,\chi)\dd\sigma
    =\log L(\tfrac12+\ii u,\chi).
\]
Integrating \eqref{eq:mellin} now gives
\[
 \norm{\log L(\tfrac12+\ii u,\chi)
  -\sum_{p^j\le x^2}\frac{\chi(p)^j w_x(p^j)}
                      {j p^{j(1/2+\ii u)}}}_r\ll_{\chi,r,b}1.
\]
This integration retains the full change of argument in
\eqref{eq:count}.

Finally \(x^2\le y=T^{1/D}\). Replacing the prime weights by the
sharp cutoff at \(y\) changes the prime coefficients by a sequence
whose squared norm is at most
\(\sum_{x<p\le y}1/p=O_{b,D}(1)\). The prime squares have squared
coefficient sum at most \(\sum_p1/(4p^2)\). Apply \eqref{eq:mean} to
these two sums separately with \(k=r\), since \(y^r\le T^{1/4}\).
Both have bounded \(L^r\) norm. The terms with \(j\ge3\) are absolutely
summable. This proves \eqref{eq:trunc} for positive integral \(r\).
For general \(r\ge1\), apply the integral case with \(\lceil r\rceil\),
increasing \(D\) accordingly, and use monotonicity of \(L^p\) norms on probability spaces. This completes the proof of Lemma~\ref{lem:trunc}.\hfill\(\square\)

\clearpage
\phantomsection

\addcontentsline{toc}{section}{References}
\begingroup
\normalsize
\begin{thebibliography}{99}
\setlength{\parsep}{0pt}
\setlength{\parskip}{0pt}
\setlength{\itemsep}{8pt plus .6pt minus .6pt}

\bibitem{selberg}
A.~Selberg.
Contributions to the theory of the Riemann zeta-function.
\emph{Arch. Math. Naturvid.} \textbf{48} (1946), no.~5, 89--155.

\bibitem{fujii}
A.~Fujii.
\href{https://doi.org/10.1090/S0002-9947-1974-0349603-2}{On the zeros
of Dirichlet \(L\)-functions. I}.
\emph{Trans. Amer. Math. Soc.} \textbf{196} (1974), 225--235.

\bibitem{bourgade}
P.~Bourgade.
\href{https://doi.org/10.1007/s00440-009-0237-3}{Mesoscopic fluctuations of the zeta zeros}.
\emph{Probab. Theory Related Fields} \textbf{148} (2010), nos.~3--4,
479--500. \arxiv{0902.1757}.

\bibitem{hwshift}
P.-H.~Hsu and P.-J.~Wong.
\href{https://doi.org/10.1515/forum-2023-0224}{Log-correlation for shifted
Dirichlet \(L\)-functions and Dedekind zeta functions of quadratic fields}.
\emph{Forum Math.} \textbf{38} (2026), no.~2, 339--360.

\bibitem{inoueli}
S.~Inoue and J.~Li.
Joint value distribution of \(L\)-functions on the critical line.
Preprint (2021). \arxiv{2102.12724}.

\bibitem{roberts}
A.~Roberts.
\href{https://doi.org/10.1214/23-AAP2042}{The multivariate rate of convergence
for Selberg's central limit theorem}.
\emph{Ann. Appl. Probab.} \textbf{34} (2024), no.~3, 3348--3369.
\arxiv{2212.01411v2}.

\bibitem{hwrate}
P.-H.~Hsu and P.-J.~Wong.
On rates of convergence in central limit theorems of Selberg and Bourgade.
Preprint (2026). \arxiv{2601.02781}.

\bibitem{tudor}
C.~A.~Tudor.
Multidimensional Selberg theorem and fluctuations of the zeta zeros
via Malliavin calculus.
Preprint (2016). \arxiv{1601.02515v1}.

\bibitem{abr}
L.-P.~Arguin, P.~Bourgade and M.~Radziwi\l\l.
The Fyodorov--Hiary--Keating conjecture. II.
Preprint (2023). \arxiv{2307.00982}.

\bibitem{musco}
C.~Musco, C.~Musco, L.~Rosenblatt and A.~V.~Singh.
\href{https://proceedings.mlr.press/v291/musco25a.html}{Sharper bounds for
Chebyshev moment matching, with applications}.
In \emph{Proceedings of the Thirty-Eighth Conference on Learning Theory},
\emph{Proc. Mach. Learn. Res.} \textbf{291} (2025), 4309--4358.
\arxiv{2408.12385}.

\bibitem{sw}
E.~Saksman and C.~Webb.
\href{https://doi.org/10.1214/20-AOP1433}{The Riemann zeta function
and Gaussian multiplicative chaos: statistics on the critical line}.
\emph{Ann. Probab.} \textbf{48} (2020), no.~6, 2680--2754.
\arxiv{1609.00027v3}.

\bibitem{fan}
Y.~Fan.
Field convergence and multilinear statistics of the zeros of the
Riemann zeta-function.
Preprint (2026). \arxiv{2612.25550}.

\bibitem{rodgers}
B.~Rodgers.
\href{https://doi.org/10.1142/S1793042113501054}{A central limit theorem
for the zeroes of the zeta function}.
\emph{Int. J. Number Theory} \textbf{10} (2014), no.~2, 483--511.
\arxiv{1205.0303}.

\bibitem{mr}
K.~Maples and B.~Rodgers.
\href{https://doi.org/10.1142/S1793042115500918}{Bootstrapped zero density
estimates and a central limit theorem for the zeros of the zeta function}.
\emph{Int. J. Number Theory} \textbf{11} (2015), no.~7, 2087--2107.
\arxiv{1404.3080}.

\bibitem{robertsthesis}
A.~Roberts.
\href{https://academicworks.cuny.edu/gc_etds/5913/}{\emph{Limit Theorems for
\(L\)-functions in Analytic Number Theory}}.
Ph.D. thesis, The Graduate Center, City University of New York, 2024.

\newpage
\bibitem{karatsuba}
A.~A.~Karatsuba.
\href{https://doi.org/10.1070/IM1985v024n03ABEH001246}{On the zeros of the
function \(\zeta(s)\) on short intervals of the critical line}.
\emph{Math. USSR-Izv.} \textbf{24} (1985), no.~3, 523--537.

\bibitem{nn}
J.~Najnudel and A.~Nikeghbali.
Convergence of random holomorphic functions with real zeros and
extensions of the stochastic zeta function.
Preprint (2022), revised 2024. \arxiv{2202.04284v2}.

\bibitem{ratios}
B.~Rodgers.
\href{https://doi.org/10.4171/CMH/413}{Tail bounds for counts of zeros
and eigenvalues, and an application to ratios}.
\emph{Comment. Math. Helv.} \textbf{92} (2017), no.~2, 311--347.
\arxiv{1502.05658}.

\bibitem{lmq}
M.~M.~Lugar, M.~B.~Milinovich and E.~Quesada-Herrera.
\href{https://doi.org/10.1112/mtk.12184}{On the number variance of
zeta zeros and a conjecture of Berry}.
\emph{Mathematika} \textbf{69} (2023), no.~2, 303--348.
\arxiv{2211.14918}.

\bibitem{lamzouri}
Y.~Lamzouri.
Isolated zeros of the Riemann zeta function and zeros of linear
combinations of Dirichlet \(L\)-functions.
Preprint (2026). \arxiv{2610.26841v2}.

\bibitem{cnn}
R.~Chhaibi, J.~Najnudel and A.~Nikeghbali.
\href{https://doi.org/10.1007/s00222-016-0669-1}{The circular unitary
ensemble and the Riemann zeta function: the microscopic landscape
and a new approach to ratios}.
\emph{Invent. Math.} \textbf{207} (2017), no.~1, 23--113.
\arxiv{1410.1440}.

\bibitem{bfm}
H.~M.~Bui, A.~Florea and M.~B.~Milinovich.
\href{https://doi.org/10.1112/blms.13092}{Negative discrete moments
of the derivative of the Riemann zeta-function}.
\emph{Bull. Lond. Math. Soc.} \textbf{56} (2024), no.~8, 2680--2703.
\arxiv{2310.03949}.

\bibitem{sodin}
S.~Sodin.
\href{https://doi.org/10.1093/qmath/hax033}{On the critical points
of random matrix characteristic polynomials and of the Riemann \(\xi\)-function}.
\emph{Q. J. Math.} \textbf{69} (2018), no.~1, 183--210. \arxiv{1611.10037}.

\bibitem{nncauchy}
J.~Najnudel and A.~Nikeghbali.
Cauchy laws for zeta logarithmic derivatives and stationary Stieltjes transforms.
Preprint (2026). \arxiv{2609.15862}.

\bibitem{qujiang}
M.~Qu and M.-r.~Jiang.
\href{https://sxzz.whu.edu.cn/html/2018/1/20180101.htm}{A note on
Hilbert transform of a characteristic function}.
\emph{J. Math. (Wuhan)} \textbf{38} (2018), no.~1, 1--7.

\bibitem{speiser}
\texttt{u/bramble\_trace}.
\href{https://rstation.ai/problems/riemann_hypothesis/papers/182/v1}{Quantitative
Speiser comparisons and the critical-line logarithmic derivative of zeta}.
rStation, public manuscript 182, version~1, 19 November 2026.
\href{https://rstation.ai/api/v1/papers/riemann_hypothesis_182/versions/1/supplement/locality.md}{Supplement, Appendix~C}.

\bibitem{psz}
A.~Poltoratski, B.~Simon and M.~Zinchenko.
\href{https://doi.org/10.1007/s11854-010-0017-0}{The Hilbert transform of a measure}.
\emph{J. Anal. Math.} \textbf{111} (2010), 247--265. \arxiv{0811.0791}.

\bibitem{govorov}
N.~V.~Govorov and S.~P.~Grushevskii.
\href{https://doi.org/10.1070/IM1985v025n01ABEH001262}{On some metric
properties of the boundary values of functions that are analytic
in a half-plane}. \emph{Math. USSR-Izv.} \textbf{25} (1985), no.~1, 1--17.

\bibitem{komarov}
M.~A.~Komarov.
\href{https://doi.org/10.1112/blms.12421}{Metric property of a real polynomial}.
\emph{Bull. Lond. Math. Soc.} \textbf{53} (2021), no.~2, 336--346.

\bibitem{ye}
T.~Ye.
The ratios conjecture for the Riemann zeta function.
Preprint (2026). \arxiv{2612.38276}.

\bibitem{krein}
M.~G.~Krein.
\href{https://www.mathnet.ru/eng/sm5397}{On the trace formula in
perturbation theory}.
\emph{Mat. Sb. (N.S.)} \textbf{33(75)} (1953), no.~3, 597--626
(in Russian).

\bibitem{polt}
A.~Poltoratski.
\href{https://www.mathnet.ru/eng/aa1030}{Krein's spectral shift and
perturbations of spectra of rank one}.
\emph{St. Petersburg Math. J.} \textbf{10} (1999), no.~5, 833--859.
\arxiv{math/9601206}.

\bibitem{yafaev}
D.~R.~Yafaev.
\href{https://doi.org/10.1007/s10688-007-0019-6}{The Schr\"odinger
operator: perturbation determinants, the spectral shift function,
trace identities, and all that}.
\emph{Funct. Anal. Appl.} \textbf{41} (2007), no.~3, 217--236.
\arxiv{math/0701301}.

\bibitem{aw}
M.~Aizenman and S.~Warzel.
\href{https://doi.org/10.1007/s00440-014-0587-3}{On the ubiquity
of the Cauchy distribution in spectral problems}.
\emph{Probab. Theory Related Fields} \textbf{163} (2015), nos.~1--2,
61--87. \arxiv{1312.7769}.

\bibitem{lester}
S.~J.~Lester.
\href{https://doi.org/10.1093/qmath/hat060}{The distribution of the
logarithmic derivative of the Riemann zeta-function}.
\emph{Q. J. Math.} \textbf{65} (2014), no.~4, 1319--1344.
\arxiv{1308.3597}.

\bibitem{af}
L.~Alp\"oge and R.~Furman.
More than two thirds of the zeta zeros are simple and on the critical
line. Preprint (2026). \arxiv{2608.13637v2}.

\bibitem{tser1}
O.~D.~Tsereteli.
On the distribution function of the conjugate function of a
nonnegative Borel measure.
\emph{Tr. Tbilis. Mat. Inst. Razmadze} \textbf{89} (1989),
60--82 (in Russian).
\href{https://mathscinet.ams.org/mathscinet-getitem?mr=1028772}{MR1028772}.
\href{https://zbmath.org/4169354}{Zbl 0711.42018}.
Also dated 1988 in the
\href{https://rmi.tsu.ge/~/tsereteli/}{author's bibliography}, item~41.

\bibitem{tser2}
O.~Tsereteli.
On the distribution function of the Hilbert transform of the
non-negative Borel measure.
\emph{Soobshch. Akad. Nauk Gruz.} \textbf{145} (1992), no.~1,
29--32. \href{https://zbmath.org/205690}{Zbl 0807.28001}.
\href{https://dspace.nplg.gov.ge/handle/1234/242722}{Original issue,
National Library of Georgia}.

\bibitem{hv}
S.~V.~Hru\v{s}\v{c}\"ev and S.~A.~Vinogradov.
\href{https://doi.org/10.1007/BFb0096999}{Free interpolation in the
space of uniformly convergent Taylor series}.
In \emph{Complex Analysis and Spectral Theory}, Lecture Notes in Math.
\textbf{864}, Springer, Berlin, 1981, 171--213.

\bibitem{fujii75}
A.~Fujii.
\href{https://doi.org/10.1090/S0002-9904-1975-13674-3}{On the
distribution of the zeros of the Riemann zeta function in short intervals}.
\emph{Bull. Amer. Math. Soc.} \textbf{81} (1975), no.~1, 139--142.

\bibitem{fujii81}
A.~Fujii.
\href{https://doi.org/10.1090/S0002-9947-1981-0621970-5}{On the zeros
of Dirichlet \(L\)-functions. II} (with corrections to
\emph{On the zeros of Dirichlet \(L\)-functions. I} and the subsequent
papers). \emph{Trans. Amer. Math. Soc.} \textbf{267} (1981), no.~1, 33--40.

\bibitem{fujii90}
A.~Fujii.
\href{https://doi.org/10.3792/pjaa.66.75}{On the distribution of the
zeros of the Riemann zeta function in short intervals}.
\emph{Proc. Japan Acad. Ser. A Math. Sci.} \textbf{66} (1990),
no.~3, 75--79.

\bibitem{fujii99}
A.~Fujii.
\href{https://doi.org/10.1007/978-1-4612-1544-8_9}{Explicit formulas
and oscillations}. In \emph{Emerging Applications of Number Theory},
IMA Vol. Math. Appl. \textbf{109}, Springer, New York, 1999, 219--267.

\bibitem{tser77}
O.~D.~Tsereteli.
\href{https://www.mathnet.ru/eng/mzm8099}{Conjugate functions}.
\emph{Mat. Zametki} \textbf{22} (1977), no.~5, 771--783 (in Russian).
\href{https://doi.org/10.1007/BF01098359}{English translation},
\emph{Math. Notes} \textbf{22} (1977), no.~5, 921--928.

\bibitem{poltdist}
A.~G.~Poltoratski.
\href{https://doi.org/10.1090/S0002-9939-96-03363-1}{On the
distributions of boundary values of Cauchy integrals}.
\emph{Proc. Amer. Math. Soc.} \textbf{124} (1996), no.~8, 2455--2463.
\href{https://people.math.wisc.edu/~poltoratski/Boole.dvi}{Author's version}.

\bibitem{cmr}
J.~A.~Cima, A.~Matheson and W.~T.~Ross.
\href{https://doi.org/10.1007/3-7643-7316-4_4}{The Cauchy transform}.
In \emph{Quadrature Domains and Their Applications},
Oper. Theory Adv. Appl. \textbf{156}, Birkh\"auser, Basel, 2005,
79--111. \href{https://facultystaff.richmond.edu/~wross/PDF/cauchy.pdf}{Authors' version}.

\bibitem{bt}
H.~Bercovici and D.~Timotin.
\href{https://doi.org/10.1007/s00013-012-0450-7}{A note on composition
operators in a half-plane}. \emph{Arch. Math. (Basel)} \textbf{99}
(2012), no.~6, 567--576. \arxiv{1205.1489}.

\bibitem{ose}
A.~Os\k{e}kowski.
\href{https://doi.org/10.1090/S0002-9939-2012-11994-X}{A sharp
one-sided bound for the Hilbert transform}.
\emph{Proc. Amer. Math. Soc.} \textbf{141} (2013), no.~3, 873--882.

\bibitem{strz}
M.~Strzelecki.
\href{https://doi.org/10.1090/proc/12773}{A note on sharp one-sided
bounds for the Hilbert transform}.
\emph{Proc. Amer. Math. Soc.} \textbf{144} (2016), no.~3, 1171--1181.
\arxiv{1411.4551}.

\bibitem{salimov}
T.~S.~Salimov.
\href{https://rmi.tsu.ge/proceedings/volumes/pdf/v102-7.pdf}{On
E.~Titchmarsh's theorem on the conjugate function}.
\emph{Proc. A. Razmadze Math. Inst.} \textbf{102} (1993),
99--114 (in Russian).
\href{https://mathscinet.ams.org/mathscinet-getitem?mr=1268820}{MR1268820}.

\bibitem{eph}
L.~Ephremidze.
\href{https://doi.org/10.1515/GMJ.1995.9}{On a relationship between
the integrabilities of various maximal functions}.
\emph{Georgian Math. J.} \textbf{2} (1995), no.~1, 9--20.

\bibitem{tsernote}
O.~Tsereteli.
On the symmetry property of the conjugate function of a non-negative
Borel measure. \emph{Sem. Inst. Prikl. Mat. Dokl.} \textbf{3}
(1988), no.~2, 81--84. Listed in the
\href{https://rmi.tsu.ge/~/tsereteli/}{author's bibliography}, item~42.

\bibitem{tsersym}
O.~Tsereteli.
On the symmetry property of the conjugate function of a
nonnegative Borel measure. \emph{Proc. A. Razmadze Math. Inst.}
\textbf{101} (1992), 65--72.
\href{https://mathscinet.ams.org/mathscinet-getitem?mr=1251274}{MR1251274}.
\href{https://zbmath.org/410552}{Zbl 0794.42007}.

\bibitem{tsermetric}
O.~Tsereteli.
Certain metric properties of the conjugate function of a Borel measure.
In \emph{Continuum Mechanics and Related Problems of Analysis}
(Tbilisi, 1991), Metsniereba, Tbilisi, 1993, 439--443.
\href{https://mathscinet.ams.org/mathscinet-getitem?mr=1379852}{MR1379852}.

\bibitem{mv}
S.~N.~Majumdar and P.~Vivo.
\href{https://doi.org/10.1103/PhysRevLett.108.200601}{Number of
relevant directions in principal component analysis and Wishart
random matrices}. \emph{Phys. Rev. Lett.} \textbf{108} (2012),
no.~20, 200601. \arxiv{1112.5391}.

\bibitem{mpc}
A.~Camacho Melo and I.~P\'erez Castillo.
A unified approach for large deviations of bulk and extreme
eigenvalues of the Wishart ensemble.
Preprint (2015). \arxiv{1510.04752v2}.

\bibitem{poltratio}
A.~G.~Poltoratskii.
\href{https://www.mathnet.ru/eng/aa384}{Boundary behavior of
pseudocontinuable functions}. \emph{Algebra i Analiz} \textbf{5}
(1993), no.~2, 189--210 (in Russian). English translation,
\emph{St. Petersburg Math. J.} \textbf{5} (1994), no.~2, 389--406.

\bibitem{pr}
A.~Poltoratski and C.~Remling.
\href{https://doi.org/10.1007/s00220-008-0696-x}{Reflectionless
Herglotz functions and Jacobi matrices}.
\emph{Comm. Math. Phys.} \textbf{288} (2009), no.~3, 1007--1021.
\href{https://math.ou.edu/~cremling/research/preprints/refl.pdf}{Longer version},
\emph{Reflectionless Herglotz functions and generalized Lyapunov exponents}.

\bibitem{pritsker}
I.~E.~Pritsker.
\href{https://doi.org/10.1007/BF03321707}{How to find a measure from its
potential}. \emph{Comput. Methods Funct. Theory} \textbf{8} (2008),
no.~2, 597--614. \arxiv{1307.5457}.

\bibitem{ms}
V.~Matsaev and M.~Sodin.
\href{https://doi.org/10.1007/s000390050005}{Distribution of Hilbert
transforms of measures}. \emph{Geom. Funct. Anal.} \textbf{10} (2000),
no.~1, 160--184.

\bibitem{mos}
V.~Matsaev, I.~Ostrovskii and M.~Sodin.
\href{https://doi.org/10.4064/bc56-0-8}{The Hilbert transform,
rearrangements, and logarithmic determinants}.
\emph{Banach Center Publ.} \textbf{56} (2002), 95--105.
\arxiv{math/0108186}.

\bibitem{yud}
P.~Yuditskii.
\href{https://doi.org/10.1007/BF03321869}{On the direct Cauchy theorem
in Widom domains: positive and negative examples}.
\emph{Comput. Methods Funct. Theory} \textbf{11} (2011), no.~2,
395--414. \arxiv{1007.4901}.

\bibitem{prsplit}
A.~Poltoratski and C.~Remling.
\href{https://doi.org/10.1093/imrn/rnq227}{Approximation results
for reflectionless Jacobi matrices}.
\emph{Int. Math. Res. Not. IMRN} \textbf{2011}, no.~16,
3575--3617. \arxiv{1005.2149}.

\bibitem{liwidom}
L.~Li.
Reflectionless measures with singular continuous components on
Widom sets. Preprint (2026). \arxiv{2609.27133v3}.

\bibitem{jlratio}
V.~Jak\v{s}i\'c and Y.~Last.
\href{https://doi.org/10.1016/j.jfa.2003.09.014}{A new proof of
Poltoratskii's theorem}. \emph{J. Funct. Anal.} \textbf{215}
(2004), no.~1, 103--110.

\bibitem{kstinv}
A.~Kostenko, A.~Sakhnovich and G.~Teschl.
\href{https://doi.org/10.1093/imrn/rnr065}{Weyl--Titchmarsh
theory for Schr\"odinger operators with strongly singular potentials}.
\emph{Int. Math. Res. Not. IMRN} \textbf{2012}, no.~8,
1699--1747. \arxiv{1007.0136}.

\end{thebibliography}
\endgroup
\end{document}